\documentclass[accepted]{PL}

\usepackage[english]{babel}
\usepackage{array,longtable}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newenvironment{namedstatement}[1]
  {\par\noindent\textbf{#1:}\ }
  {\par\vspace{0.5em}}

\setlist[enumerate,1]{label=(\arabic*),ref=(\arabic*)}
\setlist[enumerate,2]{label=(\alph*),ref=(\alph*)}
\makeatletter
\newcommand{\ifart}[2]{\@ifundefined{r@#1}{}{#2}}
\makeatother
\newcommand{\dg}{\textsuperscript{\textdagger}}
\newenvironment{origins}[2]{\small\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.385\textwidth}@{}}
\caption{#1}\label{#2}\\
\toprule Statement & Origin & Remark\\ \midrule \endfirsthead
\toprule Statement & Origin & Remark\\ \midrule \endhead \bottomrule \endfoot}{\end{longtable}}
\pdfauthor{Rafa{\l} Dzierwa}
\pdftitle{Axiological Logic}
\pdfkeywords{axiology, logic, modal logic, deontic logic, incompleteness}

\title[Axiological Logic]{Axiological Logic}

\author[Rafa{\l} Dzierwa]{%
  \spauthor{Rafa{\l} Dzierwa\\
    \institute{PhD, University of Rzeszów, Poland}\\
    \small{\email{rafald@dokt.ur.edu.pl}}}%
}

\begin{document}

\maketitle

\begin{abstract}
This paper develops a formal framework for value simpliciter: goodness, evil and neutrality apart from obligation. Axiological logic extends modal logic S5 with operators for good, evil and neutral. In its intended models no proposition is neutral, and the good propositions are the truths of a single ideal. Given the monotonicity of value, this structure amounts to two conditions: goods do not conflict, and whatever conflicts with no good is itself good. The logic is strongly complete for these models. Yet even a complete description of the facts does not prove of any contingent descriptive proposition that it is good. Our main thesis is that this gap between facts and values is epistemic and not metaphysical. The thesis rests on the conjecture that one order of values is genuine and necessary. A gap of the same kind returns at every level when we evaluate the choice between valuations; but whatever a choice makes good rests on conditionals that are good whichever choice is made. As with truth, no consistent theory with S5, some arithmetic and the replacement of provably equivalent formulas can define the goodness of all its own sentences if necessity implies goodness and no proposition is good together with its negation.
\end{abstract}


\clearpage
\begingroup\footnotesize
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

\subsection{Motivation: Beyond deontic logic}

Deontic logic---the logic of obligation, permission, and prohibition---is well-developed, with operators like $\mathsf{OB}(\varphi)$ (`it is obligatory that $\varphi$') and standard axiom systems. Value has a formal tradition of its own in the logic of preference. Von Wright's logic of preference concerns ordering relations \citep{vonwright1963}, and Hansson defines `good' and `bad' in terms of the dyadic `better' \citep{Hansson1989-SVEDGA}. There are precedents for monadic operators and for a modal setting as well. Van Dalen studied variants of Rescher's semantics for preference logic and extended the language with operators for good, bad and neutral \citep{vandalen1974}. In modal logics of preference the possible worlds are ordered, and the language can combine a modality for this order with an S5 modality \citep{benthem2009}. \citet[\S3]{sep-logic-preference} survey this work. The present framework belongs to the same tradition. It adds operators for good, evil and neutral to S5. Modal logics of preference lift an order of worlds to propositions; our models assign values to propositions directly, and the assignment does not vary from world to world. The scope of the framework is wider than obligation: value judgments extend beyond moral obligation to aesthetic value (beauty, elegance), epistemic value (truth, understanding), and instrumental value (usefulness), none of which reduce to deontic categories.

We call the framework axiological logic. We introduce evaluative operators $\delta(\varphi)$, $\varepsilon(\varphi)$ and $\eta(\varphi)$, read `it is good that $\varphi$', `it is evil that $\varphi$' and `it is neutral that $\varphi$', within an extension of modal logic S5. The readings are comparative and non-factive: $\delta(\varphi)$ says that it is better that $\varphi$ than that $\neg\varphi$, and it can hold when $\varphi$ is false (Section~\ref{subsec:evaluative-operators}). These operators formalize general axiological notions without presupposing contested moral concepts like freedom or responsibility.

\subsection{Why axiological logic?}

Axiological logic formalizes value judgments independently of deontic categories (obligation, permission). This independence and generality are motivated by three considerations.

\paragraph*{1. Conceptual priority and domain generality}

Deontic logic presupposes contested moral concepts---particularly freedom and obligation. If determinism is true, and compatibilist accounts merely relabel unfreedom as freedom, can genuine obligation exist? Axiological logic sidesteps this: even if moral responsibility is incoherent, we can meaningfully ask whether consciousness is valuable, whether suffering is bad, whether rational existence is good.

Moreover, value extends beyond morality to aesthetic, epistemic, and instrumental domains. A painting may be beautiful, a proof elegant (aesthetic value); truth is valuable, wilful ignorance bad (epistemic value); a sharp knife is good qua knife (instrumental value). These judgments do not reduce to obligations. We do not say one is \emph{obligated} to appreciate beauty---beauty is valuable independently of whether it generates obligations. The operators $\delta, \varepsilon, \eta$ formalize this unified evaluative structure common to all value domains.

Axiological logic also treats non-agential evaluations without analysing them in deontic terms. Deontic logic is not confined to agency: besides `ought to do' it has impersonal `ought to be' readings~\citep{sep-logic-deontic}. The contrast is therefore not that deontic logic cannot speak of states of affairs; it is that axiological logic does not analyse their value through obligation, permission or action. A life of deprivation and suffering is \emph{bad} (axiologically evil) even when no moral fault attaches to the person. Conversely, someone blessed with talent and fortune enjoys genuine goods, though it makes no sense to say one \emph{ought} to be fortunate. `Ought' implies `can', but no one chooses their natural endowments. By distinguishing evaluative status (good/bad) from deontic status (obligatory/permissible), axiological logic states these evaluations without passing through obligation.

\paragraph*{2. Existential value questions}

Many profound value questions concern not what we should \emph{do}, but what it is good or bad that \emph{exists}: Is humanity's existence good? Is consciousness valuable? Would it be better if suffering had never existed? Is rationality intrinsically or merely instrumentally good? What is the value of our individual characters and identities?

These are axiological questions about properties constitutive of identity, not about actions subject to choice. No one chooses whether humanity exists or whether they are conscious, so these are not deontic questions. Yet they are clearly evaluative. The distinction is crucial: I cannot be obligated to bring it about that I am human (I already am), but it may nevertheless be good or bad that I am human. Axiological logic, assigning evaluative status to propositions about existence rather than actions, addresses precisely such questions.

\paragraph*{3. Why propositions as value-bearers}

We assign value to propositions rather than objects, avoiding Plato's Beard (the paradox of attributing properties to non-existent entities). When we evaluate what does not exist---the absence of suffering, an ideal Stoic sage---we attribute value not to non-beings but to propositions: `no suffering exists' is good; `a Stoic sage exists' would be good. The falsity of the latter is bad; its negation `no Stoic sage exists' is evil (its truth is bad, its falsity would be good).

This does not diminish expressive power. Classical object-based evaluations reconstruct within the propositional framework: an existing object $x$ is good (classically) iff `$x$ exists' is good (propositionally). Moreover, propositions exist regardless of truth value, so value attaches to counterfactuals consistently: `If governments were just, politicians would be truthful' can be evaluated even when neither justice nor truthfulness is instantiated.

When a beautiful object is valuable \emph{because} it can produce valuable aesthetic experiences, the properties enabling those experiences are themselves valuable---at least as potentialities. A crystal's geometric structure is valuable insofar as it can occasion beauty, even unobserved. This conception of aesthetic value---grounded in properties rather than merely experiences---requires axiological categories. We are not saying one ought to create beauty; we are saying certain properties and their instantiations are intrinsically valuable.

What follows is a formal investigation of a mathematical structure that is of interest to the theory of value, pursued with logical rigour but motivated by philosophical questions that extend far beyond the technical apparatus we develop to address them.

The intended models share a structure that is of interest to axiology: the good propositions are the truths of a single ideal, each of them is more valuable than every proposition that is not good, and no proposition is neutral. We show that, given the monotonicity of value, this structure amounts to two conditions: goods do not conflict, and whatever conflicts with no good is itself good. The intended models in which all good propositions have the same value are those that have the Local Peak Property. We also derive the Benatar--Plantinga Principle from the monotonicity of value and show that the two are equivalent. Finally, we study the incompleteness of the system. It proves every formula that is valid in all intended models, but for a propositional variable $p$ it proves only that one of $p$ and $\neg p$ is good, and not which one. Descriptive premises do not close this gap unless they entail $\Box p$ or entail $\Box\neg p$. If there is one genuine and necessary order of values, some necessary evaluative truths are therefore unprovable. We construct the goods that do not depend on which order is genuine, show that whatever a contingent choice makes good rests on goods of this kind, ask how far the genuine order can be determined by evaluating the choice between valuations, and show that no consistent theory with S5, some arithmetic and the replacement of provably equivalent formulas can define the goodness of all its own sentences if necessity implies goodness and no proposition is good together with its negation. The gap between what the constraints on value settle and what the genuine order of values settles suggests a way of framing aspects of the is--ought problem.

\section{Language and semantics}\label{sec:language}

Axiological logic extends modal logic S5 with the evaluative operators $\delta$, $\varepsilon$ and $\eta$. We use S5 because it treats modal status as our models treat evaluative status: neither varies from world to world (Section~\ref{subsubsec:world-independence}).

\subsection{Syntax}

\subsubsection*{Alphabet}

\begin{enumerate}
    \item A countable set of propositional variables 
    \(\mathsf{PROP} = \{p, q, r, \dots\}\).
    \item A propositional constant $\mathfrak{g}$, the contingent witness of Section~\ref{subsec:core-axioms}. Uniform substitution for propositional variables leaves $\mathfrak{g}$ unchanged.
    \item Logical connectives: \(\lnot,  \lor\).
    \item Modal operator: \(\Box\).
    \item Evaluative operators: \(\delta, \varepsilon, \eta\).
    \item Parentheses and commas for disambiguation.
\end{enumerate}

\subsubsection*{Formation rules}

\begin{itemize}
    \item Every propositional variable, and the constant \(\mathfrak{g}\), is a well-formed formula (WFF).
    \item If \(\varphi, \psi\) are WFFs, then so are:
    \[
        \lnot \varphi, \quad
        (\varphi \lor \psi), \quad
        \Box \varphi, \quad
        \delta(\varphi), \quad
        \varepsilon(\varphi), \quad
        \eta(\varphi) .
    \]
    \item No other expressions are formulas. The symbols $\rightarrow$, $\wedge$, $\leftrightarrow$ and $\Diamond$ are defined in the usual ways.
\end{itemize}

We treat \(\delta, \varepsilon, \eta\) as \emph{operators}, not predicates:
together with the other logical symbols they form formulas that denote propositions. Section~\ref{subsec:self-reference} gives a formal reason for this choice.

\subsection{Syntax and metalanguage}

Greek letters $\varphi,\psi,\chi,\theta$ range over formulas. For a model $M$ (Definition~\ref{def:model}), the semantic brackets $\llbracket\varphi\rrbracket_M$ denote the proposition that $\varphi$ expresses in $M$; when $M$ is fixed, we also speak of `the proposition $\varphi$'. Quine corners $\ulcorner\varphi\urcorner$ are reserved for G\"odel codes, which we use only in Section~\ref{subsec:self-reference}.

\subsubsection*{Logical implication}

Within the object language, implication between propositions is written as
\[
    \Box(\varphi \rightarrow \psi),
\]
which reads: `it is necessary that \(\varphi\) materially implies \(\psi\)'.
This replaces the metalogical symbol `\(\Rightarrow\)' that elsewhere denotes semantic consequence. We also use $\Longrightarrow$ and $\Longleftrightarrow$ to abbreviate \textit{if, then} in metalogical sentences.

\subsubsection*{Logical relatedness}

Two formulas \(\varphi, \psi\) are said to be \emph{logically related} in a model \(M\) (Definition~\ref{def:model}) iff at least one of the following formulas holds in \(M\), that is, at every world of \(M\):
\[
    \Box(\varphi \rightarrow \psi), \qquad
    \Box(\psi \rightarrow \varphi), \qquad
    \Box(\varphi \rightarrow \lnot \psi), \qquad
    \Box(\lnot \varphi \rightarrow \psi).
\]
If none of these holds in \(M\), \(\varphi\) and \(\psi\) are \emph{logically independent} in \(M\). Each of the four formulas holds at every world of \(M\) or at none. When a condition on \(M\) uses the relation, as the Local Peak Property (Definition~\ref{def:lpp}) does, we leave \(M\) implicit.

\subsection{Background logic}

The system extends the modal logic S5 by adding the evaluative operators 
\(\delta, \varepsilon, \eta\).
They are introduced as primitive operators, not as deontic interpretations of
\(\Box\) or \(\Diamond\).
Although we employ a standard possible-worlds framework, the evaluative
operators will later be defined by reference to a value-assignment function
\(A\) over propositions rather than by accessibility relations alone.

Metaphysically, we take possible worlds to be maximal consistent totalities of propositions, and propositions to be hyperintensional entities that are not identified with sets of worlds. In ZFC an unrestricted totality of propositions cannot be the domain of a set-sized structure, and worlds that are proper classes cannot be members of a set of worlds. We therefore develop the formal results over model-relative, set-sized domains of propositions.

\begin{definition}[Model]\label{def:model}
A \emph{model} is a structure
\[M=(P_M,\mathsf{neg},\mathsf{or},\mathsf{nec},\mathsf{good},\mathsf{evil},\mathsf{neut},I_M,A_M,W_M)\]
such that:
\begin{enumerate}
\item $P_M$ is a set, the set of \emph{propositions} of $M$, closed under the unary operations $\mathsf{neg}$, $\mathsf{nec}$, $\mathsf{good}$, $\mathsf{evil}$, $\mathsf{neut}$ and the binary operation $\mathsf{or}$;
\item $I_M$ assigns a proposition $I_M(p)\in P_M$ to each propositional variable $p$ and to the constant $\mathfrak{g}$;
\item $A_M\colon P_M\to V$ is the \emph{value assignment} of $M$ (Section~\ref{subsec:value-function});
\item $W_M$ is a non-empty set of subsets of $P_M$, the \emph{worlds} of $M$, such that for every $w\in W_M$ and all $p,q\in P_M$:
\begin{align*}
\mathsf{neg}(p)\in w &\iff p\notin w, \\
\mathsf{or}(p,q)\in w &\iff p\in w \text{ or } q\in w, \\
\mathsf{nec}(p)\in w &\iff p\in w' \text{ for every } w'\in W_M, \\
\mathsf{good}(p)\in w &\iff A_M(p)>_V A_M(\mathsf{neg}(p)), \\
\mathsf{evil}(p)\in w &\iff A_M(\mathsf{neg}(p))>_V A_M(p), \\
\mathsf{neut}(p)\in w &\iff A_M(p)=A_M(\mathsf{neg}(p)).
\end{align*}
\end{enumerate}
\end{definition}

The interpretation $\llbracket\cdot\rrbracket_M\colon\mathsf{WFF}\to P_M$ extends $I_M$ by recursion on formulas:
\begin{gather*}
\llbracket\neg\varphi\rrbracket_M=\mathsf{neg}(\llbracket\varphi\rrbracket_M),\qquad
\llbracket\varphi\vee\psi\rrbracket_M=\mathsf{or}(\llbracket\varphi\rrbracket_M,\llbracket\psi\rrbracket_M),\\
\llbracket\Box\varphi\rrbracket_M=\mathsf{nec}(\llbracket\varphi\rrbracket_M),\qquad
\llbracket\delta(\varphi)\rrbracket_M=\mathsf{good}(\llbracket\varphi\rrbracket_M),\\
\llbracket\varepsilon(\varphi)\rrbracket_M=\mathsf{evil}(\llbracket\varphi\rrbracket_M),\qquad
\llbracket\eta(\varphi)\rrbracket_M=\mathsf{neut}(\llbracket\varphi\rrbracket_M).
\end{gather*}
Satisfaction is membership: $M,w\models\varphi$ iff $\llbracket\varphi\rrbracket_M\in w$. The first three conditions on worlds yield the standard clauses for $\neg$, $\vee$ and $\Box$ in S5 with universal accessibility; in particular, $M,w\models\Box\varphi$ iff $\llbracket\varphi\rrbracket_M\in\bigcap W_M$. By the first condition, each world contains exactly one of $p$ and $\mathsf{neg}(p)$ for every $p\in P_M$; each world is therefore consistent and complete with respect to the operations of $M$, and no world is a proper subset of another.

\paragraph*{Scope} Metaphysically, worlds are proposition-level totalities. The formal results below are developed in ZFC over model-relative, set-sized proposition domains and proposition-set worlds. Maximal consistent sets of formulas may represent worlds where convenient, but they are not identified with worlds in the intended ontology. Since the object language is countable, it expresses at most $\aleph_0$ propositions in any model. We call a proposition of a model $M$ \emph{expressible} iff some formula expresses it in $M$; which propositions are expressible depends on $I_M$. The clauses of Definition~\ref{def:model} hold for all propositions of $M$. Unless we say otherwise, the further conditions that we place on models, and the statements that we derive from them, concern expressible propositions; they leave open which values the other propositions have. One may hold that the totality of propositions has the highest cardinality, namely the cardinality of the set of all objects. Developing that view rigorously requires a different background foundation, such as New Foundations with Urelements (NFU), introduced by Ronald \citet{jensen1968} and developed by Randall Holmes, among others, as an alternative to ZFC, or a class theory such as Morse--Kelley, together with an infinitary logic adequate to the larger propositional domain. We leave that development for future work; an NFU version would require a separate check that the definitions of $P_M$, $A_M$, satisfaction and revision are stratified.

\subsection{Value function}\label{subsec:value-function}

Let $\mathsf{WFF}$ be the set of well-formed formulas. A \emph{value assignment} for a model $M$ is a function $A_M\colon P_M\to V$, where $(V,\le_V)$ is a fixed totally ordered set of values with primitive ordering. We write $A\llbracket\varphi\rrbracket_M$ for $A_M(\llbracket\varphi\rrbracket_M)$, the value in $M$ of the proposition that $\varphi$ expresses. We omit the subscript $V$ of $\le_V$, $<_V$ and $>_V$ where no confusion arises.

The function \(A\) respects axioms governing value, negation, and modal operators. These axioms constrain but generally do not uniquely determine the relative ordering of all values.

For technical convenience, a well-ordered scale \((V,\leq_V)\) may be represented by order-embedding into ordinals, and a countable one by order-embedding into \([0,1]\subseteq\mathbb{R}\). Such representations are merely order-preserving encodings, not the values themselves. Numerals used as values in the examples below are encodings of this kind: they denote elements of $V$, not truth values, and only their order matters, except in Section~\ref{sec:domain}, where values are added. In two-valued constructions we write $\mathsf{lo}<_V\mathsf{hi}$ for two values. We assume that $V$ has at least two members and, where an example or a construction names values, that it contains them. Where we say that a condition on formulas fails in an example, we assume that the propositions that the example mentions are expressible by formulas. We prefer ordinal representation as it accommodates infinitary extensions.

\paragraph*{Local and global valuations}

Let \(\Gamma\subseteq\mathsf{WFF}\) be non-empty. The axioms \emph{fix the value ordering on \(\Gamma\)} iff for all \(\varphi,\psi\in\Gamma\), either \(A \llbracket\varphi\rrbracket_M \leq_V A \llbracket\psi\rrbracket_M \) or \(A \llbracket\psi\rrbracket_M \leq_V A \llbracket\varphi\rrbracket_M \) is entailed by the axioms.

\begin{itemize}
\item A valuation is \emph{locally constrained} iff there exists \(\Gamma\subsetneq\mathsf{WFF}\) such that the axioms fix the ordering on \(\Gamma\) and make one member of \(\Gamma\) more valuable than another, but do not fix the ordering on \(\mathsf{WFF}\).
\item A valuation is \emph{globally constrained} iff the axioms fix the ordering on all of \(\mathsf{WFF}\).
\end{itemize}

Local valuations arise naturally when we speak of good persons, good tools, or what is good for some purpose---comparisons restricted to a propositional fragment.

\paragraph*{Underdetermination of goodness}

\begin{lemma}[Underdetermination]
\label{lem:underdetermination}
Let \(p\) be a propositional variable. There are intended models \(M_1\) and \(M_2\) (Definition~\ref{def:intended}) such that \(M_1\models\delta(p)\) and \(M_2\models\delta(\neg p)\). Hence both \(A \llbracket p\rrbracket_M  >_V A \llbracket\neg p\rrbracket_M\) and \(A \llbracket\neg p\rrbracket_M  >_V A \llbracket p\rrbracket_M\) are compatible with the axioms, which are valid in every intended model (Section~\ref{subsec:soundness}).
\end{lemma}

\begin{proof}
Let \(W=\{w_1,w_2\}\), and interpret \(p\) and \(\mathfrak{g}\) as \(\{w_1\}\). The best-realization models of Proposition~\ref{prop:best} for \(v_1(w_1)=10\), \(v_1(w_2)=3\) and for \(v_2(w_1)=5\), \(v_2(w_2)=10\) are the required \(M_1\) and \(M_2\), since the world of greatest value is \(w_1\) in the first and \(w_2\) in the second.
\end{proof}

The ordering is fixed on some fragments: for a tautology \(\top\), Necessity Implies Goodness (Theorem~\ref{thm:necessity-goodness}) gives \(A \llbracket\neg\top\rrbracket_M <_V A \llbracket\top\rrbracket_M\). The valuations of intended models are therefore locally, not globally, constrained in the sense just defined. The Gap Theorem~\ref{thm:gap} uses this underdetermination: in every intended model exactly one of \(p\) and \(\neg p\) is good, but the axioms do not determine which.
\subsubsection{World-independence of valuation}\label{subsubsec:world-independence}

We now state and motivate a semantic constraint on admissible value assignments
which will be adopted for the intended models used in the sequel.

\begin{definition}[Valuational Independence (VI)]
An admissible model \(M\) (Definition~\ref{def:intended}) satisfies \emph{Valuational Independence} iff the
value assignment \(A\) of \(M\) is \emph{world-independent}: for every
\(\varphi\in\mathsf{WFF}\) and every pair of worlds \(w,w'\) in \(M\),
\[
A \llbracket\varphi\rrbracket_M \ \text{is the same at }w\text{ and at }w'.
\]
Equivalently, \(A\) is part of the model \(M\) but not a function of the
evaluation world: there is a single map $A_M\colon P_M\to V$ associated with
$M$, not a family $\{A_w\}_{w\in W_M}$.
\end{definition}

Every model in the sense of Definition~\ref{def:model} satisfies VI, because $A_M$ is a component of the model; the definition records the contrast with world-relative families $\{A_w\}_{w\in W_M}$.

\begin{proposition}[Semantic Independence]
\label{prop:semantic-independence}
Let \(M\) be an admissible model satisfying VI, so that \(\delta(\varphi)\)
holds at a world of \(M\) iff \(A \llbracket\varphi\rrbracket_M >_V A \llbracket\neg\varphi\rrbracket_M \)
(Section~\ref{subsec:evaluative-operators}).  Then for
every world \(w\in W_M\),
\[
M,w\models\delta(\varphi)\quad\Longleftrightarrow\quad
M,w'\models\delta(\varphi)\quad\text{for all }w'\in W_M,
\]
and hence
\[
M,w\models\delta(\varphi)\quad\Longrightarrow\quad M,w\models\Box\delta(\varphi).
\]
\end{proposition}

\begin{proof}
Immediate from the fact that the truth-condition for \(\delta(\varphi)\) is
stated purely in terms of the world-independent value assignment \(A\).
Concretely,
\[
M,w\models\delta(\varphi)\iff A \llbracket\varphi\rrbracket_M >_V A \llbracket\neg\varphi\rrbracket_M ,
\]
and the right-hand side does not mention \(w\); therefore it holds at every
world of \(M\), which yields the boxed implication.
\end{proof}

\paragraph*{Philosophical background: Necessity and world-independence of value}
Many metaethical views---despite disagreement about whether evaluative necessity is metaphysical, conceptual, or distinctively normative---converge on this idea: genuine evaluative facts do not vary across possible worlds merely in virtue of non-evaluative circumstances. If a proposition is good, it is good in every world where it is instantiated, not only relative to restricted background conditions. This appears in classical non-naturalism \citep{moore1903,Ross1930}, contemporary work on normative necessity (\citealt{Rosen2018} argues normative truths are invariant under counterfactual variation of non-normative facts), and robust realism (\citealt{enoch2011} and \citealt{Scanlon2014} maintain evaluative truths hold in virtue of value's structure rather than contingent natural features).

Below are three arguments showing VI is natural in the present framework and explaining why it belongs in the valuation section rather than as an independent modal axiom.

\begin{enumerate}
\item\textbf{Local goods vs. genuine goods.}  If valuations were world-relative (\(A=A_w\) varies with \(w\)), then \(\delta(\varphi)\) might express only that \(\varphi\) is optimal among alternatives available at a particular world---such local optima can be mere lesser evils. Goodness simpliciter is an absolute comparative notion requiring valuation across the full propositional domain, not a contextually restricted fragment. VI implements this by making value order world-independent.

\item\textbf{Emergence from world-relative valuations.}  Even beginning with world-relative assignments \(A_w\), reasonable aggregation produces world-independence. Given any order-preserving aggregator \(F\) (supremum, infimum, lexicographic combination), the map
      \[
      A \llbracket\varphi\rrbracket_M :=F\bigl(\{A_w(\varphi)\mid w\in W_M\}\bigr)
      \]
yields a global, world-independent valuation. Thus VI generalizes such aggregation procedures: it records the comparative value-order emerging once local comparisons are unified.

      VI does not make every such aggregator compatible with the disjunction clauses of Section~\ref{subsubsec:disjunction}. Let each world $w$ carry a value $v(w)$. Taking the supremum of $v(w)$ over the worlds that satisfy $\varphi$ gives the best-realization valuation of Proposition~\ref{prop:best}, which satisfies those clauses when a single world has the greatest value and, in an infinite model, that value exceeds the supremum of the values of all other worlds (Remark~\ref{rem:best-scope}). Taking the infimum over the same worlds, with contradictions assigned the least value, violates condition~1 of Section~\ref{subsubsec:disjunction} and Distribution, the first of those clauses, in every model with at least three worlds and a unique worst world.

      The argument rests on a premise that we make explicit: world-relative valuations are less contentious than a global valuation, and a global valuation can be constructed from them. The premise parallels the treatment of necessity in possible-worlds semantics, which does not posit necessary truth as primitive but obtains it by generalizing over worlds, as what holds at every world. Best realization is a construction of this kind. Put $A_w(\varphi)=v(w)$ if $M,w\models\varphi$ and $A_w(\varphi)=\bot_V$ otherwise, where $\bot_V$ lies below every $v(w)$; then the best-realization value of $\varphi$ is $\sup\{A_w(\varphi) : w\in W_M\}$, the instance of the map above with $F$ the supremum. VI alone does not secure the disjunction clauses: the majority model of Example~\ref{ex:majority} satisfies VI but violates them. The clauses can also be lost when domain-relative valuations are aggregated proposition by proposition rather than world by world (Section~\ref{sec:domain}).

\item\textbf{Hyperintensional propositions.} Worlds are maximally consistent collections of propositions, but propositions are hyperintensional entities, not identified with their extensions (sets of worlds). We write \(p\in w\) for `\(p\) is true at \(w\)' and say `\(p\) exists at \(w\)' iff \(p\) has definite truth-value at \(w\). Since propositions are primitive fine-grained entities evaluable at every world (as true or false), their value is coherently regarded as world-independent.
\end{enumerate}

\paragraph*{Remark (scope)}
VI is a semantic constraint on intended models, compatible with keeping the object-level axiom system \(\mathsf{AL}\) weak. One may either (i) add VI as an explicit axiom/schema, or (ii) keep VI as a metatheoretic constraint on admissible models (our stance).
\subsection{Evaluative operators}\label{subsec:evaluative-operators}

The semantics of the evaluative operator \(\delta\) is given by the
following clause: for every world \(w\in W_M\),
\begin{equation*}
M, w \models \delta(\varphi)
\quad\Longleftrightarrow\quad
A\llbracket \varphi \rrbracket_M
>
A\llbracket \neg\varphi \rrbracket_M,
\end{equation*}
\begin{equation*}
M, w \models \varepsilon(\varphi)
\quad\Longleftrightarrow\quad
A\llbracket \neg\varphi \rrbracket_M
>
A\llbracket \varphi \rrbracket_M,
\end{equation*}
\begin{equation*}
M, w \models \eta(\varphi)
\quad\Longleftrightarrow\quad
A\llbracket \neg\varphi \rrbracket_M
=
A\llbracket \varphi \rrbracket_M.
\end{equation*}

These clauses agree with Brogan's definitions of `good', `bad' and `indifferent' \citep[98--99]{Brogan1919}: something is good iff its existing is better than its not existing, bad iff its not existing is better than its existing, and indifferent iff the two are equal in value. Here an arbitrary proposition and its negation take the place of the existence and the non-existence of a thing.

\paragraph*{Double negation} We require of every model that
\[
\text{(DN)}\qquad A\llbracket\neg\neg\varphi\rrbracket_M=A\llbracket\varphi\rrbracket_M\qquad\text{for every formula }\varphi .
\]
Hyperintensionality permits $\llbracket\neg\neg\varphi\rrbracket_M\neq\llbracket\varphi\rrbracket_M$; (DN) requires only that the two propositions have the same value. Without (DN) the clauses above do not yield $\varepsilon(\varphi)\leftrightarrow\delta(\neg\varphi)$: if $A\llbracket\varphi\rrbracket_M>_V A\llbracket\neg\varphi\rrbracket_M>_V A\llbracket\neg\neg\varphi\rrbracket_M$, then both $\delta(\varphi)$ and $\delta(\neg\varphi)$ hold. With (DN), $M,w\models\varepsilon(\varphi)$ iff $M,w\models\delta(\neg\varphi)$; Sections~\ref{subsubsec:disjunction}, \ref{sec:meta-properties} and~\ref{sec:axiomatics} use this equivalence. (DN) is the only identity of value between necessarily equivalent formulas that the Ideal World Theorem~\ref{thm:ideal} and the soundness proofs of Section~\ref{subsec:soundness} assume. It does not follow from the clauses for $\delta$, $\varepsilon$ and $\eta$. It does follow from the monotonicity condition (MV) of Definition~\ref{def:intended}, which gives the same value to any two formulas that are necessarily equivalent in $M$; but these results use (MV) only to obtain Common Conditions and No Necessary Evil (Definitions~\ref{def:common-conditions} and~\ref{def:no-necessary-evil}), two of the principles from which it follows that necessity implies goodness (Theorem~\ref{thm:necessity-goodness}). Nor do necessary truths need a separate stipulation of equal value: any two of them necessarily imply each other, so (MV) gives them the same value in every intended model (Theorem~\ref{cor:necessary-goods-equal}).

We will refer to the principle that every proposition has exactly one of the statuses (good, evil, neutral) as \emph{Trichotomy}. Values attach to propositions, not to their linguistic vehicles: $A\llbracket\varphi\rrbracket_M$ is the value of the proposition that $\varphi$ expresses in $M$.

\paragraph*{Factivity and the comparative reading}
Natural language `it is good that $\varphi$' is factive: it presupposes
$\varphi$ \citep[170]{Goble1990-GOBALO}. Our operator $\delta$ is not.
The semantic clause compares the value of $\varphi$'s being true with the
value of $\varphi$'s being false, and may hold when $\varphi$ is false.
This is deliberate: $\delta(\varphi)$ formalizes `it is better that
$\varphi$ than that $\neg\varphi$', a comparative claim applicable to
counterfactuals and unrealized states of affairs uniformly.

For contexts requiring factivity, one may define a compound operator
$\delta^f(\varphi) := \delta(\varphi) \land \varphi$, true exactly when
$\varphi$ is true and its truth is more valuable than its falsity. This
is analogous to how classical object-based goodness---`$x$ is good'---is
retrievable from the propositional framework: $x$ is good (classically)
iff the proposition `$x$ exists' is good (propositionally) and $x$
does in fact exist. The primitive operator $\delta$ remains
non-factive for reasons of generality. All results below are stated for
$\delta$, and not all of them carry over to $\delta^f$. Suppose, for example,
that $\varphi$ is good but false at a world and that $\psi$ is true there but
evil. In an intended model (Definition~\ref{def:intended}) $\varphi\lor\psi$ is
then good, and it is true at that world; so $\delta^f(\varphi\lor\psi)$ holds
there although neither $\delta^f(\varphi)$ nor $\delta^f(\psi)$ does.
\subsection{Necessitation and complex expressions}\label{subsec:necessitation}

Complex expressions include conjunctions, disjunctions, implications,
equivalences, and negations.  The primary object of deduction in the
present setting will be the \emph{value relations} associated with such
complex expressions (for example, what it means for a conjunction,
implication, or equivalence to be `good' or `evil').  The guiding semantic
idea is that necessary truths are evaluatively privileged; in particular,
all tautologies are good.  We do not assume this.  We first state the
principles from which it follows, and then prove it as a theorem (Necessity
Implies Goodness, Theorem~\ref{thm:necessity-goodness}).

\subsubsection*{The purpose of the principles}

The semantic principles of this paper are a kind of ostensive definition. With them we point to the structure that we are interested in, the one that the intended models of Section~\ref{subsec:intended} share, and we use `good' for a place in it. We do not claim that the word is always used in this way. We are interested in this structure for three reasons, which Section~\ref{sec:meta-properties} develops.

First, goodness is the final arbiter in it. If we understood goodness as anything less, two goods could be incompatible, and we would need a broader notion to adjudicate between them. This notion of goodness is not new in philosophy. For Plato, the good is what every soul pursues and for the sake of which it does all that it does (\emph{Republic}~505d--e), and it is perfect and sufficient (\emph{Philebus}~20c--d).

Secondly, nothing is neutral in it. This suits large systems, in which small differences lead to big changes. Where the causal structure is dense enough, every detail makes a difference to something that matters; and because causal support is not monotonic, even what does not contribute to a good must not interfere with it.

Thirdly, the structure suits aesthetic value. Beauty is a matter of completion: in a finished work no part is indifferent to the value of the whole. Such a work is a sort of organic whole; Moore discusses a related notion \citep[\S\S~18--19]{moore1903}.

\subsubsection*{The semantic principles}

Let $M$ be a model. We write $M\models\varphi$ when $\varphi$ holds at every world of $M$. We say that a formula $\varphi$ is \emph{good in} $M$ when $\delta(\varphi)$ holds at every world of $M$, which by VI is the case if it holds at one, and we use `evil in $M$' and `neutral in $M$' in the same way. By the clauses of Section~\ref{subsec:evaluative-operators}, $\varphi$ is not neutral in $M$ iff $A\llbracket\varphi\rrbracket_M\neq A\llbracket\neg\varphi\rrbracket_M$, and it is not evil in $M$ iff $A\llbracket\varphi\rrbracket_M\ge_V A\llbracket\neg\varphi\rrbracket_M$. A \emph{necessary truth} of $M$ is a formula that holds at every world of $M$. A formula $\psi$ \emph{follows from} $\varphi$ in $M$, and is a condition of $\varphi$ there, iff $M\models\Box(\varphi\to\psi)$. The following three principles are conditions on $M$, not formulas of the object language.

\begin{definition}[Non-Degeneracy]\label{def:non-degeneracy}
A model $M$ satisfies \emph{Non-Degeneracy} iff some formula is not neutral in $M$, that is, iff for some formula $\varphi$
\[
A\llbracket\varphi\rrbracket_M\neq A\llbracket\neg\varphi\rrbracket_M .
\]
\end{definition}

\begin{definition}[Common Conditions]\label{def:common-conditions}
A model $M$ satisfies \emph{Common Conditions} iff the following holds: if some formula is not neutral in $M$, then every formula that follows in $M$ from each formula that is not neutral in $M$ is itself not neutral in $M$. That is, if $M$ satisfies Non-Degeneracy, then for every formula $\varphi$
\[
\forall\psi\,\bigl(A\llbracket\psi\rrbracket_M\neq A\llbracket\neg\psi\rrbracket_M\ \Longrightarrow\ M\models\Box(\psi\to\varphi)\bigr)\ \Longrightarrow\ A\llbracket\varphi\rrbracket_M\neq A\llbracket\neg\varphi\rrbracket_M .
\]
\end{definition}

\begin{definition}[No Necessary Evil]\label{def:no-necessary-evil}
A model $M$ satisfies \emph{No Necessary Evil} iff no necessary truth of $M$ is evil in $M$, that is, iff for every formula $\varphi$
\[
M\models\Box\varphi\ \Longrightarrow\ A\llbracket\varphi\rrbracket_M\ge_V A\llbracket\neg\varphi\rrbracket_M .
\]
\end{definition}

Non-Degeneracy says that not everything is indifferent; the formula that is not neutral may be contingent. Common Conditions concerns the conditions without which nothing good and nothing evil is the case, and it says that they are not neutral either. In a structure in which even small differences matter, a condition on which everything of value depends is not indifferent itself. No Necessary Evil belongs to the notion of a final arbiter. If a necessary truth were evil, its negation would be good, by (DN). This good could not be realized, so it would be incompatible with every other good, and we would need a broader notion to adjudicate between them.

By a `necessary evil' one can also mean an evil that goods require. Our principle excludes an evil formula $\varphi$ that every good formula requires: by (DN) $\neg\varphi$ is good, and a formula that follows from its own negation holds at every world. That no good formula at all requires an evil one is a stronger claim. Given (DN), it says that no two goods are incompatible, and in intended models it follows from the monotonicity of value (Exclusivity Theorem~\ref{thm:lpp-argument}).

\subsubsection*{Necessity implies goodness}

\begin{theorem}[Necessity Implies Goodness]\label{thm:necessity-goodness}
Let $M$ be a model.
\begin{enumerate}
\item If $M$ satisfies Non-Degeneracy, Common Conditions and No Necessary Evil (Definitions~\ref{def:non-degeneracy}--\ref{def:no-necessary-evil}), then for every formula $\varphi$ and every world $w$ of $M$
\begin{equation*}
M, w \models \Box\varphi \quad \Longrightarrow \quad A\llbracket \varphi \rrbracket_M >_V A\llbracket \neg\varphi \rrbracket_M ,
\end{equation*}
that is, every necessary truth of $M$ is good in $M$.
\item Conversely, if every necessary truth of $M$ is good in $M$, then $M$ satisfies the three principles.
\item If $M$ satisfies the monotonicity condition (MV) of Definition~\ref{def:intended}, then it satisfies (DN), Common Conditions and No Necessary Evil.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $M,w\models\Box\varphi$. Then $\varphi$ is a necessary truth of $M$.
\begin{enumerate}
\item[(N1)] Some formula is not neutral in $M$, by Non-Degeneracy.
\item[(N2)] $\varphi$ follows in $M$ from every formula, since it holds at every world.
\item[(N3)] So $\varphi$ is not neutral in $M$: this follows from (N1) and (N2) by Common Conditions.
\item[(N4)] $\varphi$ is not evil in $M$, by No Necessary Evil.
\item[(N5)] So $\varphi$ is good in $M$: this follows from (N3) and (N4), because every formula is good, evil or neutral in $M$.
\end{enumerate}

(2) Let every necessary truth of $M$ be good in $M$. Then none is evil, which is No Necessary Evil. A tautology $\top$ is good, which gives Non-Degeneracy. If $\varphi$ follows from each formula that is not neutral, it follows from $\top$; so it is a necessary truth, and it is good. This gives Common Conditions.

(3) By (MV), $\varphi$ and $\neg\neg\varphi$ have the same value, which is (DN). A necessary truth $\varphi$ follows from $\neg\varphi$; so $A\llbracket\neg\varphi\rrbracket_M\le_V A\llbracket\varphi\rrbracket_M$, and $\varphi$ is not evil. For Common Conditions, let $\psi$ be a formula that is not neutral, and let $\varphi$ follow from each such formula. By (DN), $\neg\psi$ is not neutral either. So $\varphi$ follows both from $\psi$ and from $\neg\psi$, and it is a necessary truth. Hence $\varphi$ follows from every formula, and every formula follows from $\neg\varphi$. By (MV), the values of all formulas lie between $A\llbracket\neg\varphi\rrbracket_M$ and $A\llbracket\varphi\rrbracket_M$. If $\varphi$ were neutral, they would all be equal, and $\psi$ would be neutral. So $\varphi$ is not neutral.
\end{proof}

We also use the name of the theorem for the condition that it establishes: a model satisfies \emph{Necessity Implies Goodness} iff every necessary truth of the model is good in it. Intended models satisfy the condition, because Definition~\ref{def:intended} requires Non-Degeneracy and (MV), and (MV) yields the other two principles.

The theorem is analogous in spirit to the necessitation rule of modal
proof theory (`if \(\vdash\varphi\) then \(\vdash\Box\varphi\)') and to the
corresponding structural behaviour in deontic logic (`if \(\vdash\varphi\)
then \(\vdash \mathsf{OB}(\varphi)\)').  The crucial difference is that those are
\emph{inference rules} justified syntactically, whereas the theorem concerns
models and rests on semantic principles.  Section~\ref{sec:axiomatics} derives
the corresponding schema of the object language, \(\Box\varphi\rightarrow\delta(\varphi)\),
from the axioms (Necessity Implies Goodness in $\mathsf{AL}$,
Theorem~\ref{thm:necessity-goodness-full}).  The derivation has the form of the
argument (N1)--(N5): BP, A3, CW and NW yield that necessary truths are not
neutral, and A2 is the counterpart of No Necessary Evil.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth, val/.style={circle, fill, inner sep=1.2pt}, head/.style={anchor=base, align=center}, foot/.style={anchor=north, align=center}]
\foreach \x in {0,4.3,8.6} \draw[->] (\x,0) -- (\x,3);
\node[head] at (0,3.3) {$\top$ is evil};
\node[head] at (4.3,3.3) {$\top$ is neutral};
\node[head] at (8.6,3.3) {$\top$ is good};
\foreach \y/\t in {2.25/{\neg\top}, 0.75/{\top}}
  \node[val, label={[label distance=1pt]right:$\t$}] at (0,\y) {};
\foreach \y/\t in {2.4/{\varphi,\ \neg\varphi}, 1.5/{\top,\ \neg\top}, 0.6/{\psi,\ \neg\psi}}
  \node[val, label={[label distance=1pt]right:$\t$}] at (4.3,\y) {};
\foreach \y/\t in {2.65/{\top}, 2.05/{\varphi}, 1.5/{\psi,\ \neg\psi}, 0.95/{\neg\varphi}, 0.35/{\neg\top}}
  \node[val, label={[label distance=1pt]right:$\t$}] at (8.6,\y) {};
\node[foot] at (0,-0.2) {An impossible proposition\\ is good. This is excluded\\ by No Necessary Evil.};
\node[foot] at (4.3,-0.2) {By Common Conditions\\ everything is neutral. This is\\ excluded by Non-Degeneracy.};
\node[foot] at (8.6,-0.2) {This is the case that\\ the three principles leave.};
\end{tikzpicture}
\caption{The proof that necessity implies goodness (Theorem~\ref{thm:necessity-goodness}) as a distinction of three cases. The upward arrows are the scale of values, $\top$ is a necessary truth, and $\varphi$ and $\psi$ are contingent.}
\label{fig:necessity-goodness}
\end{figure}

Figure~\ref{fig:necessity-goodness} shows the argument as a distinction of cases. If a necessary truth $\top$ were neutral, its neutrality would spread to every proposition, by Common Conditions. (MV) shows why: it places all values between those of $\neg\top$ and $\top$, so that they coincide if these two do. The neutrality of a contingent proposition does not spread in this way. In the model $M_3$ of the gap with neutrality (Proposition~\ref{prop:gap-neutrality}), which satisfies (MV), contingent propositions are neutral and $\top$ is good.

By~(2), the three principles together are exactly as strong as Necessity Implies Goodness, and none of them follows from the other two. If all propositions have the same value, only Non-Degeneracy fails. If all necessary and all impossible propositions have one value, and some contingent formula is better than its negation, only Common Conditions fails. If we reverse the order of values in a model that satisfies all three principles, only No Necessary Evil fails; for the other two do not distinguish good from evil. Given (DN), Common Conditions applies to necessary truths only, because whatever follows both from a formula and from its negation is one. Its point is that it does not mention necessity: it gives a reason why necessary truths are not neutral.

Given Common Conditions and No Necessary Evil, it is enough that one necessary truth is good. The following conditions on $M$ are then equivalent: every necessary truth is good; some necessary truth is good; some formula is good; Non-Degeneracy. Each of them implies the next, and by~(1) the last implies the first. Examples of a single good necessary truth are that goodness is possible, or that something exists. The first is a necessary truth as soon as something is good: if $\varphi$ is good in $M$, then $\Diamond\delta(\varphi)$ holds at every world of $M$, by VI. The second is one only if it is necessary that something exists. Definition~\ref{def:intended} requires the weakest of the four conditions, Non-Degeneracy. In intended models, moreover, whatever follows from a good is good, by (MV). If we read this for all propositions, expressible or not, it is good that goodness is exemplified, in the sense that some good proposition is true; for this follows from each good proposition.

Two readings of the theorem have to be avoided. `Follows from' stands for strict implication. A necessary truth is a condition of everything in this sense only, and it need not contribute to any good. Nor does the theorem say that necessary truths are valuable in themselves. The operator $\delta$ is comparative (Section~\ref{subsec:evaluative-operators}), and the theorem says that it is better that a necessary truth holds than that it does not.

\subsubsection{Negation}

\begin{align*}
M,w\models\neg\delta(\varphi) &\iff M,w\models\eta(\varphi)\ \text{or}\ M,w\models\varepsilon(\varphi),\\
M,w\models\neg\varepsilon(\varphi) &\iff M,w\models\eta(\varphi)\ \text{or}\ M,w\models\delta(\varphi),\\
M,w\models\neg\eta(\varphi) &\iff M,w\models\delta(\varphi)\ \text{or}\ M,w\models\varepsilon(\varphi).
\end{align*}
\subsubsection{Disjunction}\label{subsubsec:disjunction}

\begin{definition}[Disjunction Semantics]\label{def:distribution}
A model $M$ satisfies \emph{Distribution} iff for all formulas $\varphi$ and $\psi$ and every world $w$ of $M$
\[
M, w \models \delta(\varphi \lor \psi) \iff A\llbracket\varphi\rrbracket_M >_V A\llbracket\neg\varphi\rrbracket_M \text{ or } A\llbracket\psi\rrbracket_M >_V A\llbracket\neg\psi\rrbracket_M .
\]
It satisfies the \emph{clause for evil disjunctions} iff for all $\varphi$ and $\psi$ and every $w$
\[
M, w \models \varepsilon(\varphi \lor \psi) \iff A\llbracket\varphi\rrbracket_M <_V A\llbracket\neg\varphi\rrbracket_M \text{ and } A\llbracket\psi\rrbracket_M <_V A\llbracket\neg\psi\rrbracket_M .
\]
The two clauses together are the \emph{disjunction semantics}.
\end{definition}

We call the first clause Distribution because it says that goodness distributes over disjunction: a disjunction is good if and only if at least one disjunct is good. The second clause says that a disjunction is evil if and only if both disjuncts are evil.

\paragraph*{Justification}

This semantics is not introduced as an additional axiom, but as a constraint on
how the evaluative status of a compound proposition is determined by the
evaluative status of its immediate parts. The guiding boundary conditions are:

\begin{enumerate}
    \item Conjunction is logically stronger than disjunction:
    \[
        \models \delta(\varphi \wedge \psi) \rightarrow \delta(\varphi \lor \psi).
    \]

    \item Disjunction is logically weaker than conjunction:
    \[
        \not\models \delta(\varphi \lor \psi) \rightarrow \delta(\varphi \wedge \psi).
    \]

    \item By trichotomy, no proposition can be good and neutral, good and evil,
    or neutral and evil at once.
\end{enumerate}

Conditions 1--3 are necessary for the clauses, condition~2 in models that satisfy Non-Degeneracy, but they are not sufficient. Taken together with trichotomy, the clauses determine the status of a disjunction from the statuses of its disjuncts, as Table~\ref{tab:disjunction} shows.
\begin{table}[ht]
\centering
\begin{tabular}{c|ccc}
 & $\delta(\psi)$ & $\eta(\psi)$ & $\varepsilon(\psi)$\\\hline
$\delta(\varphi)$ & $\delta$ & $\delta$ & $\delta$\\
$\eta(\varphi)$ & $\delta$ & $\eta$ & $\eta$\\
$\varepsilon(\varphi)$ & $\delta$ & $\eta$ & $\varepsilon$
\end{tabular}
\caption{The status of $\varphi\lor\psi$, given the statuses of $\varphi$ (rows) and of $\psi$ (columns), by the disjunction clauses and trichotomy}
\label{tab:disjunction}
\end{table}
The table is a consequence of the clauses, not an argument for them. Its rows and columns for $\eta$ are vacuous in intended models, where no proposition is neutral (Semantic Universal Non-Neutrality, Proposition~\ref{prop:semantic-universal-nonneutral}); they record how the clauses behave in models that violate Necessity Implies Goodness.

\paragraph*{Status of the clauses} The disjunction clauses are a substantive semantic principle of $\mathsf{AL}$. Conditions 1--3, VI and Necessity Implies Goodness hold in models that violate both clauses. Like the principles from which Necessity Implies Goodness follows, the clauses point to the structure that we are interested in, and we do not claim that every conception of value satisfies them. Together with Necessity Implies Goodness they are equivalent to two conditions on conflicts between goods, absence of conflict and completion (Proposition~\ref{prop:two-conditions}). Section~\ref{sec:meta-properties} says why this structure is of interest to axiology. To state models that violate the clauses briefly, we use the following construction.

\begin{definition}[Intensional Models]\label{def:intensional}
Let $W$ be a non-empty finite set and $a\colon\mathcal{P}(W)\to V$ any function. The \emph{intensional model} $M(W,a)$ has $P_M=\mathcal{P}(W)$, $\mathsf{neg}(W_1)=W\setminus W_1$, $\mathsf{or}(W_1,W_2)=W_1\cup W_2$, $\mathsf{nec}(W_1)=W$ if $W_1=W$ and $\mathsf{nec}(W_1)=\emptyset$ otherwise, $\mathsf{good}(W_1)=W$ if $a(W_1)>_V a(W\setminus W_1)$ and $\mathsf{good}(W_1)=\emptyset$ otherwise (and likewise for $\mathsf{evil}$ and $\mathsf{neut}$), $A_M=a$, and $W_M=\{\hat w : w\in W\}$, where $\hat w=\{W_1\subseteq W : w\in W_1\}$; $I_M$ is arbitrary.
\end{definition}

$M(W,a)$ is a model (Definition~\ref{def:model}) and satisfies (DN). We identify $\hat w$ with $w$; then $M,w\models\varphi$ iff $w\in\llbracket\varphi\rrbracket_M$. Intensional models identify each proposition with its set of worlds, so that all necessary propositions, evaluative and descriptive, coincide. We use them as countermodels only; in the intended ontology a proposition is associated with its set of worlds without being identical to it.

\begin{example}[Majority Model]\label{ex:majority}
Let $W=\{w_1,w_2,w_3\}$, and let $a(W_1)=\mathsf{hi}$ if $W_1$ has at least two members and $a(W_1)=\mathsf{lo}$ otherwise. The model $M(W,a)$ satisfies Necessity Implies Goodness, conditions 1--3 and the Local Peak Property (Definition~\ref{def:lpp}), and none of its propositions is neutral. Its propositions $\{w_1\}$ and $\{w_2\}$ are evil, but their disjunction $\{w_1,w_2\}$ is good, so both disjunction clauses fail.
\end{example}

The following theorem identifies what Distribution adds. We write $M\models\delta(\varphi)$ when $\delta(\varphi)$ holds at some, and hence by VI at every, world of $M$, and we take $\varphi\to\psi$ and $\varphi\wedge\psi$ to abbreviate $\neg\varphi\vee\psi$ and $\neg(\neg\varphi\vee\neg\psi)$.

\begin{theorem}[Ideal World]\label{thm:ideal}
Let $M$ be a model that satisfies (DN), Necessity Implies Goodness and Distribution, that is,
\[
M\models\delta(\varphi\vee\psi)\iff M\models\delta(\varphi)\text{ or }M\models\delta(\psi)\qquad\text{for all }\varphi,\psi,
\]
and let $G_M=\{\varphi\in\mathsf{WFF} : M\models\delta(\varphi)\}$. Then:
\begin{enumerate}
\item for every $\varphi$, exactly one of $\varphi$ and $\neg\varphi$ belongs to $G_M$;
\item if $\varphi\in G_M$ and $M\models\Box(\varphi\to\psi)$, then $\psi\in G_M$;
\item if $\varphi,\psi\in G_M$, then $\varphi\wedge\psi\in G_M$; and no formula false at every world of $M$ belongs to $G_M$;
\item every finite subset of $G_M$ is satisfied at some single world of $M$;
\item if $W_M$ is finite, there is a world $w^*\in W_M$ such that, for every $\varphi$, $M\models\delta(\varphi)$ iff $M,w^*\models\varphi$;
\item $M\models\varepsilon(\varphi\vee\psi)$ iff $M\models\varepsilon(\varphi)$ and $M\models\varepsilon(\psi)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The formula $\varphi\vee\neg\varphi$ holds at every world, so Necessity Implies Goodness gives $\varphi\vee\neg\varphi\in G_M$, and Distribution gives $\varphi\in G_M$ or $\neg\varphi\in G_M$. If both held, then $A\llbracket\varphi\rrbracket_M>_V A\llbracket\neg\varphi\rrbracket_M>_V A\llbracket\neg\neg\varphi\rrbracket_M=A\llbracket\varphi\rrbracket_M$ by (DN), which is impossible in a total order.

(2) The formula $\Box(\varphi\to\psi)$ is $\Box(\neg\varphi\vee\psi)$, so Necessity Implies Goodness gives $\neg\varphi\vee\psi\in G_M$, and Distribution gives $\neg\varphi\in G_M$ or $\psi\in G_M$. Since $\varphi\in G_M$, (1) excludes $\neg\varphi\in G_M$.

(3) Suppose that $\varphi,\psi\in G_M$ and $\varphi\wedge\psi\notin G_M$. By (1), $\neg(\varphi\wedge\psi)\in G_M$. Since $\Box(\neg(\varphi\wedge\psi)\to(\neg\varphi\vee\neg\psi))$ holds in $M$, (2) gives $\neg\varphi\vee\neg\psi\in G_M$, and Distribution gives $\neg\varphi\in G_M$ or $\neg\psi\in G_M$, which contradicts (1). If $\chi$ is false at every world, then $\Box(\chi\to\theta)$ holds in $M$ for every $\theta$; so $\chi\in G_M$ would, by (2), place every formula and its negation in $G_M$, which contradicts (1).

(4) By (3), the conjunction of a finite subset of $G_M$ belongs to $G_M$ and is therefore true at some world.

(5) Suppose that every world falsifies some member of $G_M$, and choose for each world $w$ such a member $\varphi_w$. Since $W_M$ is finite, (3) places the conjunction of the formulas $\varphi_w$ in $G_M$; but that conjunction is false at every world, which contradicts (3). Hence some world $w^*$ satisfies every member of $G_M$. If $M,w^*\models\varphi$ and $\varphi\notin G_M$, then $\neg\varphi\in G_M$ by (1), so $M,w^*\models\neg\varphi$, which is impossible. Hence $G_M=\{\varphi : M,w^*\models\varphi\}$.

(6) By (DN), $M\models\varepsilon(\chi)$ iff $A\llbracket\neg\chi\rrbracket_M>_V A\llbracket\neg\neg\chi\rrbracket_M$ iff $\neg\chi\in G_M$. Hence $M\models\varepsilon(\varphi\vee\psi)$ iff $\neg(\varphi\vee\psi)\in G_M$, iff $\varphi\vee\psi\notin G_M$ by (1), iff $\varphi\notin G_M$ and $\psi\notin G_M$ by Distribution, iff $\neg\varphi\in G_M$ and $\neg\psi\in G_M$ by (1), iff $M\models\varepsilon(\varphi)$ and $M\models\varepsilon(\psi)$.
\end{proof}

\begin{remark}[The Ideal]\label{rem:ideal}
Under (DN) and Necessity Implies Goodness, Distribution thus makes the good propositions a maximal consistent set, which we call the \emph{ideal} of $M$; in a finite model it is the set of truths of a single world $w^*$. Conversely, for every finite $W$ and $w^*\in W$, the intensional model with $a(W_1)=\mathsf{hi}$ if $w^*\in W_1$ and $a(W_1)=\mathsf{lo}$ otherwise satisfies (DN), Necessity Implies Goodness and both disjunction clauses. Goodness simpliciter in $\mathsf{AL}$ is therefore truth at the ideal: $\delta(\varphi)$ says that $\varphi$ holds at the ideal, and Semantic Universal Non-Neutrality (Proposition~\ref{prop:semantic-universal-nonneutral}) says that every proposition is true or false there. The clause for evil disjunctions adds nothing to Distribution. In an infinite model the ideal need not be realized at any world: let $P_M$ consist of the finite and cofinite subsets of $\mathbb{N}$, let the worlds be the natural numbers as in Definition~\ref{def:intensional}, and let $A_M(W_1)=\mathsf{hi}$ if $W_1$ is cofinite and $A_M(W_1)=\mathsf{lo}$ otherwise. Theorem~\ref{thm:ideal-extension} shows that the ideal can nevertheless always be realized by adding a single world.
\end{remark}

\begin{theorem}[Ideal-World Extension]\label{thm:ideal-extension}
Let $M$ be a model that satisfies (DN), Necessity Implies Goodness and Distribution, and in which every proposition is $\llbracket\varphi\rrbracket_M$ for some formula $\varphi$. Let
\[
w^*=\{p\in P_M : A_M(p)>_V A_M(\mathsf{neg}(p))\},
\]
and let $M^*$ be the structure that differs from $M$ only in having $W_M\cup\{w^*\}$ as its set of worlds. Then:
\begin{enumerate}
\item $M^*$ is a model, and it satisfies (DN), Necessity Implies Goodness and Distribution;
\item for every formula $\varphi$ and every $w\in W_M$, $M^*,w\models\varphi$ iff $M,w\models\varphi$; and a formula is valid in $M^*$ iff it is valid in $M$;
\item for every formula $\varphi$, $M^*\models\delta(\varphi)$ iff $M^*,w^*\models\varphi$.
\end{enumerate}
\end{theorem}

\begin{proof}
By the clause for $\delta$, $\llbracket\varphi\rrbracket_M\in w^*$ iff $M\models\delta(\varphi)$, for every formula $\varphi$. Since every proposition is expressible, it suffices to check the conditions on models (Definition~\ref{def:model}) for propositions $\llbracket\varphi\rrbracket_M$ and $\llbracket\psi\rrbracket_M$.

The new world does not change what holds at every world. If $\llbracket\varphi\rrbracket_M$ belongs to every world of $M$, then $M,w\models\Box\varphi$ for every $w\in W_M$, so Necessity Implies Goodness gives $M\models\delta(\varphi)$, that is, $\llbracket\varphi\rrbracket_M\in w^*$. Hence $\bigcap(W_M\cup\{w^*\})=\bigcap W_M$. The condition for $\mathsf{nec}$ therefore continues to hold at the worlds of $M$, and the other conditions do not refer to the set of worlds; so the worlds of $M$ remain worlds of $M^*$, with the same members.

At $w^*$, the condition for $\mathsf{neg}$ is the Ideal World Theorem~\ref{thm:ideal}(1), and the condition for $\mathsf{or}$ is Distribution. For $\mathsf{nec}$: if $\llbracket\varphi\rrbracket_M\in\bigcap W_M$, then $\Box\varphi$ holds at every world of $M$, so Necessity Implies Goodness gives $M\models\delta(\Box\varphi)$, and $\llbracket\Box\varphi\rrbracket_M\in w^*$; otherwise $\neg\Box\varphi$ holds at every world, so Necessity Implies Goodness gives $M\models\delta(\neg\Box\varphi)$, and Theorem~\ref{thm:ideal}(1) gives $\llbracket\Box\varphi\rrbracket_M\notin w^*$. For $\mathsf{good}$: if $M\models\delta(\varphi)$, then $\delta(\varphi)$ holds at every world of $M$, so Necessity Implies Goodness gives $M\models\delta(\delta(\varphi))$, and $\llbracket\delta(\varphi)\rrbracket_M\in w^*$; otherwise $\neg\delta(\varphi)$ holds at every world, so Necessity Implies Goodness gives $M\models\delta(\neg\delta(\varphi))$, and Theorem~\ref{thm:ideal}(1) gives $\llbracket\delta(\varphi)\rrbracket_M\notin w^*$. The conditions for $\mathsf{evil}$ and $\mathsf{neut}$ follow in the same way. Hence $M^*$ is a model.

$M^*$ has the propositions and the value assignment of $M$, so it satisfies (DN) and Distribution. Since $\bigcap(W_M\cup\{w^*\})=\bigcap W_M$, a formula $\Box\varphi$ holds in $M^*$ iff it holds in $M$, and so $M^*$ satisfies Necessity Implies Goodness. This proves~(1) and the first part of~(2). If $\varphi$ is valid in $M$, then $M\models\Box\varphi$, so $M\models\delta(\varphi)$ by Necessity Implies Goodness, and $M^*,w^*\models\varphi$; hence $\varphi$ is valid in $M^*$, which completes~(2). Finally, $M^*,w^*\models\varphi$ iff $\llbracket\varphi\rrbracket_M\in w^*$ iff $M\models\delta(\varphi)$ iff $M^*\models\delta(\varphi)$, which is~(3).
\end{proof}

The hypothesis that every proposition is expressible costs nothing: the expressible propositions are closed under the operations of $M$, and restricting $P_M$ and each world to them yields a model whose worlds satisfy the same formulas as the corresponding worlds of $M$. In the infinite model of Remark~\ref{rem:ideal}, $w^*$ contains exactly the cofinite sets of natural numbers. Theorem~\ref{thm:ideal-extension} needs no bound on the values in $V$, and a bound would not help: that model has only the two values $\mathsf{lo}$ and $\mathsf{hi}$, yet its ideal is realized at none of its worlds. If $W_M$ already contains every subset of $P_M$ that satisfies the conditions on worlds (Definition~\ref{def:model}) relative to $W_M$, then $w^*\in W_M$, and the ideal of $M$ is realized at one of its own worlds.

\begin{proposition}[Best-Realization Models]\label{prop:best}
Let $W$ be a non-empty finite set and $v\colon W\to V$ a function whose greatest value is attained at a single point $w^*$. Let $\bot_V$ be a value below every $v(w)$, and put $a(W_1)=\max\{v(w):w\in W_1\}$ for non-empty $W_1\subseteq W$ and $a(\emptyset)=\bot_V$. Then $M(W,a)$ satisfies (DN), Necessity Implies Goodness, both disjunction clauses, conditions 1--3 and the Local Peak Property; $a$ is monotone, that is, $W_1\subseteq W_2$ implies $a(W_1)\le_V a(W_2)$; and for every formula $\varphi$,
\[
M\models\delta(\varphi)\iff M,w^*\models\varphi,\qquad M\models\varepsilon(\varphi)\iff M,w^*\not\models\varphi .
\]
In particular, no proposition of $M(W,a)$ is neutral.
\end{proposition}

\begin{proof}
If $w^*\in W_1$, then $a(W_1)=v(w^*)$, whereas $W\setminus W_1$ is empty or has a greatest value below $v(w^*)$, since the maximum is attained only at $w^*$; so $a(W_1)>_V a(W\setminus W_1)$. If $w^*\notin W_1$, the same argument with $W_1$ and $W\setminus W_1$ exchanged gives $a(W\setminus W_1)>_V a(W_1)$. This proves the displayed equivalences. Necessity Implies Goodness holds because $w^*$ satisfies every formula that holds at all worlds. The disjunction clauses hold because $w^*\in W_1\cup W_2$ iff $w^*\in W_1$ or $w^*\in W_2$. Condition~1 holds because $W_1\cap W_2\subseteq W_1\cup W_2$, and the instance $\varphi\vee\neg\varphi$, $\varphi\wedge\neg\varphi$ shows that the implication in condition~2 is not valid. A good proposition has the greatest value $v(w^*)$, and an evil proposition $\varphi$ is exceeded in value by $\neg\varphi$, which is logically related to it; so the Local Peak Property holds. Condition~3 holds in every model, because $\le_V$ is a total order. Monotonicity is immediate from the definition of $a$.
\end{proof}

\begin{proposition}[Revision]\label{prop:revision}
In a best-realization model (Proposition~\ref{prop:best}), let $W_1\subseteq W$ be non-empty, and let $r_{W_1}\colon W\to W$ fix every member of $W_1$ and send every $w\notin W_1$ to a member of $W_1$ of greatest value. Then $a(W_1)>_V a(W\setminus W_1)$ iff $v(r_{W_1}(w))\ge_V v(w)$ for every $w\in W$.
\end{proposition}

\begin{proof}
If $w^*\in W_1$, then $r_{W_1}$ fixes the members of $W_1$ and sends every other world to $w^*$, the world of greatest value. If $w^*\notin W_1$, then $r_{W_1}(w^*)\neq w^*$, and so $v(r_{W_1}(w^*))<_V v(w^*)$.
\end{proof}

\begin{remark}[The Scope of Best Realization]\label{rem:best-scope}
Best Realization (Proposition~\ref{prop:best}) shows that the semantic package of Sections~\ref{subsec:value-function}--\ref{subsec:necessitation} is satisfiable and how models of it arise from values of worlds. It does not show that every model of the package has this form: the Ideal World Theorem~\ref{thm:ideal} constrains which propositions are good, whereas Proposition~\ref{prop:best} also fixes the values of evil propositions by their best realizations. Its models treat propositions with the same truth set alike and so do not test hyperintensional distinctions. The unique maximum is essential: if exactly two worlds $w_1,w_2$ share the greatest value, the propositions $\{w_1\}$ and $\{w_2\}$ are neutral and their disjunction $\{w_1,w_2\}$ is good, so Distribution fails. In infinite models a unique maximum is not enough: with $v(w_n)=1-1/(n+1)$ for $n\in\mathbb{N}$, $v(w_\omega)=1$ and suprema in place of maxima, the proposition true exactly at the worlds $w_n$ with even $n$ is neutral; the greatest value must also exceed the supremum of the others. Proposition~\ref{prop:revision} restates the best-realization rule, since $r_{W_1}$ moves to a \emph{best} $W_1$-world. With revision to a \emph{closest} $W'_1$-world the equivalence fails: let $W'_1=\{w^*,w_0\}$, let $v(w_1)>_V v(w_0)$, and let $w_0$ be the $W'_1$-world closest to $w_1$. Neither proposition explains how the values of worlds arise from domain-relative values (Section~\ref{sec:domain}).
\end{remark}

\paragraph*{Disjunctions with a good and an evil disjunct} Let $p$ say that someone enjoys a small pleasure and $q$ that someone suffers greatly, and suppose that $p$ is good and $q$ evil. Distribution makes $p\vee q$ good. By the Ideal World Theorem~\ref{thm:ideal}, this says that $p\vee q$ belongs to the ideal, as $p$ does. It does not say that every world at which $p\vee q$ holds is good, nor that $p\vee q$ would be good if it obtained through $q$: $\delta$ is non-factive (Section~\ref{subsec:evaluative-operators}) and does not evaluate the realizations of a proposition one by one. A semantics that lets the worst realizations of a proposition fix its value, as the infimum rule of Section~\ref{subsubsec:world-independence} does, violates Distribution in every model with at least three worlds and a unique worst world, and with Distribution it loses the semantic proof of Semantic Universal Non-Neutrality (Proposition~\ref{prop:semantic-universal-nonneutral}); it is a different semantics, not a refinement of the present one.

\subsection{Intended models}\label{subsec:intended}

The following definition collects the principles and adds the monotonicity of value (MV).

\begin{definition}[Intended Model]\label{def:intended}
A model $M$ (Definition~\ref{def:model}) is \emph{intended}, or \emph{admissible}, iff it satisfies (DN), Non-Degeneracy (Definition~\ref{def:non-degeneracy}), Distribution (Definition~\ref{def:distribution}) and
\[
\text{(MV)}\qquad M\models\Box(\varphi\to\psi)\ \Longrightarrow\ A\llbracket\varphi\rrbracket_M\le_V A\llbracket\psi\rrbracket_M ,
\]
and $I_M(\mathfrak{g})$ belongs to some but not all worlds of $M$.
\end{definition}

VI holds in every model, since $A_M$ takes no world as argument. (MV) implies (DN), Common Conditions and No Necessary Evil (Theorem~\ref{thm:necessity-goodness}(3)). So every intended model satisfies the three principles of Section~\ref{subsec:necessitation}, and with them Necessity Implies Goodness. Since the latter condition implies Non-Degeneracy, the definition would determine the same models if it required Necessity Implies Goodness in place of Non-Degeneracy. The models $M_1$ and $M_2$ of the Underdetermination Lemma~\ref{lem:underdetermination}, the two-valued models of Remark~\ref{rem:ideal} and the best-realization models of Proposition~\ref{prop:best} satisfy (MV); the majority model of Example~\ref{ex:majority} violates Distribution. The ideal-world extension of Theorem~\ref{thm:ideal-extension} preserves (MV): an inclusion between truth sets in the extended model implies the same inclusion in $M$.

\begin{remark}[What Monotonicity Adds]\label{rem:monotonicity}
(MV) does not follow from the other conditions, not even if Necessity Implies Goodness takes the place of Non-Degeneracy. Let $W=\{w_1,w_2\}$, $a(\emptyset)=1$, $a(\{w_2\})=2$, $a(W)=3$ and $a(\{w_1\})=4$, and let $\mathfrak{g}$ express $\{w_1\}$ in the intensional model $M(W,a)$. (DN) holds in every intensional model. In this one a formula is good iff it holds at $w_1$, so Necessity Implies Goodness and Distribution hold; but $\mathfrak{g}$ is more valuable than $\top$, which follows from it. The reason is that Non-Degeneracy, Necessity Implies Goodness and Distribution concern only the statuses of formulas, that is, comparisons of a proposition with its negation, whereas (MV) compares any two propositions of which one follows from the other. The part of (MV) that concerns statuses does follow: given (DN) and Necessity Implies Goodness, Distribution makes every formula good that follows from a good one (Ideal World Theorem~\ref{thm:ideal}(2)). The rest of (MV) makes no difference to any formula. Let $M$ satisfy (DN), Necessity Implies Goodness and Distribution, and let every proposition of $M$ be expressible. Give the value $\mathsf{hi}$ to every good proposition and the value $\mathsf{lo}$ to every other one. By Theorem~\ref{thm:ideal}(1) every proposition keeps its status, so every formula holds at the same worlds as before, and by Theorem~\ref{thm:ideal}(2) the new value assignment satisfies (MV).

Conversely, Necessity Implies Goodness does not follow if (MV) is dropped from the definition, not even if No Necessary Evil takes its place. Some necessary truth is still good: by Non-Degeneracy and (DN) some formula $\varphi$ is good, and by Distribution so is $\varphi\vee\neg\varphi$. But another may be neutral. Let the propositions be the pairs $(W_1,v)$ with $W_1\subseteq W$ and $v\in\{\mathsf{lo},\mathsf{mid},\mathsf{hi}\}$, where $\mathsf{lo}<_V\mathsf{mid}<_V\mathsf{hi}$; let $(W_1,v)$ have the value $v$ and belong to the worlds that correspond to the members of $W_1$. Let negation take complements and exchange $\mathsf{lo}$ and $\mathsf{hi}$, let disjunction take unions and the greater value, and let each of the other operations yield $(W,\mathsf{hi})$ if its condition in Definition~\ref{def:model} is met, and $(\emptyset,\mathsf{lo})$ otherwise. Then (DN) and Distribution hold. Let $\mathfrak{g}$ and $p$ express $(\{w_1\},\mathsf{hi})$, and let all other variables, $q$ among them, express $(\{w_1\},\mathsf{mid})$. Then Non-Degeneracy holds as well, and so does No Necessary Evil: by induction, every formula that holds at $w_1$ has the value $\mathsf{mid}$ or $\mathsf{hi}$, and every other formula the value $\mathsf{mid}$ or $\mathsf{lo}$. The formulas $p\vee\neg p$ and $q\vee\neg q$ hold at every world; but the first is good and the second neutral, contrary to Common Conditions. The obstacle is the hyperintensional difference between the two. If formulas that hold at the same worlds of $M$ have the same status in $M$, as EXT$_\Box$ (Section~\ref{subsubsec:extensionality}) requires, then one good necessary truth makes all of them good.
\end{remark}

Necessity Implies Goodness and Distribution can be restated without disjunction. We say that a finite non-empty set of formulas \emph{conflicts} in $M$ when no world of $M$ satisfies all its members; $\varphi$ conflicts with $\psi$ when $\{\varphi,\psi\}$ conflicts. Consider two conditions on $M$, which we call \emph{absence of conflict} and \emph{completion}:
\begin{align*}
\text{(NC)}\quad &\text{no finite set of formulas good in $M$ conflicts in $M$;}\\
\text{(CO)}\quad &\text{a formula that conflicts in $M$ with no good formula is itself good.}
\end{align*}

\begin{proposition}[Absence of Conflict and Completion]\label{prop:two-conditions}
\begin{enumerate}
\item If $M$ satisfies (DN), then it satisfies Necessity Implies Goodness and Distribution iff it satisfies (NC) and (CO).
\item If $M$ satisfies (MV), then it satisfies (CO) iff no formula is neutral in it.
\item Neither of (NC) and (CO) implies the other, even for models that satisfy (MV) and Necessity Implies Goodness.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $M$ satisfy (DN), Necessity Implies Goodness and Distribution. Then (NC) is the Ideal World Theorem~\ref{thm:ideal}(4). If $\varphi$ is not good, then $\neg\varphi$ is good by Theorem~\ref{thm:ideal}(1), and $\varphi$ conflicts with it; this is (CO). Conversely, let $M$ satisfy (NC) and (CO). If $\varphi$ holds at every world of $M$, then a formula that conflicts with $\varphi$ holds at no world, so it is not good by (NC); hence $\varphi$ is good by (CO), as Necessity Implies Goodness requires. If $\varphi$ is good, then a formula that conflicts with $\varphi\vee\psi$ conflicts with $\varphi$, so it is not good by (NC); hence $\varphi\vee\psi$ is good by (CO), and likewise if $\psi$ is good. If neither $\varphi$ nor $\psi$ is good, then by (CO) $\varphi$ conflicts with a good formula $\chi_1$ and $\psi$ with a good formula $\chi_2$; no world satisfies $\varphi\vee\psi$, $\chi_1$ and $\chi_2$ together, so $\varphi\vee\psi$ is not good by (NC). This is Distribution.

(2) Let $M$ satisfy (MV), and hence (DN). Two good formulas $\varphi$ and $\psi$ do not conflict in $M$: otherwise $M\models\Box(\varphi\to\neg\psi)$ and $M\models\Box(\psi\to\neg\varphi)$, so (MV) and the clause for $\delta$ would give $A\llbracket\varphi\rrbracket_M\le_V A\llbracket\neg\psi\rrbracket_M<_V A\llbracket\psi\rrbracket_M\le_V A\llbracket\neg\varphi\rrbracket_M<_V A\llbracket\varphi\rrbracket_M$. Suppose that (CO) holds and that $\varphi$ is neutral. By (DN), neither $\varphi$ nor $\neg\varphi$ is good. By (CO), $\varphi$ conflicts with a good formula $\psi_1$ and $\neg\varphi$ with a good formula $\psi_2$; so $\psi_1$ and $\psi_2$ conflict, which is impossible. Conversely, suppose that no formula is neutral. If $\varphi$ is not good, then it is evil, so $\neg\varphi$ is good by (DN), and $\varphi$ conflicts with it.

(3) The majority model of Example~\ref{ex:majority} satisfies Necessity Implies Goodness, (MV), because $a$ is monotone under inclusion, and (CO), by~(2). If three variables express $\{w_1,w_2\}$, $\{w_1,w_3\}$ and $\{w_2,w_3\}$, they are good and conflict, so (NC) fails. Now let $W=\{w_1,w_2\}$, and let $a(\emptyset)=\mathsf{lo}$ and $a(W_1)=\mathsf{hi}$ for every non-empty $W_1\subseteq W$. The model $M(W,a)$ satisfies (MV) and Necessity Implies Goodness. Its only good proposition is $W$, so (NC) holds; but $\{w_1\}$ and $\{w_2\}$ are neutral, so (CO) fails, by~(2), if $\mathfrak{g}$ expresses one of them.
\end{proof}

A model is therefore intended iff it satisfies (MV), (NC) and (CO) and $\mathfrak{g}$ is contingent in it. The two conditions strengthen the principles of Section~\ref{subsec:necessitation}. Given (DN), No Necessary Evil is (NC) for sets with one member, because a necessary truth is evil iff its negation, which holds at no world, is good. Given (DN) and No Necessary Evil, (CO) yields that every necessary truth is good, and with this Non-Degeneracy and Common Conditions; for a formula that conflicts with a necessary truth holds at no world, and so it is not good. In an intended model a formula is good iff it conflicts with no good formula, and evil iff it conflicts with some good formula. The proof of~(1) uses (NC) only for sets of at most three formulas. Since (MV) excludes a conflict between two good formulas, what (NC) adds to (MV) and (CO) is that no three good formulas conflict.

\section{Semantic meta-properties}\label{sec:meta-properties}

The intended models share a structure. Values are totally ordered, and the assignment of values is monotone (MV); the good propositions are the truths of a single ideal (Ideal World Theorem~\ref{thm:ideal}); each of them is more valuable than every proposition that is not good (Good Dominance, Proposition~\ref{prop:peak-intended}(1)); and no proposition is neutral (Semantic Universal Non-Neutrality, Proposition~\ref{prop:semantic-universal-nonneutral}). This section studies that structure. The semantic principles point to it in the manner of an ostensive definition (Section~\ref{subsec:necessitation}), and the reasons for our interest in it correspond to the conditions (NC) and (CO) of Proposition~\ref{prop:two-conditions}.

\paragraph*{Absence of conflict: The final arbiter} If goodness were less than perfection, two goods could be incompatible, and we would need a broader notion to adjudicate between them; goodness would not be the final arbiter (Section~\ref{subsubsec:good-dominance}). (MV) alone excludes a conflict between two goods (Exclusivity Theorem~\ref{thm:lpp-argument}), but it allows three goods to conflict although every two of them are compatible, as in the majority model (Example~\ref{ex:majority}). (NC) excludes every conflict of goods. All goods then hold together at the ideal, and no further standard is needed to choose between them. In this sense goodness is perfection.

\paragraph*{Completion: Nothing is irrelevant to the ideal} By (CO), whatever conflicts with no good is itself good. Given (MV), this condition holds exactly where no proposition is neutral. It describes wholes in which every part bears on the value of the whole, such as finished works of art, and large systems in which small differences lead to big changes. Remark~\ref{rem:nonneutral-significance} discusses these cases.

The two conditions say which structure we mean. There are others. In a structure in which some conflicts of value remain undecided, (NC) fails; in one in which two complete alternatives tie for the best, (CO) fails (Remark~\ref{rem:best-scope}). The results of this section hold of the structure that satisfies both conditions.

\subsection{Radical consequence: Nothing is neutral}\label{subsec:nonneutral}

The result of this subsection is deliberately radical: once the preceding
semantics are combined with the goodness of tautologies, no proposition is
strictly neutral. A natural objection is that this consequence is
counterintuitive, and that the framework should therefore be rejected. That objection is too quick, but the reply must be stated precisely. The result is not forced by conditions on disjunction that every value theory accepts: the boundary conditions of Section~\ref{subsubsec:disjunction} hold in models with neutral propositions, for instance in $M(W,a)$ with four worlds and $a(W_1)$ the number of members of $W_1$. Universal non-neutrality is a substantive property of the intended models. It follows from Necessity Implies Goodness, Distribution, (DN) and the total order on values, and by the Ideal World Theorem~\ref{thm:ideal} it says that every proposition is true or false at the ideal. Section~\ref{sec:axiomatics} gives a second route, from the backward-propagation axiom BP and the contingent witness (Universal Non-Neutrality from BP, Proposition~\ref{prop:bp-unn}). Nor is the
common-sense response---`this is absurd on its face'---a serious logical
objection by itself. Mathematical logic contains many counterintuitive results,
from limitative theorems to non-classical semantics, whose initial strangeness
is not evidence of formal failure. The remaining question is not whether the
consequence is initially surprising, but why a structure that has it is of
interest to axiology. Remark~\ref{rem:nonneutral-significance} gives the reasons.

Consider the tautology $\varphi \lor \neg\varphi$. In an intended model all tautologies are good, by Necessity Implies Goodness (Theorem~\ref{thm:necessity-goodness}). Given $\delta(\varphi \lor \neg\varphi)$, the disjunction semantics and (DN) require:

$$A \llbracket\varphi\rrbracket_M  > A \llbracket\neg\varphi\rrbracket_M  \text{ or } A \llbracket\neg\varphi\rrbracket_M  > A \llbracket\varphi\rrbracket_M .$$

Either disjunct forces $A \llbracket\varphi\rrbracket_M  \neq A \llbracket\neg\varphi\rrbracket_M $, hence $\neg\eta(\varphi)$.

\begin{proposition}[Semantic Universal Non-Neutrality]
\label{prop:semantic-universal-nonneutral}
In every intended model of $\mathsf{AL}$, no proposition is neutral: for all $\varphi$, $M,w \models \neg\eta(\varphi)$.
\end{proposition}
\begin{proof}
Immediate from the argument above: tautologies are good, disjunction semantics forces $A\llbracket\varphi\rrbracket_M \neq A\llbracket\neg\varphi\rrbracket_M$, and trichotomy excludes overlap.
\end{proof}

In the intended models of $\mathsf{AL}$, therefore, no proposition is neutral, not even one such as `a rock exists on Mars'. This concerns the propositions that are expressible by formulas; Definition~\ref{def:intended} places no condition on the others. The claim is not an unrestricted metaphysical thesis that every object is causally connected to every value. It describes the structure of these models, in which whatever conflicts with no good is itself good (completion, Proposition~\ref{prop:two-conditions}).
\begin{remark}[Universal Non-Neutrality and Its Philosophical Significance]\label{rem:nonneutral-significance}
Where no proposition is neutral, good and evil are not deviations from a neutral baseline. A proposition is good if it is compatible with every good, and evil if it conflicts with some good (Absence of Conflict and Completion, Proposition~\ref{prop:two-conditions}). Such a structure is of interest to axiology for the following reasons.

\paragraph*{Completed wholes}
Some things are beautiful through their completion. In a finished work everything seems relevant to the value of the whole, since any addition or removal would change that value. Aristotle requires as much of a plot: a part whose presence or absence makes no visible difference is no part of the whole (\emph{Poetics}~8, 1451a32--35). Moore's principle of organic wholes is related. The value of a whole need not be the sum of the values of its parts, and a part that is indifferent in itself can be necessary for the good that the whole constitutes \citep[\S\S~18--19]{moore1903}. Moore denies that such a part thereby acquires intrinsic value. The present structure does not contradict him, because $\delta(\varphi)$ says that it is better that $\varphi$ than that $\neg\varphi$, not that what $\varphi$ describes is valuable in itself.

\paragraph*{Dependence}
In large systems small changes have large effects, and dependence transmits value: if a good requires a condition, then by (MV) the condition is good as well. If human rationality is good, for example, then so are the conditions necessary for it, such as biological complexity, evolutionary history, and physical constants that permit life. Where every proposition or its negation is necessary for some good, no proposition is neutral, and this follows from (MV) without Distribution. In some structures causal connections are dense enough for this. If the laws of nature determine earlier states by later ones, for example, then a good that consists in a complete state of the system requires every detail of the states before it. Since a cause is necessary for its effect only given the laws, each good must here be taken together with the laws.

\paragraph*{Compatibility}
Dependence does not reach everything. What lies outside the light cone of a good does not contribute to it causally. A negative condition remains, because causal support is not monotonic: circumstances that suffice for a good may no longer suffice when a further circumstance is added. A good therefore requires that no circumstance, however remote, prevent it, and by (MV) the proposition that none does is itself good. So some value accrues even where there is no causal connection, although it accrues to this proposition, not to the proposition that the remote circumstance obtains. (CO) goes further: it counts as good whatever conflicts with no good. That causal support is not monotonic does not contradict (MV), which concerns what a proposition necessitates, not what it causes.

\paragraph*{What these reasons do not show}
They do not derive universal non-neutrality from facts about dependence. Suppose that certain goods are compatible with $\varphi$ and also with $\neg\varphi$. As far as these goods are concerned, compatibility speaks equally for both, and if nothing else counted, $\varphi$ would be neutral. (CO) excludes this: it requires that one of the two be good, and so that the other conflict with a good. It does not say which. In a structure in which two complete alternatives tie for the best, it is at this point that (CO) fails (Remark~\ref{rem:best-scope}).

\paragraph*{Contrast with deontic neutrality}
In deontic logic, `optional' propositions express normative neutrality: the moral law is silent. But optionality is the \emph{absence} of deontic status, not a positive category. Axiological neutrality would express value \emph{equality}: $A\llbracket\varphi\rrbracket_M = A\llbracket\neg\varphi\rrbracket_M$. Our result shows that this equality obtains for no proposition of an intended model. Universal Non-Neutrality from BP (Proposition~\ref{prop:bp-unn}) gives the corresponding derivation: from one contingent proposition that is not neutral, the axioms derive that no proposition is.

In an intended model, therefore, `snow is white', `$2+2=4$' and `conscious experience exists' all have determinate evaluative status. This does not mean that $\mathsf{AL}$ determines which status each of them has. Necessary truths such as `$2+2=4$' are good (Necessity Implies Goodness in $\mathsf{AL}$, Theorem~\ref{thm:necessity-goodness-full}); but for a propositional variable $p$, $\mathsf{AL}$ proves that one of $p$ and $\neg p$ is good and does not prove which (Section~\ref{subsec:gap-axiological-logic}). Evaluative indeterminacy is nevertheless impossible in such a model.
\end{remark}

\subsection{Local and global peak properties}\label{subsec:peak-properties}
The Local Peak Property (LPP) says that a proposition is good iff it is a (non-strict) local maximum among the propositions logically related to it. It is not a condition on intended models (Definition~\ref{def:intended}), and the reading of goodness as perfection does not need it. In every intended model the good propositions are those true at the ideal (Ideal World Theorem~\ref{thm:ideal}, Remark~\ref{rem:ideal}), and each of them is more valuable than every proposition that is not good. We call the second property \emph{good dominance} (GD); Proposition~\ref{prop:peak-intended}(1) proves it. Some intended models satisfy LPP and others do not; the same proposition says which.

\begin{definition}[Local Peak Property]\label{def:lpp}
\begin{equation*}
M, w \models \delta(\varphi) \iff \forall\psi\,\bigl(\psi \text{ logically related to } \varphi \implies A \llbracket\psi\rrbracket_M  \leq A \llbracket\varphi\rrbracket_M \bigr)
\end{equation*}
\end{definition}

LPP is not needed for the exclusivity of goodness, that is, for the claim that a good proposition has greater value than every proposition incompatible with it. That claim follows from (MV).

\begin{theorem}[Exclusivity]\label{thm:lpp-argument}
Let $M$ satisfy (MV) (Definition~\ref{def:intended}).
If $M\models\delta(\varphi)$ and $M\models\Box(\psi\to\neg\varphi)$, then $A\llbracket\psi\rrbracket_M<_V A\llbracket\varphi\rrbracket_M$. Consequently, two mutually inconsistent propositions cannot both be good.
\end{theorem}

\begin{proof}
By (MV), $A\llbracket\psi\rrbracket_M\le_V A\llbracket\neg\varphi\rrbracket_M$, and $A\llbracket\neg\varphi\rrbracket_M<_V A\llbracket\varphi\rrbracket_M$ by the clause for $\delta$. If $\varphi$ and $\psi$ were both good and mutually inconsistent, the first part, applied in both directions, would give $A\llbracket\psi\rrbracket_M<_V A\llbracket\varphi\rrbracket_M<_V A\llbracket\psi\rrbracket_M$.
\end{proof}

(MV), monotonicity of value, is what the argument needs from the Value-Preference principle, `it is good that more valuable propositions are true rather than less valuable ones'. That principle uses `good' and so cannot, without circularity, ground the behaviour of $\delta$; (MV) does not mention $\delta$. It says that a proposition is at least as valuable as any proposition that necessitates it, since whatever realizes the latter also realizes the former. (MV) is substantive: valuations by worst realization violate it as soon as two worlds differ in value.
\begin{remark}\label{rem:value-preference}
The Exclusivity Theorem~\ref{thm:lpp-argument} makes goodness exclusive among incompatible alternatives: at most one of them is good. It does not give all good propositions one value. In some intended models good propositions differ in value even when they are logically related; all good propositions have the same value exactly in the intended models with LPP (Proposition~\ref{prop:peak-intended}(2)). (MV) is a semantic principle. It is not stated in the object language, and $\mathsf{AL}$ does not attempt to internalize a theory of rational preference: (MV) is a bridge principle that explains how the value ordering bears on evaluative status. 
\end{remark}

\begin{proposition}\label{prop:lpp-clause}
Let \(M\) be an intended model. In the presence of the definition of
`logically related' (which includes \(\neg\varphi\)), LPP implies the
\(\delta\)-clause in \(M\).
\end{proposition}

\begin{proof}
Assume that the right-hand side of LPP holds for \(\varphi\) in \(M\). Since \(\neg\varphi\) is
logically related to \(\varphi\) (classical double negation gives
\(\Box(\varphi\to\neg\neg\varphi)\)), the maximality condition yields $A\llbracket\neg\varphi\rrbracket_M\le_V A\llbracket\varphi\rrbracket_M$, and the inequality is strict because no proposition is neutral (Semantic Universal Non-Neutrality, Proposition~\ref{prop:semantic-universal-nonneutral}).
Hence \(M,w\models\delta(\varphi)\) by the \(\delta\)-clause.
\end{proof}

\begin{proposition}[Counterexample]\label{prop:delta-not-lpp}
\(\delta\) does not imply
LPP.
\end{proposition}

\begin{proof}[Counterexample]
Take a model \(M\) with value function \(A\) and propositions \(\varphi,\psi\)
such that
\[
A \llbracket\varphi\rrbracket_M =10,\quad A \llbracket\neg\varphi\rrbracket_M =3,
\]
and
\[
A \llbracket\psi\rrbracket_M =8,\quad A \llbracket\neg\psi\rrbracket_M =5.
\]
Then both \(M,w \models\delta(\varphi)\) and \(M,w \models\delta(\psi)\) hold,
yet \(A \llbracket\varphi\rrbracket_M >A \llbracket\psi\rrbracket_M \).
If \(\psi\) is logically related to \(\varphi\) (this is easy to arrange by
choosing \(\psi\) so that, e.g., \(\Box(\psi\to\varphi)\) holds in \(M\)),
then $\psi$ fails to be a local maximum, since $A\llbracket\varphi\rrbracket_M>_V A\llbracket\psi\rrbracket_M$, and LPP fails for $\psi$.
The model in part~4 of the proof of Proposition~\ref{prop:peak-intended} is an intended
model with these values, for $\varphi=\top$ and $\psi=q$.
Thus \(\delta\) does not entail LPP.
\end{proof}
\begin{lemma}
\label{lem:necessary-related}
Every necessary truth $\varphi$ (where $\Box\varphi$) is logically related to every formula $\psi$.
\end{lemma}

\begin{proof}
Let $\varphi$ be such that $\Box\varphi$, and let $\psi$ be any formula. Since $\varphi$ is necessarily true, $\psi \to \varphi$ is also necessarily true (a necessary truth is implied by anything). Therefore $\Box(\psi \to \varphi)$, which means $\psi$ and $\varphi$ are logically related by definition.

\end{proof}

\begin{theorem}[Necessary Propositions Have Maximal Value]
\label{thm:necessary-good-maximal}
Let $M$ satisfy (MV), and suppose $\Box\varphi$. Then for any formula $\psi$:
$$A \llbracket\psi\rrbracket_M  \leq A \llbracket\varphi\rrbracket_M .$$

That is, no formula expresses in $M$ a proposition more valuable than a necessary one. In an intended model necessary propositions are also good, by Necessity Implies Goodness.
\end{theorem}
\begin{proof}
Assume $\Box\varphi$, and let $\psi$ be any formula. Then $\Box(\psi\to\varphi)$, as in the proof of Lemma~\ref{lem:necessary-related}.

By (MV):
$$A \llbracket\psi\rrbracket_M  \leq A \llbracket\varphi\rrbracket_M .$$

\end{proof}

\begin{theorem}[All Necessary Propositions Have Equal Value]
\label{cor:necessary-goods-equal}
Let $M$ satisfy (MV). If $\Box\varphi$ and $\Box\psi$, then:
$$A \llbracket\varphi\rrbracket_M  = A \llbracket\psi\rrbracket_M .$$
\end{theorem}

\begin{proof}
By the Maximal Value Theorem~\ref{thm:necessary-good-maximal} applied to $\varphi$: $A \llbracket\psi\rrbracket_M  \leq A \llbracket\varphi\rrbracket_M $.

By Theorem~\ref{thm:necessary-good-maximal} applied to $\psi$: $A \llbracket\varphi\rrbracket_M  \leq A \llbracket\psi\rrbracket_M $.

By antisymmetry of $\leq$, we have $A \llbracket\varphi\rrbracket_M  = A \llbracket\psi\rrbracket_M $.

\end{proof}

\begin{theorem}[Global Peak Property]
\label{thm:all-goods-equal}
Let $M$ satisfy LPP, and suppose there exists $\varphi$ such that $\Box\varphi$ and $\delta(\varphi)$. Then for any $\psi_1, \psi_2$ such that $\delta(\psi_1)$ and $\delta(\psi_2)$:
$$A\llbracket\psi_1\rrbracket_M = A\llbracket\psi_2\rrbracket_M = A \llbracket\varphi\rrbracket_M .$$
\end{theorem}

\begin{proof}
Let $\varphi$ be such that $\Box\varphi$ and $\delta(\varphi)$. Let $\psi_1, \psi_2$ be arbitrary propositions such that $\delta(\psi_1)$ and $\delta(\psi_2)$.

By Lemma~\ref{lem:necessary-related}, both $\psi_1$ and $\psi_2$ are logically related to $\varphi$.

By LPP applied to $\psi_1$, since $\varphi$ is logically related to $\psi_1$:
$$A \llbracket\varphi\rrbracket_M  \leq A\llbracket\psi_1\rrbracket_M. \quad (1)$$

By LPP applied to $\varphi$, since $\delta(\varphi)$ and $\psi_1$ is logically related to $\varphi$:
$$A\llbracket\psi_1\rrbracket_M \leq A \llbracket\varphi\rrbracket_M . \quad (2)$$

From (1) and (2), by antisymmetry: $A\llbracket\psi_1\rrbracket_M = A \llbracket\varphi\rrbracket_M $.

By the same reasoning: $A\llbracket\psi_2\rrbracket_M = A \llbracket\varphi\rrbracket_M $.

Therefore: $A\llbracket\psi_1\rrbracket_M = A\llbracket\psi_2\rrbracket_M = A \llbracket\varphi\rrbracket_M $.

\end{proof}

\begin{remark}
In a model with LPP, then, all good propositions have the value of any necessary good proposition. In an intended model every necessary truth is good, by Necessity Implies Goodness, and has the greatest value, by the Maximal Value Theorem~\ref{thm:necessary-good-maximal}; so in an intended model with LPP there is a single value level for goodness, the greatest. Proposition~\ref{prop:peak-intended}(2) shows that this happens in no other intended model.
\end{remark}

\begin{proposition}[Good Dominance and Peak Properties in Intended Models]\label{prop:peak-intended}
Let $M$ be an intended model and $\top$ a tautology.
\begin{enumerate}
\item (Good dominance) If $M\models\delta(\varphi)$ and $M\not\models\delta(\psi)$, then $A\llbracket\psi\rrbracket_M<_V A\llbracket\varphi\rrbracket_M$.
\item $M$ satisfies LPP iff $A\llbracket\varphi\rrbracket_M=A\llbracket\psi\rrbracket_M$ for all $\varphi,\psi$ such that $M\models\delta(\varphi)$ and $M\models\delta(\psi)$, that is, iff the conclusion of the Global Peak Property (Theorem~\ref{thm:all-goods-equal}) holds in $M$. The common value is then $A\llbracket\top\rrbracket_M$.
\item The two-valued models of Remark~\ref{rem:ideal} and the best-realization models of Proposition~\ref{prop:best} satisfy LPP.
\item Some intended model does not satisfy LPP.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Suppose that $M\models\delta(\varphi)$ and $M\not\models\delta(\psi)$. Then $M\models\delta(\neg\psi)$ by the Ideal World Theorem~\ref{thm:ideal}(1), and $M\models\delta(\chi)$ for $\chi=\varphi\wedge\neg\psi$ by Theorem~\ref{thm:ideal}(3). Since $\Box(\psi\to\neg\chi)$ and $\Box(\chi\to\varphi)$ hold in $M$, (MV) and the clause for $\delta$ give $A\llbracket\psi\rrbracket_M\le_V A\llbracket\neg\chi\rrbracket_M<_V A\llbracket\chi\rrbracket_M\le_V A\llbracket\varphi\rrbracket_M$.

(2) Since $\top$ is logically related to every $\varphi$, the Maximal Value Theorem~\ref{thm:necessary-good-maximal} shows that the right-hand side of the Local Peak Property (Definition~\ref{def:lpp}) holds for $\varphi$ iff $A\llbracket\varphi\rrbracket_M=A\llbracket\top\rrbracket_M$. So $M$ satisfies LPP iff, for every $\varphi$, $M\models\delta(\varphi)$ iff $A\llbracket\varphi\rrbracket_M=A\llbracket\top\rrbracket_M$. The implication from right to left holds in every intended model: if $A\llbracket\varphi\rrbracket_M=A\llbracket\top\rrbracket_M$, then $A\llbracket\neg\varphi\rrbracket_M\le_V A\llbracket\varphi\rrbracket_M$ by the same theorem, and the inequality is strict by Semantic Universal Non-Neutrality (Proposition~\ref{prop:semantic-universal-nonneutral}). The implication from left to right says that $A\llbracket\varphi\rrbracket_M=A\llbracket\top\rrbracket_M$ whenever $M\models\delta(\varphi)$; since $M\models\delta(\top)$ by Necessity Implies Goodness, it holds iff $A\llbracket\varphi\rrbracket_M=A\llbracket\psi\rrbracket_M$ whenever $M\models\delta(\varphi)$ and $M\models\delta(\psi)$.

(3) For the best-realization models this is part of Proposition~\ref{prop:best}. In the two-valued models of Remark~\ref{rem:ideal}, if $M\models\delta(\varphi)$, then $A\llbracket\varphi\rrbracket_M=\mathsf{hi}$ is the greatest value; if not, then $A\llbracket\neg\varphi\rrbracket_M=\mathsf{hi}>_V\mathsf{lo}=A\llbracket\varphi\rrbracket_M$, and $\neg\varphi$ is logically related to $\varphi$.

(4) Let $W=\{w_1,w_2\}$, $a(\emptyset)=3$, $a(\{w_2\})=5$, $a(\{w_1\})=8$ and $a(W)=10$, and interpret $\mathfrak{g}$ and a variable $q$ as $\{w_1\}$. In $M(W,a)$, $\delta(\varphi)$ holds iff $\varphi$ holds at $w_1$, so Non-Degeneracy and Distribution hold; (DN) holds in every intensional model; $a$ is monotone under inclusion, so (MV) holds; and $\mathfrak{g}$ is contingent. Hence the model is intended. In it $\delta(\top)$ and $\delta(q)$ hold, while $\top$ expresses $W$ and $q$ expresses $\{w_1\}$, propositions of the values 10 and 8; so LPP fails by (2).
\end{proof}

In a finite intensional model with enough formulas, LPP turns on the value of one proposition, the one true only at the ideal world. Let $M(W,a)$ be an intended model in which every set of worlds is $\llbracket\varphi\rrbracket_M$ for some formula $\varphi$, and let $w^*$ be the world of the Ideal World Theorem~\ref{thm:ideal}(5). A good proposition contains $w^*$, so by (MV) its value lies between $a(\{w^*\})$ and $a(W)$; since $\{w^*\}$ and $W$ are themselves good, LPP holds iff $a(\{w^*\})=a(W)$.

\paragraph*{Domain-relative value and global goodness} Three claims must be kept apart: (i) painting $a$ is beautiful; (ii) painting $a$ is more beautiful than painting $b$; (iii) that $a$ exists, or is chosen, is better all things considered than that $b$ exists, or is chosen. Claims (i) and (ii) concern a domain-relative value (Section~\ref{sec:domain}); the Global Peak Property (Theorem~\ref{thm:all-goods-equal}) concerns only the global value $A_M$ at level (iii). Even there it does not make the existence of the less beautiful painting evil. If $a$ and $b$ can both exist, the propositions that they exist can both be true at the ideal and hence both be good; if the model satisfies the Local Peak Property, they also have the same value. Only among incompatible alternatives, such as which of the two paintings fills a single place, is at most one alternative good (Remark~\ref{rem:value-preference}); the other may be evil while it keeps its domain-relative value.

\subsection{Engagement with the Hansson framework}

Sven Ove Hansson argues that `good' and `bad' can be defined in terms of
the dyadic predicate `better', which he treats as the fundamental comparative
value relation \citep{Hansson1989-SVEDGA}. We agree that monadic evaluative
predicates should be explained through preference or value-ordering relations.
Our framework departs from Hansson's \emph{canonical good} ($G_C$), however,
by identifying goodness with truth at the ideal (Remark~\ref{rem:ideal}). Hansson's
canonical-good construction is designed to capture plausible candidates for
`good' within a comparative framework; our $\delta$ is stricter, because it
marks a unique axiological status that does not admit degrees among incompatible
alternatives (Exclusivity Theorem~\ref{thm:lpp-argument}).

\subsubsection{Arguments for good dominance}\label{subsubsec:good-dominance}

The following statements give the reasons for which a notion of goodness that satisfies good dominance is of interest. They do not show that every notion of goodness satisfies it.

\begin{namedstatement}{1. Rational Preferability and the Vanishing of Neutrality}
Whatever else goodness is, it is rationally preferable to the lack of goodness,
and evil is something that it is rationally preferable to avoid. If it were the
case that $p$ is good ($\delta(p)$) but its negation $\neg p$ is neutral
($\eta(\neg p)$), then $\neg p$ would not be evil
($\neg\varepsilon(\neg p)$). Consequently, $\neg p$ would not be something it is
rationally preferable to avoid, which weakens the status of $p$ as rationally
preferable in the relevant sense.
\end{namedstatement}

This argument aligns with the preceding result on universal non-neutrality. It stands in contrast to frameworks
that allow neutral or merely marginal value positions between good and bad. In
an intended model every proposition is evaluatively determinate: it is evil if it
conflicts with some good, and good if it conflicts with none
(Absence of Conflict and Completion, Proposition~\ref{prop:two-conditions}).

\begin{namedstatement}{2. Degrees of Value and Preference}
Whatever else values are, the higher the degree of a value, the more rationally
preferable it is in comparison with lower values.
\end{namedstatement}

Hansson captures a related intuition with positivity conditions on predicates
within a comparative ordering \citep{Hansson1989-SVEDGA}. In the intended models
$\delta$ satisfies positivity: a proposition at least as valuable as a good one is
itself good (Good Dominance, Proposition~\ref{prop:peak-intended}(1)). We extend this
intuition through the Value-Preference principle used above: it is good that
more valuable propositions are true rather than less valuable ones. This
principle requires that, among inconsistent alternatives, only the most valuable
alternative can be deemed good in the strict axiological sense.

\begin{namedstatement}{3. Generality and Exclusivity}
By `good' we mean the most general positive subject of axiology. If there
were two mutually exclusive goods of different degrees, a more general
feature---for example, being the best, excellent, or perfect---would be needed
to adjudicate the conflict while preserving the requirement that higher value is
more rationally preferable.
\end{namedstatement}

Hansson notes that ordinary evaluative discourse contains gradable predicates
such as `very bad', `acceptable' and `excellent', which are not exhausted
by a single canonical-good predicate \citep{Hansson1989-SVEDGA}. Our response
rests on (MV), not on a refinement of the definition of goodness. By
the Exclusivity Theorem~\ref{thm:lpp-argument}, among inconsistent alternatives at most one can be
good, so the conflict described in statement~3 cannot arise. (MV) does not exclude a conflict among three
goods, every two of which are compatible (the majority model, Example~\ref{ex:majority}); Distribution does
(Ideal World Theorem~\ref{thm:ideal}(4)). Compatible goods may
differ in value, except where the Local Peak Property holds, but each of them is more
valuable than every proposition that is not good
(Good Dominance, Proposition~\ref{prop:peak-intended}(1)). Degrees belong to the value order; goodness is
truth at the ideal (Remark~\ref{rem:ideal}), which a proposition has or lacks.

\begin{remark}[Comparison with Hansson's Definition]
Hansson's canonical good $G_C$ is maximal in the sense of being a broad formal
candidate for the monadic predicate `good' definable from `better'. Our
$\delta$ is maximal in two senses: the good propositions of an intended model form a
maximal consistent set, its ideal (Ideal World Theorem~\ref{thm:ideal}), and each of them is more
valuable than every proposition that is not good
(Good Dominance, Proposition~\ref{prop:peak-intended}(1)). In the intended models with the Local Peak
Property it is maximal also in the stronger peak sense: all good propositions share the
greatest value (Global Peak Property, Theorem~\ref{thm:all-goods-equal}).
\end{remark}

\subsection{Strict implication semantics and the Benatar--Plantinga Principle}

This subsection examines what (MV), the monotonicity of value, says about implications. We check it against the evaluative status of necessary truths and falsehoods, show that a principle on the goodness of strict implications cannot replace it, and derive from it the Benatar--Plantinga Principle on value aggregation.

\paragraph*{Consistency with edge cases}

Consider the following semantic principle for implications, which is (MV) of Definition~\ref{def:intended}:
\[
M\models\Box(\varphi\to\psi)\ \Longrightarrow\ A\llbracket\varphi\rrbracket_M\le_V A\llbracket\psi\rrbracket_M .
\]
The stronger biconditional $M\models\delta(\Box(\varphi\to\psi))\iff A\llbracket\varphi\rrbracket_M\le_V A\llbracket\psi\rrbracket_M$ is inconsistent with Necessity Implies Goodness and (DN) in every model in which some formula is contingent. If $\chi$ is contingent, then $A\llbracket\chi\rrbracket_M\le_V A\llbracket\neg\chi\rrbracket_M$ or $A\llbracket\neg\chi\rrbracket_M\le_V A\llbracket\chi\rrbracket_M$; let $\chi'$ be $\chi$ in the first case and $\neg\chi$ in the second. The right-hand side then holds for $\varphi=\chi'$ and $\psi=\neg\chi'$. But $\chi'$ is possible, so $\Box(\chi'\to\neg\chi')$ is false at every world; its negation is therefore necessary and hence good, and by (DN) $\Box(\chi'\to\neg\chi')$ is evil.

\paragraph*{Edge case 1: Identity}
The tautology $p \to p$ is good (by Necessity Implies Goodness). Here $A\llbracket p\rrbracket_M = A\llbracket p\rrbracket_M$, which satisfies $A\llbracket p\rrbracket_M \leq A\llbracket p\rrbracket_M$. Thus (MV) agrees with the goodness of identity implications.

\paragraph*{Edge case 2: Ex falso quodlibet}
Consider the tautology $\bot \to \top$, where $\bot$ is any contradiction and $\top$ any tautology. This implication is good (being a tautology). We have $A \llbracket \bot \rrbracket_M  < A \llbracket \top \rrbracket_M $ (contradictions are evil, tautologies are good), which satisfies $A \llbracket \bot \rrbracket_M  \leq A \llbracket \top \rrbracket_M $. Thus (MV) agrees with the goodness of implications from contradictions to tautologies.

\paragraph*{Edge case 3: Verum ad falsum}
The formula $\top \to \bot$ (tautology implies contradiction) is necessarily false, hence not good. We have $A \llbracket \top \rrbracket_M  > A \llbracket \bot \rrbracket_M $, which violates $A \llbracket \top \rrbracket_M  \leq A \llbracket \bot \rrbracket_M $. (MV) constrains only valid implications and is silent here; Necessity Implies Goodness and (DN) make $\top\to \bot$ evil, since its negation is necessary.

\paragraph*{Intuitive motivation}

One intuition behind this semantics is that an implication is good if the consequent `does not bring down the value' of the antecedent, that is, if following the implication does not lead from something better to something worse. Material implication is probably too weak to capture this idea. Expressed as the goodness of a \emph{strict} implication, the idea leads to the inconsistent biconditional discussed above; (MV) expresses it instead as a constraint on values, which every intended model satisfies (Definition~\ref{def:intended}). The Benatar--Plantinga Principle, derived below from (MV), shows what (MV) implies for value aggregation.

\subsubsection{The Benatar--Plantinga Principle}\label{subsubsec:bpp}

We derive this principle from (MV), so it holds in every intended model. It compares values and is stated in the metalanguage; since the countermodels of the Completeness Theorem~\ref{thm:completeness} satisfy (MV), adopting it in place of the weaker principles Common Conditions and No Necessary Evil (Definitions~\ref{def:common-conditions} and~\ref{def:no-necessary-evil}) changes no theorem of $\mathsf{AL}$. Write $\varphi^{\Rightarrow}$ for the class of logical consequences of $\varphi$ in $M$, that is, of the formulas that $\varphi$ necessitates there:
$$\varphi^{\Rightarrow} = \{\psi : M\models\Box(\varphi \to \psi)\}.$$

For $v\in V$ define:
\begin{align*}
\min(\Gamma) = v &\iff \exists\varphi\in\Gamma\ (v = A \llbracket\varphi\rrbracket_M ) \text{ and } \forall\psi\in\Gamma\ (v \leq A \llbracket\psi\rrbracket_M ), \\
\max(\Gamma) = v &\iff \exists\varphi\in\Gamma\ (v = A \llbracket\varphi\rrbracket_M ) \text{ and } \forall\psi\in\Gamma\ (v \geq A \llbracket\psi\rrbracket_M ).
\end{align*}

\paragraph*{Target principle}
The principle to be tested is:
$$A \llbracket\varphi\rrbracket_M  = \min(\varphi^{\Rightarrow}).$$
\begin{lemma}
\label{lem:value-bounds}
Let $M$ satisfy (MV). For any proposition $\varphi$:
$$\min(\varphi^{\Rightarrow}) \leq A \llbracket\varphi\rrbracket_M  \leq \max(\varphi^{\Rightarrow}).$$
\end{lemma}

\begin{proof}
Since $\varphi \in \varphi^{\Rightarrow}$, it follows that $A \llbracket\varphi\rrbracket_M $ lies between the minimum and maximum values in $\varphi^{\Rightarrow}$.

\end{proof}

\paragraph*{Against averaging}
A common intuition in value theory is that the value of a proposition should be determined by `weighing advantages against disadvantages', perhaps by averaging the values of its consequences. This would suggest $A \llbracket\varphi\rrbracket_M $ lies strictly between $\min(\varphi^{\Rightarrow})$ and $\max(\varphi^{\Rightarrow})$ when these differ.

However, consider a contradiction $\bot$. Every proposition is logically related to $\bot$, since $\bot$ necessarily implies everything. Since $\bot$ is a contradiction, it is evil: $\varepsilon(\bot)$, which means $A \llbracket \bot \rrbracket_M  < A \llbracket \neg \bot \rrbracket_M $.

An evil proposition is not a local peak among the propositions logically related to it, since its negation is related to it and has a greater value. The negation $\neg \bot$ is related to every proposition, as $\bot$ is; so $\bot$ belongs to all full sets of logically related propositions (by a full set, we mean a set of all propositions logically related to some $\varphi$) and is a peak in none of them. That a contradiction is no peak does not place it below every proposition related to it; the monotonicity condition (MV) of Definition~\ref{def:intended} does.

Since $\bot$ necessarily implies every proposition $\psi$, (MV) gives:
$$A \llbracket \bot \rrbracket_M  \leq A \llbracket\psi\rrbracket_M  \text{ for all } \psi.$$

In particular, for all $\psi \in \bot^{\Rightarrow}$ (which includes all propositions), we have $A \llbracket \bot \rrbracket_M  \leq A \llbracket\psi\rrbracket_M $. Therefore:
$$A \llbracket \bot \rrbracket_M  = \min(\bot^{\Rightarrow}).$$

This provides a counterexample to averaging theories: the value of a contradiction is not an average of its consequences' values, but rather the minimum. 

\paragraph*{Against maximum}
Could $A \llbracket\varphi\rrbracket_M  = \max(\varphi^{\Rightarrow})$? 

Since tautologies are in $\varphi^{\Rightarrow}$ for any $\varphi$, and by (MV) no formula has a greater value than a tautology, we would have $\max(\varphi^{\Rightarrow}) = A \llbracket \top \rrbracket_M $ for any tautology $\top$. This would imply $A \llbracket\varphi\rrbracket_M  = A \llbracket \top \rrbracket_M $ for all $\varphi$.

Taking $\varphi$ and $\neg\varphi$, we would have $A \llbracket\varphi\rrbracket_M  = A \llbracket\neg\varphi\rrbracket_M  = A \llbracket \top \rrbracket_M $, making all propositions neutral (contradicting our result that nothing is neutral).

Therefore, the maximum principle is untenable.

\begin{theorem}[BPP]
\label{thm:bpp}
Let $M$ satisfy (MV). For any proposition $\varphi$:
$$A \llbracket\varphi\rrbracket_M  = \min(\varphi^{\Rightarrow}).$$
\end{theorem}

\begin{proof}
Assume toward contradiction that $A \llbracket\varphi\rrbracket_M  \neq \min(\varphi^{\Rightarrow})$.

By Lemma~\ref{lem:value-bounds}, $\min(\varphi^{\Rightarrow}) \leq A \llbracket\varphi\rrbracket_M $, so we must have:
$$A \llbracket\varphi\rrbracket_M  > \min(\varphi^{\Rightarrow}).$$

By the definition of $\varphi^{\Rightarrow}$:
$$\psi \in \varphi^{\Rightarrow} \iff \Box(\varphi \to \psi).$$

By (MV):
$$\Box(\varphi \to \psi) \implies A \llbracket\varphi\rrbracket_M  \leq A \llbracket\psi\rrbracket_M .$$

Therefore:
$$\psi \in \varphi^{\Rightarrow} \implies A \llbracket\varphi\rrbracket_M  \leq A \llbracket\psi\rrbracket_M .$$

But if $A \llbracket\varphi\rrbracket_M  > \min(\varphi^{\Rightarrow})$, there exists $\psi \in \varphi^{\Rightarrow}$ such that:
$$A \llbracket\varphi\rrbracket_M  > A \llbracket\psi\rrbracket_M ,$$
contradicting $A \llbracket\varphi\rrbracket_M  \leq A \llbracket\psi\rrbracket_M $. Therefore $A \llbracket\varphi\rrbracket_M  = \min(\varphi^{\Rightarrow})$.

\end{proof}

\begin{remark}\label{rem:bpp-mv}
BPP is equivalent to (MV). The proof above derives BPP from (MV); conversely, if $\psi\in\varphi^{\Rightarrow}$, BPP gives $A\llbracket\varphi\rrbracket_M=\min(\varphi^{\Rightarrow})\le_V A\llbracket\psi\rrbracket_M$. BPP therefore says no more than that a proposition is never more valuable than any of its necessary conditions. Best-realization models (Proposition~\ref{prop:best}) satisfy it, and valuations by worst realization violate it as soon as two worlds differ in value.
\end{remark}

\subsubsection{Philosophical significance}

BPP is named after David Benatar, author of \emph{Better Never to Have Been} \citep{Benatar2006-BENBNT}, as it embodies a seemingly pessimistic view of value aggregation. Many value theories implicitly assume a \emph{magnum opus} model: our worth is determined by our greatest achievements or highest goods. BPP does not state the opposite of that model. It concerns necessary conditions, not realizations: in the best-realization models of Proposition~\ref{prop:best}, the value of a proposition that holds at some world is both the least value among its necessary conditions and the greatest value among the worlds at which it holds (Remark~\ref{rem:bpp-mv}).

\paragraph*{A note on `consequence'}
The terminology `logical consequence' may be somewhat misleading in this axiological context. While we ordinarily think of consequences as coming \emph{after} their antecedents temporally or causally, logical consequence reverses this relationship: if $\psi$ is a logical consequence of $\varphi$ (i.e., $\Box(\varphi \to \psi)$), then $\psi$ is a \emph{necessary condition} for $\varphi$. When we say `the value of $\varphi$ equals the minimum of its logical consequences', we mean that $\varphi$'s value is determined by the least valuable proposition that must be true whenever $\varphi$ is true. In this sense, BPP captures the idea that a proposition cannot be better than what it necessarily requires.

\paragraph*{Connection to disjunction-based implication semantics}
Our basic implication semantics, derived from disjunction semantics via $\varphi \to \psi \equiv \neg\varphi \lor \psi$, states:
$$\delta(\varphi \to \psi) \iff \delta(\neg\varphi) \text{ or } \delta(\psi).$$

This semantics has an important advantage over the alternative
\[
\delta(\varphi \to \psi) \iff
A \llbracket\varphi\rrbracket_M  \leq A \llbracket\psi\rrbracket_M .
\]
It leaves room for degrees of value, and the alternative does not. With $\top$ for $\varphi$, the alternative makes $\psi$ good only if $\psi$ has the greatest value, that of $\top$. With $\bot$ for $\psi$, it makes $\varphi$ evil only if $\varphi$ has the least value, that of $\bot$. An intended model therefore satisfies the alternative only if its formulas have just two values, and then the two semantics coincide. Both count an implication from an evil to a \emph{lesser} evil as good, because its negation $\varphi\wedge\neg\psi$ requires the evil $\varphi$, and in an intended model whatever requires an evil is evil.
\paragraph*{Philosophical significance of BPP}

BPP transforms axiological evaluation from averaging goods against bads into identifying the weakest link among necessary conditions. Since a proposition's value equals the minimum value of its logical consequences, no amount of positive value can compensate for a sufficiently negative necessary condition. 

This has two opposed interpretations. Benatar's pessimistic reading: existence cannot be good because its necessary conditions (suffering, mortality) are unavoidable and sufficiently bad. Plantinga's optimistic reading (\emph{modus tollens}): if existence or redemption is genuinely good, then even apparently negative necessary conditions (the fall) cannot be as bad as they initially appear: BPP constrains their disvalue~\citep{Plantinga2004-PLASOO}.

We do not adjudicate between these. Our contribution is to show that BPP is equivalent to the monotonicity condition (MV); see Remark~\ref{rem:bpp-mv}. Whether this vindicates or refutes either reading depends on prior commitments about value aggregation. What is clear is that BPP makes existential questions (`Is life worth living?') far more demanding than averaging accounts suggest: every necessary condition must meet a minimum threshold, and it is not enough that goods outweigh bads on balance.

\subsection{From domain-relative value to global value}\label{sec:domain}
This subsection describes an extension; the results of Sections~\ref{sec:language}--\ref{sec:incompleteness} do not depend on it. Let $C$ be a set of domains of value, such as the moral, aesthetic, epistemic and instrumental, and let each domain $c\in C$ assign values $v_c(w)$ in a scale $V_c$ to the worlds of a model. A global valuation then arises in two steps. An aggregation function $F$ gives each world the value $v(w)=F\bigl((v_c(w))_{c\in C}\bigr)\in V$, and propositions receive their best-realization values (Proposition~\ref{prop:best}). The resulting valuation satisfies VI by construction. It satisfies the disjunction clauses if $F$ gives a single world the greatest value; in an infinite model that value must also exceed the supremum of the others (Remark~\ref{rem:best-scope}). It respects the domain values if $F$ is monotone: improving a world in one domain without worsening it in another does not lower its global value.

Two cautions apply. First, averaging is undefined when the scales $V_c$ are merely ordinal. Lexicographic, Pareto-based and weighted aggregators encode different views of how domains trade off, and Pareto dominance yields only a partial order, which must be completed before it can serve as the total order on $V$. Second, aggregation must operate on worlds, not on propositions one at a time. Suppose that three domains have ideal worlds $w_1$, $w_2$, $w_3$ and that each assigns a proposition the value $1$ if it holds at that domain's ideal and $0$ otherwise. Each domain valuation satisfies Distribution; but their sum makes a proposition good just in case it holds at two or more of the three ideals, which makes the same propositions good as the majority model of Example~\ref{ex:majority}, in which Distribution fails.

\section{Axiomatics}\label{sec:axiomatics}
A methodological remark on the structure of the theory is in order,
since the relationship between our semantic and proof-theoretic
components may initially appear circular. It is not, and the appearance
dissolves once the levels are distinguished.

The semantic theory---comprising the value-assignment function~$A$, the
world-independence constraint~(VI), Non-Degeneracy, the monotonicity
of value~(MV), and the disjunction semantics---is foundational and fixed
prior to the axiom system~$\mathsf{AL}$. That necessity implies goodness
(Theorem~\ref{thm:necessity-goodness}) follows from Non-Degeneracy and~(MV). Metatheoretic facts about intended models,
including semantic universal non-neutrality, are established at this
level without reference to any axiom. The axioms of~$\mathsf{AL}$ are then
verified as sound with respect to this independently fixed semantics:
soundness is a relation \emph{from} the proof system \emph{to} its
models, not an object-language derivation, and carries no upward
commitment from the proof theory back to the semantics. Within~$\mathsf{AL}$,
the axioms in turn enable proof-theoretic derivations of results---such
as universal non-neutrality---that the semantics had already secured by
independent means.

This architecture is a deliberate feature of theory development rather
than a defect. We are not presenting a finished axiomatic edifice whose
foundations are settled in advance; we are constructing a formal theory
whose intuitive target is philosophically contested and only partially
pre-theoretically fixed. In such a setting, the appropriate methodology
is something close to reflective equilibrium: semantic constraints are
motivated by philosophical considerations about the nature of value,
axioms are selected for their intuitive plausibility and their capacity
to recover semantic results proof-theoretically, and the convergence of
the two presentations on the same theorems constitutes evidence of
coherence. A reader who finds a given axiom---say, the asymmetric
backward propagation of non-neutrality (BP)---independently compelling
may treat the proof-theoretic route to universal non-neutrality as
self-standing, without passing through the semantic argument at all.
Conversely, a reader persuaded by the semantic picture gains
confirmation that the axiom system faithfully captures it. Neither
direction is primary in an absolute sense; their agreement is the point.

This situation is not unusual in formal theories with philosophical
motivations. Modal logic S5 is standardly motivated by the intended
semantics of Kripke frames with universal accessibility, yet its
axioms are also independently evaluated for intuitive plausibility as
epistemic or metaphysical principles. Deontic logic systems are checked
for soundness against intended models of normative discourse while
simultaneously being evaluated for whether their theorems match
pre-theoretic normative intuitions. Axiological logic inherits this
dual character: the formal apparatus must answer both to mathematical
rigour and to the philosophical questions that make the formalism worth
developing in the first place.

\subsection{Core axioms}\label{subsec:core-axioms}

\begin{enumerate}
  \item[\textbf{A1.}] \textbf{Trichotomy:}
  \[
    \vdash\; \delta(\varphi)\,\vee\,\varepsilon(\varphi)\,\vee\,\eta(\varphi)
  \]
  Exclusivity: $\vdash\neg(\delta(\varphi)\wedge\varepsilon(\varphi))\wedge\neg(\delta(\varphi)\wedge\eta(\varphi))\wedge\neg(\varepsilon(\varphi)\wedge\eta(\varphi))$.

  \item[\textbf{A2.}] \textbf{No necessary evil:}
  \[
    \vdash\; \Box\varphi \;\rightarrow\; \neg\varepsilon(\varphi)
  \]

  Necessary truths are not evil. The axiom is the object-language counterpart of the semantic principle No Necessary Evil (Definition~\ref{def:no-necessary-evil}).

  \item[\textbf{A3.}] \textbf{Symmetry of neutrality:}
  \[
    \vdash\; \eta(\varphi) \;\leftrightarrow\; \eta(\neg\varphi)
  \]

  \item[\textbf{A4.}] \textbf{Negation:}
  \[
    \vdash\; \varepsilon(\varphi) \;\leftrightarrow\; \delta(\neg\varphi)
  \]

  Evil is the goodness of the negation. The axiom is sound by (DN) (Section~\ref{subsec:evaluative-operators}).

  \item[\textbf{BP.}] \textbf{Asymmetric backward propagation of non-neutrality:}
  \[
    \vdash\; \bigl(\Box(\varphi \rightarrow \psi) \,\land\, \neg\Box(\neg\varphi \rightarrow \psi) \,\land\, \neg\eta(\psi)\bigr) \;\rightarrow\; \neg\eta(\varphi)
  \]
  
  Non-neutrality propagates backward through necessary implications only when the implication is asymmetric. If both $\varphi$ and $\neg\varphi$ necessarily imply $\psi$, then $\psi$'s non-neutrality does not force $\varphi$ to be non-neutral, since $\psi$ `happens anyway' regardless of whether $\varphi$ obtains.

  \item[\textbf{CW.}] \textbf{Contingent witness:}
  \[
    \vdash\; \Diamond\mathfrak{g} \,\land\, \Diamond\neg\mathfrak{g}
  \]
  
  The constant $\mathfrak{g}$ expresses a contingent proposition (the witness). The axiom does not assert that $\mathfrak{g}$ is true: with the rule of necessitation, an axiom $\mathfrak{g}\wedge\Diamond\neg\mathfrak{g}$ would yield both $\vdash\Box\mathfrak{g}$ and $\vdash\Diamond\neg\mathfrak{g}$, and hence an inconsistency. This ensures the system has some evaluative framework beyond necessary truths and falsehoods. 
  
  \item[\textbf{NW.}] \textbf{Non-neutrality of witness:}
  \[
    \vdash\; \neg\eta(\mathfrak{g})
  \]
  
  The witness is non-neutral. This ensures the system is non-degenerate: at least one proposition has determinate evaluative status.

  \item[\textbf{DISJ-SEM.}] \textbf{Disjunction:}
  \[
    \vdash\; \delta(\varphi\lor\psi) \to (\delta(\varphi)\lor\delta(\psi))
  \]

  DISJ-SEM is the object-language counterpart of Distribution (Definition~\ref{def:distribution}). The converse implication follows from MONO$_\Box$ (Section~\ref{subsubsec:extensionality}), since $\Box(\varphi\to(\varphi\lor\psi))$. DISJ-SEM does not follow from the other axioms: each of them is valid in the majority model of Example~\ref{ex:majority} under every interpretation that makes $\mathfrak{g}$ contingent, and the rules of inference preserve this, but DISJ-SEM fails in that model.
\end{enumerate}

\subsection{Semantic condition}\label{subsec:semantic-condition}

\begin{enumerate}
  \item[] \textbf{Non-Degeneracy:}
  \[
    \text{For each intended model } M: \quad \exists\varphi\,\forall w\in W_M\, (M, w \nvDash \eta(\varphi))
  \]
  
  This semantic condition (Definition~\ref{def:non-degeneracy}), a part of Definition~\ref{def:intended}, excludes degenerate models where every proposition is neutral. As it stands, Non-Degeneracy is weaker than requiring necessary truths themselves to be the non-neutral witnesses. It says only that each intended model contains at least one non-neutral proposition, and therefore justifies deriving $\Box\varphi \rightarrow \delta(\varphi)$ as a theorem rather than taking it as an axiom. NW is its counterpart in the object language, where the constant $\mathfrak{g}$ names a witness.

  Given (MV), the two requirements coincide, and Non-Degeneracy is equivalent to Necessity Implies Goodness (Theorem~\ref{thm:necessity-goodness}). If $\varphi$ is not neutral, then $\varphi$ or $\neg\varphi$ is good, by (DN). The one that is good strictly implies every necessary formula, and so every necessary formula is good, by (MV); Section~\ref{subsubsec:necessitarian-goods} generalizes this step.
\end{enumerate}

\subsection{Philosophical motivation for BP}\label{subsec:bp-motivation}

The backward propagation axiom (BP) addresses a crucial asymmetry. Consider two cases:

\paragraph*{Case 1: Symmetric implication}
Suppose both $\varphi$ and $\neg\varphi$ necessarily imply $\psi$. Then $\psi$ is a necessary consequence of the disjunction $\varphi \lor \neg\varphi$, which is a tautology. In this case, $\psi$ `happens necessarily' regardless of whether $\varphi$ or $\neg\varphi$ obtains. The non-neutrality of $\psi$ should not make $\varphi$ non-neutral, since $\varphi$ plays no distinctive role in bringing about $\psi$.

\paragraph*{Case 2: Asymmetric implication}
Suppose $\Box(\varphi \rightarrow \psi)$ but $\neg\Box(\neg\varphi \rightarrow \psi)$. Then $\varphi$ specifically contributes to $\psi$ in a way that $\neg\varphi$ does not. If $\psi$ is non-neutral, this asymmetric contribution makes $\varphi$ evaluatively relevant---it connects $\varphi$ to the non-neutral structure in a way that breaks symmetry.

This distinction directly addresses the objection that `both $p$ and $\neg p$ imply tautologies, so $p$ should be neutral'. Under BP, tautologies (which are implied by everything) do not make propositions non-neutral precisely because the implication is symmetric. Only asymmetric connections to non-neutral propositions propagate non-neutrality.

\paragraph*{Relation to Common Conditions}
BP is stronger than the semantic principle Common Conditions (Definition~\ref{def:common-conditions}). Let BP be valid in a model that satisfies (DN), let $\psi$ be a formula that is not neutral in it, and let $\varphi$ follow from each such formula. By (DN), $\neg\psi$ is not neutral either; so $\varphi$ follows from $\psi$ and from $\neg\psi$, and it is a necessary truth. One of $\psi$ and $\neg\psi$, call it $\chi$, is not a necessary truth. So $\neg\varphi$, which holds at no world, strictly implies $\chi$, and $\neg\neg\varphi$ does not. By BP, $\neg\varphi$ is not neutral, and by (DN) neither is $\varphi$. The converse fails, as the model with three worlds at the end of Section~\ref{subsec:soundness} shows: necessary truths are good in it, but BP is not valid.
\subsection{Necessary truths are good: Formal and philosophical justification}

\begin{theorem}[Contradictions Are Non-Neutral]
\label{thm:contradiction-non-neutral}
For any contradiction $\bot$ (where $\Box\neg \bot$):
$$\neg\eta(\bot)$$
\end{theorem}
\begin{proof}
Let $\bot$ be any contradiction and $\mathfrak{g}$ be the contingent witness from axiom CW.

We have:
\begin{enumerate}
    \item $\Box(\bot \rightarrow \mathfrak{g})$ (ex falso quodlibet: contradictions imply everything)
    \item $\neg\Box(\neg \bot \rightarrow \mathfrak{g})$. 
    
    To see this: $\neg \bot$ is a tautology (call it $\top$). If $\Box(\top \rightarrow \mathfrak{g})$, then $\Box\mathfrak{g}$, contradicting the contingency of $\mathfrak{g}$ (axiom CW states $\Diamond\neg\mathfrak{g}$). Therefore $\neg\Box(\neg \bot \rightarrow \mathfrak{g})$.
    
    \item $\neg\eta(\mathfrak{g})$ (by axiom NW)
\end{enumerate}

By axiom BP (asymmetric backward propagation):
$$\bigl(\Box(\bot \rightarrow \mathfrak{g}) \,\land\, \neg\Box(\neg \bot \rightarrow \mathfrak{g}) \,\land\, \neg\eta(\mathfrak{g})\bigr) \;\rightarrow\; \neg\eta(\bot)$$

Therefore $\neg\eta(\bot)$.
\end{proof}
\begin{theorem}[Tautologies Are Non-Neutral]
\label{cor:tautology-non-neutral}
For any tautology $\top$ (where $\Box \top$):
$$\neg\eta(\top)$$
\end{theorem}

\begin{proof}
Let $\top$ be any tautology. Then $\neg \top$ is a contradiction.

By Theorem~\ref{thm:contradiction-non-neutral}: $\neg\eta(\neg \top)$.

By symmetry axiom A3: $\eta(\top) \leftrightarrow \eta(\neg \top)$.

Contraposing: $\neg\eta(\top) \leftrightarrow \neg\eta(\neg \top)$.

Since $\neg\eta(\neg \top)$, we have $\neg\eta(\top)$.

\end{proof}

\begin{proposition}[Universal Non-Neutrality from BP]\label{prop:bp-unn}
For every formula $\varphi$, $\vdash\neg\eta(\varphi)$. The derivation uses BP, A3, CW and NW together with S5, but not the disjunction clauses.
\end{proposition}

\begin{proof}
We first derive $\Diamond(\varphi\wedge\mathfrak{g})\to\neg\eta(\varphi)$.
\begin{enumerate}
\item $\vdash\Box((\varphi\wedge\mathfrak{g})\to\mathfrak{g})$ \hfill tautology, necessitation
\item $\vdash\neg\Box(\neg(\varphi\wedge\mathfrak{g})\to\mathfrak{g})$ \hfill from $\Diamond\neg\mathfrak{g}$ (CW), since $\neg\mathfrak{g}$ implies $\neg(\varphi\wedge\mathfrak{g})\wedge\neg\mathfrak{g}$
\item $\vdash\neg\eta(\varphi\wedge\mathfrak{g})$ \hfill BP with 1, 2 and NW
\item $\vdash\neg\eta(\neg(\varphi\wedge\mathfrak{g}))$ \hfill A3, 3
\item $\vdash\Box(\neg\varphi\to\neg(\varphi\wedge\mathfrak{g}))$ \hfill tautology, necessitation
\item $\vdash\Diamond(\varphi\wedge\mathfrak{g})\to\neg\Box(\neg\neg\varphi\to\neg(\varphi\wedge\mathfrak{g}))$ \hfill S5
\item $\vdash\Diamond(\varphi\wedge\mathfrak{g})\to\neg\eta(\neg\varphi)$ \hfill BP with 4, 5, 6
\item $\vdash\Diamond(\varphi\wedge\mathfrak{g})\to\neg\eta(\varphi)$ \hfill A3, 7
\end{enumerate}
The same derivation with $\neg\varphi$ in place of $\varphi$ gives $\vdash\Diamond(\neg\varphi\wedge\mathfrak{g})\to\neg\eta(\neg\varphi)$, and A3 turns its consequent into $\neg\eta(\varphi)$. Finally, $\Diamond\mathfrak{g}$ (CW) yields $\Diamond((\varphi\wedge\mathfrak{g})\vee(\neg\varphi\wedge\mathfrak{g}))$ and hence $\Diamond(\varphi\wedge\mathfrak{g})\vee\Diamond(\neg\varphi\wedge\mathfrak{g})$; in either case $\neg\eta(\varphi)$.
\end{proof}

Proposition~\ref{prop:bp-unn} is the proof-theoretic route to universal non-neutrality announced at the beginning of this section, and it supplies the premise $\neg\eta(\varphi)$ of the Commutation Lemma~\ref{lem:completeness-facts}(1), on which part~(I) of the proof of the Gap Theorem~\ref{thm:gap} rests.

We have established that all necessary truths (tautologies) and necessary falsehoods (contradictions) are non-neutral. However, proving formally that tautologies are specifically \emph{good} (rather than evil) and contradictions are specifically \emph{evil} (rather than good) requires going beyond pure logical structure. We now appeal to philosophical considerations to justify an additional axiom.

Recall the argument of Section~\ref{subsec:necessitation}. It derives from three principles that necessary truths are good rather than evil or neutral: by Non-Degeneracy and Common Conditions they are not neutral, and by No Necessary Evil they are not evil. That argument can now be weakened: we no longer need to establish that necessary truths are \emph{non-neutral} through philosophical reasoning (we have proven that formally). We need only establish that non-neutral necessary truths cannot be evil.

\paragraph*{Weakened philosophical argument}

The philosophical argument presented in Section~\ref{subsec:necessitation} may now be weakened to talk only about evil rather than neutrality. So weakened, it is the philosophical justification of A2. Together with our formal proof that necessary truths are non-neutral, and with trichotomy, A2 yields that they are good. In the terms of Section~\ref{subsec:necessitation}, the weakened argument needs only No Necessary Evil, which A2 states in the object language. What speaks for this principle is that goodness is the final arbiter: if a necessary truth were evil, its negation would be a good that is incompatible with every other good.

\begin{theorem}[Necessity Implies Goodness in $\mathsf{AL}$]
\label{thm:necessity-goodness-full}
$\vdash\; \Box\varphi \;\rightarrow\; \delta(\varphi)$
\end{theorem}
\begin{proof}
Let $\varphi$ be such that $\Box\varphi$.

By Theorem~\ref{cor:tautology-non-neutral}: $\neg\eta(\varphi)$.

By trichotomy (A1): $\delta(\varphi) \,\vee\, \varepsilon(\varphi) \,\vee\, \eta(\varphi)$.

Since $\neg\eta(\varphi)$: $\delta(\varphi) \,\vee\, \varepsilon(\varphi)$.

By axiom A2: $\Box\varphi \rightarrow \neg\varepsilon(\varphi)$.

Since $\Box\varphi$ holds: $\neg\varepsilon(\varphi)$.

Therefore $\delta(\varphi)$.
\end{proof}

\begin{remark}
This completes the proof that necessity implies goodness. The argument has three components: (1) formal proof of non-neutrality using BP and the contingent witness, (2) philosophical argument that necessary truths cannot be evil, codified in axiom A2, and (3) trichotomy forcing the conclusion that non-neutral, non-evil propositions must be good.

The dependencies can be displayed as follows. Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}) uses the trichotomy part of A1, A2 and the non-neutrality of tautologies (Theorem~\ref{cor:tautology-non-neutral}); Theorem~\ref{cor:tautology-non-neutral} uses A3 and the non-neutrality of contradictions (Theorem~\ref{thm:contradiction-non-neutral}); and Theorem~\ref{thm:contradiction-non-neutral} uses BP, NW and the conjunct $\Diamond\neg\mathfrak{g}$ of CW. Each of these principles is valid in every intended model (Section~\ref{subsec:soundness}). The derivation has the form of the argument for the semantic theorem (Theorem~\ref{thm:necessity-goodness}): NW and BP do the work of Non-Degeneracy and Common Conditions, and A2 that of No Necessary Evil. The validity of BP in the intended models rests, however, on Semantic Universal Non-Neutrality (Proposition~\ref{prop:semantic-universal-nonneutral}), hence on Necessity Implies Goodness and Distribution: no proposition is neutral in an intended model, so the consequent of BP holds there trivially. The derivation therefore recovers Necessity Implies Goodness proof-theoretically from axioms of which one has a soundness proof that uses it. The semantic foundation is a different one: intended models satisfy Necessity Implies Goodness because they satisfy Non-Degeneracy and (MV) (Theorem~\ref{thm:necessity-goodness}), and neither of these conditions says that a necessary truth is good. Further support comes from the philosophical case for A2 and for BP (Sections~\ref{subsec:necessitation} and~\ref{subsec:bp-motivation}). A shorter derivation, which uses NW, A1, A4 and MONO$_\Box$ but neither A2 nor BP, is given in Section~\ref{subsubsec:necessitarian-goods}. It is the proof-theoretic form of the step from Non-Degeneracy and (MV) to Necessity Implies Goodness (Section~\ref{subsec:semantic-condition}).
\end{remark}

\subsubsection{Extensionality and monotonicity}\label{subsubsec:extensionality}

We adopt two additional axioms that govern how evaluative status interacts with logical equivalence and consequence:

\begin{enumerate}
  \item[\textbf{EXT$_\Box$.}] \textbf{Extensionality under necessary equivalence:}
  \[
    \vdash\Box(\varphi\leftrightarrow\psi)\rightarrow(\delta(\varphi)\leftrightarrow\delta(\psi))
  \]
  
Evaluative status is preserved through necessary equivalence.  
  \item[\textbf{MONO$_\Box$.}] \textbf{Monotonicity of goodness:}
  \[
    \vdash\; \bigl(\Box(\varphi\rightarrow\psi)\wedge\delta(\varphi)\bigr)\rightarrow\delta(\psi)
  \]
  
  Goodness is preserved under necessary consequence: if $\varphi$ is good and necessarily implies $\psi$, then $\psi$ is good.
\end{enumerate}

\subsubsection{Conditional independence}

\begin{enumerate}
  \item[\textbf{CIP$_\delta$.}] 
  \[
    \vdash\; \Box\varphi \;\rightarrow\; \bigl(\delta(\varphi)\rightarrow\Box\delta(\varphi)\bigr)
  \]

  \item[\textbf{CIP$_\varepsilon$.}]
  \[
    \vdash\; \Box\varphi \;\rightarrow\; \bigl(\varepsilon(\neg\varphi)\rightarrow\Box\varepsilon(\neg\varphi)\bigr)
  \]
\end{enumerate}

\paragraph*{Philosophical motivation}
The name `conditional independence' has two parts. The independence is the independence of axiology from contingent facts: evaluative standards do not vary merely because the contingent world varies. The qualification `conditional' marks the restriction imposed by the antecedent $\Box\varphi$: the invariance claim is made conditional on the relevant proposition's necessary modal status.

The conditional independence schemata (CIP$_\delta$) and (CIP$_\varepsilon$) express that evaluative facts about necessary truths are themselves necessary. If a proposition is already necessary, then its evaluative status, once established, is stable across possible worlds. 

The motivation is that evaluative criteria should be independent from contingent facts. To illustrate: suppose we say `murder is evil'. If axiology were not independent of contingencies, then to bring about goodness one might change either the world (refrain from murder) or the criteria (redefine what counts as evil). The independence axioms ensure that evaluative standards are not themselves contingent on worldly facts.

This is weaker than asserting unconditional independence (that \emph{every} evaluative fact is necessary). The unconditional claim does not follow from the axioms stated so far; Section~\ref{subsec:independence-property} adds it as the axiom IP.

\subsubsection{Theorems on evaluative distinctions}

\begin{theorem}[Non-Equivalence from Evaluative Difference]
\label{thm:eval-difference}
$$\delta(\varphi)\ \rightarrow\ \bigl(\varepsilon(\psi)\rightarrow\neg\Box(\varphi\leftrightarrow\psi)\bigr)$$
\end{theorem}

\begin{proof}
Assume $\delta(\varphi)$ and $\varepsilon(\psi)$. Suppose toward contradiction that $\Box(\varphi\leftrightarrow\psi)$.

By $\Box(\varphi\leftrightarrow\psi)$ and EXT$_\Box$: $\delta(\varphi)\leftrightarrow\delta(\psi)$.

From $\delta(\varphi)$ we obtain $\delta(\psi)$.

By A4, we have $\varepsilon(\psi)\leftrightarrow\delta(\neg\psi)$.

From $\varepsilon(\psi)$ we obtain $\delta(\neg\psi)$.

Since $\Box(\varphi\leftrightarrow\psi)$, we also have $\Box(\neg\varphi\leftrightarrow\neg\psi)$.

By EXT$_\Box$ applied to this: $\delta(\neg\varphi)\leftrightarrow\delta(\neg\psi)$.

From $\delta(\neg\psi)$ we obtain $\delta(\neg\varphi)$.

But now we have both $\delta(\varphi)$ and $\delta(\neg\varphi)$, contradicting trichotomy (A1).

Therefore $\neg\Box(\varphi\leftrightarrow\psi)$.

\end{proof}

\begin{theorem}[De Morgan-Style Relations]
\label{thm:demorgan}
$$\delta(\varphi\wedge\psi)\rightarrow\neg\bigl(\varepsilon(\varphi)\vee\varepsilon(\psi)\bigr)$$
\end{theorem}

\begin{proof}
Assume $\delta(\varphi\wedge\psi)$.

The tautology $(\varphi\wedge\psi)\to\varphi$ gives $\Box((\varphi\wedge\psi)\to\varphi)$.

By MONO$_\Box$: $\bigl(\Box((\varphi\wedge\psi)\to\varphi)\wedge\delta(\varphi\wedge\psi)\bigr)\to\delta(\varphi)$.

Therefore $\delta(\varphi)$.

Similarly, from $\Box((\varphi\wedge\psi)\to\psi)$ we obtain $\delta(\psi)$.

By A4: if $\varepsilon(\varphi)$, then $\delta(\neg\varphi)$.

But $\delta(\varphi)$ and $\delta(\neg\varphi)$ contradict trichotomy.

Therefore $\neg\varepsilon(\varphi)$.

Similarly, $\neg\varepsilon(\psi)$.

Hence $\neg\bigl(\varepsilon(\varphi)\vee\varepsilon(\psi)\bigr)$.
\end{proof}

\subsection{The independence property}\label{subsec:independence-property}

\begin{enumerate}
  \item[\textbf{IP.}] \textbf{Independence:}
  \[
    \vdash\; \delta(\varphi)\rightarrow\Box\delta(\varphi)
  \]
\end{enumerate}
IP is the object-language counterpart of Semantic Independence (Proposition~\ref{prop:semantic-independence}) and is valid in every model, because $A_M$ does not depend on the world of evaluation. It is not derivable from the other axioms. Consider the structure with two worlds in which $\mathfrak{g}$ holds at exactly one world, $\delta(\varphi)$ holds at a world exactly when $\varphi$ holds there, $\varepsilon(\varphi)$ exactly when $\varphi$ fails there, and $\eta(\varphi)$ nowhere; it arises from a world-relative valuation and so violates VI. Every other axiom of $\mathsf{AL}$ is valid in it, and modus ponens and necessitation preserve validity in it, but $\delta(p)\to\Box\delta(p)$ fails when $p$ holds at one world only. CIP$_\delta$ is IP weakened by the antecedent $\Box\varphi$, and CIP$_\varepsilon$ follows from IP and A4.

\begin{theorem}[Iteration of $\delta$]
\label{thm:iteration}
$\delta(\varphi) \leftrightarrow \delta(\delta(\varphi))$
\end{theorem}

\begin{proof}
$(\rightarrow)$ Assume $\delta(\varphi)$. By the Independence Property,
$\Box\delta(\varphi)$. By Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}),
$\delta(\delta(\varphi))$.

($\leftarrow$) Assume $\delta(\delta(\varphi))$ and suppose for reductio $\neg\delta(\varphi)$. By Universal Non-Neutrality from BP (Proposition~\ref{prop:bp-unn}) and A1, $\varepsilon(\varphi)$; by A4, $\delta(\neg\varphi)$; by IP, $\Box\delta(\neg\varphi)$; and by A4 and exclusivity under necessitation, $\Box\neg\delta(\varphi)$. By Theorem~\ref{thm:necessity-goodness-full}, $\delta(\neg\delta(\varphi))$, that is, $\varepsilon(\delta(\varphi))$ by A4. This contradicts $\delta(\delta(\varphi))$ by exclusivity.
\end{proof}

\subsection{Soundness}\label{subsec:soundness}
\paragraph*{Axiom schemata of $\mathsf{AL}$}
\begin{enumerate}
  \item[\textbf{A1.}] \textbf{Trichotomy:}
  \[
    \vdash\; \delta(\varphi)\ \vee\ \varepsilon(\varphi)\ \vee\ \eta(\varphi)
  \]
  Exclusivity: $\vdash\neg(\delta(\varphi)\wedge\varepsilon(\varphi))\wedge\neg(\delta(\varphi)\wedge\eta(\varphi))\wedge\neg(\varepsilon(\varphi)\wedge\eta(\varphi))$.
  
  \textit{Soundness:} True in every model by the total ordering of $V$ and the semantic definitions of $\delta, \varepsilon, \eta$.

  \item[\textbf{A2.}] \textbf{No necessary evil:}
  \[
   \vdash\; \Box\varphi \;\rightarrow\; \neg\varepsilon(\varphi)
  \]
  
  \textit{Soundness:} By (MV), intended models satisfy No Necessary Evil (Theorem~\ref{thm:necessity-goodness}(3)). So if $M,w\models\Box\varphi$, then $\varphi$ is not evil in $M$, that is, $M,w\not\models\varepsilon(\varphi)$.

  \item[\textbf{A3.}] \textbf{Symmetry of neutrality:}
  \[
    \vdash\; \eta(\varphi) \;\leftrightarrow\; \eta(\neg\varphi)
  \]
  
  \textit{Soundness:} True in every model: by (DN), $\eta(\neg\varphi)$ holds iff $A \llbracket\varphi\rrbracket_M  = A \llbracket\neg\varphi\rrbracket_M $, and by symmetry of equality this is the condition for $\eta(\varphi)$.

  \item[\textbf{BP.}] \textbf{Asymmetric backward propagation of non-neutrality:}
  \[
    \vdash\; \bigl(\Box(\varphi\rightarrow\psi) \,\land\, \neg\Box(\neg\varphi\rightarrow\psi) \,\land\, \neg\eta(\psi)\bigr) \;\rightarrow\; \neg\eta(\varphi)
  \]
  \textbf{Soundness of BP.}
Let $M$ be an intended model. Assume the antecedent holds at
an arbitrary world $w$:
\begin{enumerate}
    \item[(a)] $M, w \models \Box(\varphi \to \psi)$
    \item[(b)] $M, w \models \neg\Box(\neg\varphi \to \psi)$
    \item[(c)] $M, w \models \neg\eta(\psi)$
\end{enumerate}
From~(a), $\neg\varphi \lor \psi$ is a necessary truth. By Necessity
Implies Goodness (Theorem~\ref{thm:necessity-goodness}), which intended models
satisfy independently of any axiom of~$\mathsf{AL}$:
\[
    M, w \models \delta(\neg\varphi \lor \psi).
\]
By the disjunction semantics:
\[
    M, w \models \delta(\neg\varphi) \lor \delta(\psi).
\]
We consider each case.

\medskip
\noindent\textit{Case~1}: $\delta(\psi)$.

Suppose for contradiction that $\eta(\varphi)$, i.e.\
$A\llbracket\varphi\rrbracket_{M} =
A\llbracket\neg\varphi\rrbracket_{M}$.
By Semantic Universal Non-Neutrality (Proposition~\ref{prop:semantic-universal-nonneutral}), every intended model satisfies
$A\llbracket\varphi\rrbracket_{M} \neq
A\llbracket\neg\varphi\rrbracket_{M}$.
This is a contradiction. Therefore $\neg\eta(\varphi)$.

\medskip
\noindent\textit{Case~2}: $\delta(\neg\varphi)$.

Then
\[
A\llbracket\neg\varphi\rrbracket_{M} >
A\llbracket\varphi\rrbracket_{M}
\]
by the semantic clause for $\delta$, so
\[
A\llbracket\varphi\rrbracket_{M} \neq
A\llbracket\neg\varphi\rrbracket_{M},
\]
whence $\neg\eta(\varphi)$ by definition.

\medskip
In both cases $M, w \models \neg\eta(\varphi)$, which is the
consequent of~BP. Since $M$ and $w$ were arbitrary,~BP is
valid in all intended models. \qed

  \item[\textbf{CW.}] \textbf{Contingent witness:}
  \[
    \vdash\; \Diamond\mathfrak{g} \,\land\, \Diamond\neg\mathfrak{g}
  \]
  
  \textit{Soundness:} In intended models $\llbracket\mathfrak{g}\rrbracket_M$ belongs to some worlds and not to others, so $\Diamond\mathfrak{g}\wedge\Diamond\neg\mathfrak{g}$ holds at every world. This condition on the model class is distinct from Non-Degeneracy.

  \item[\textbf{NW.}] \textbf{Non-neutrality of witness:}
  \[
    \vdash\; \neg\eta(\mathfrak{g})
  \]
  
  \textit{Soundness:} No proposition is neutral in an intended model (Semantic Universal Non-Neutrality, Proposition~\ref{prop:semantic-universal-nonneutral}, whose proof does not use the witness). Hence
  \[
  A\llbracket\mathfrak{g}\rrbracket_M \neq
  A\llbracket\neg\mathfrak{g}\rrbracket_M
  \]
  in every intended model, and $\neg\eta(\mathfrak{g})$ holds at every world.

  \item[\textbf{EXT$_\Box$.}] \textbf{Extensionality under necessary equivalence:}
  \[
    \vdash\; \Box(\varphi\leftrightarrow\psi)\rightarrow(\delta(\varphi)\leftrightarrow\delta(\psi))
  \]
  
\textit{Soundness:} In intended models, the Ideal World Theorem~\ref{thm:ideal}(2) gives $\delta(\varphi)\to\delta(\psi)$ when $\Box(\varphi\to\psi)$ holds and $\delta(\psi)\to\delta(\varphi)$ when $\Box(\psi\to\varphi)$ holds.

  \item[\textbf{MONO$_\Box$.}] \textbf{Monotonicity of goodness:}
  \[
    \vdash\; \bigl(\Box(\varphi\rightarrow\psi)\wedge\delta(\varphi)\bigr)\rightarrow\delta(\psi)
  \]

  \textit{Soundness:} Assume $M,w \models \Box(\varphi \to \psi)$ and
  $M,w \models \delta(\varphi)$. Since $\Box(\varphi \to \psi)$ is
  equivalent to $\Box(\neg\varphi \lor \psi)$, Necessity Implies Goodness
  gives
  \[
    M,w \models \delta(\neg\varphi \lor \psi).
  \]
  By disjunction semantics,
  \[
    M,w \models \delta(\neg\varphi) \lor \delta(\psi).
  \]
  But $M,w \models \delta(\varphi)$ entails
  \[
    A\llbracket\varphi\rrbracket_M > A\llbracket\neg\varphi\rrbracket_M.
  \]
  Hence $M,w \not\models \delta(\neg\varphi)$, since by (DN) that would require
  $A\llbracket\neg\varphi\rrbracket_M > A\llbracket\varphi\rrbracket_M$.
  The first disjunct is therefore impossible, so $M,w \models \delta(\psi)$.

  \item[\textbf{CIP$_\delta$.}] \textbf{Conditional independence for goodness:}
  \[
    \vdash\; \Box\varphi \;\rightarrow\; \bigl(\delta(\varphi)\rightarrow\Box\delta(\varphi)\bigr)
  \]
  
  \textit{Soundness:} The value function $A$ is global (not world-relative). If $\varphi$ is necessarily true and good in one world, it is good in all worlds.

  \item[\textbf{CIP$_\varepsilon$.}] \textbf{Conditional independence for evil:}
  \[
    \vdash\; \Box\varphi \;\rightarrow\; \bigl(\varepsilon(\neg\varphi)\rightarrow\Box\varepsilon(\neg\varphi)\bigr)
  \]
  
  \textit{Soundness:} By the same reasoning as CIP$_\delta$, evaluative status of necessary propositions is stable across worlds.

  \item[\textbf{DISJ-SEM.}] \textbf{Disjunction evaluative semantics:}
  \[
    \vdash\; \delta(\varphi\lor\psi) \to (\delta(\varphi)\lor\delta(\psi))
  \]
  
  \textit{Soundness:} By the disjunction semantics
  $$M,w \models \delta(\varphi \lor \psi) \iff M,w \models \delta(\varphi) \text{ or } M,w \models \delta(\psi)$$
  
  The axiom captures the forward direction, which is trivially valid. (The converse also holds; it is not needed as an axiom, since it follows from MONO$_\Box$.)

  \item[\textbf{A4.}] \textbf{Negation:}
  \[
    \vdash\; \varepsilon(\varphi) \;\leftrightarrow\; \delta(\neg\varphi)
  \]
  
  \textit{Soundness:} $M,w\models\varepsilon(\varphi)$ iff $A\llbracket\neg\varphi\rrbracket_M>_V A\llbracket\varphi\rrbracket_M$ iff, by (DN), $A\llbracket\neg\varphi\rrbracket_M>_V A\llbracket\neg\neg\varphi\rrbracket_M$, iff $M,w\models\delta(\neg\varphi)$.

  \item[\textbf{IP.}] \textbf{Independence:}
  \[
    \vdash\; \delta(\varphi)\rightarrow\Box\delta(\varphi)
  \]
  
  \textit{Soundness:} Semantic Independence (Proposition~\ref{prop:semantic-independence}).
\end{enumerate}

The list is not minimal. A2, A3, BP, EXT$_\Box$, CIP$_\delta$ and CIP$_\varepsilon$ are derivable in S5 from the other seven axioms. By NW, A1 and A4, one of $\mathfrak{g}$ and $\neg\mathfrak{g}$ is good; if $\Box\varphi$, both strictly imply $\varphi$, so $\varphi$ is good by MONO$_\Box$. This gives $\Box\varphi\to\delta(\varphi)$ and, by exclusivity, A2. EXT$_\Box$ is MONO$_\Box$ applied in both directions, and with A1 and A4 it gives A3. Since $\varphi\vee\neg\varphi$ is good, DISJ-SEM and A4 make $\varphi$ good or evil; so $\neg\eta(\varphi)$ is a theorem, and BP follows from it. CIP$_\delta$ follows from IP, and CIP$_\varepsilon$ from IP and A4. We keep the longer list because each of these axioms states a principle of its own, and because BP yields universal non-neutrality without DISJ-SEM (Proposition~\ref{prop:bp-unn}). Without DISJ-SEM, BP is not derivable from the others: if exactly the sets that include $\{w_1,w_2\}$ are good in an intensional model with three worlds, and $\mathfrak{g}$ expresses $\{w_1,w_2\}$, all axioms other than BP and DISJ-SEM are valid, but $\{w_1\}$, which strictly implies $\mathfrak{g}$, is neutral.

\subsection{Completeness}\label{subsec:completeness}

The axioms of S5 and those listed in Section~\ref{subsec:soundness} are valid in every intended model (Definition~\ref{def:intended}), and modus ponens and necessitation preserve validity in a model; hence every theorem of $\mathsf{AL}$ is valid in every intended model. This subsection proves the converse, also for consequence from premises. The countermodels built below have abstract propositions, one for each set of worlds; no proposition in them is a formula or is built from formulas. Maximal consistent sets of formulas serve only to label their worlds, as Section~\ref{sec:language} allows.

We write $\vdash\varphi$ when $\varphi$ is derivable by modus ponens and necessitation from the instances, in the full language, of the axiom schemata of S5 and of the axioms listed in Section~\ref{subsec:soundness}. For a set $\Gamma$ of formulas, $\Gamma\vdash\varphi$ means that $\vdash\varphi$ or $\vdash(\gamma_1\wedge\dots\wedge\gamma_n)\to\varphi$ for some $\gamma_1,\dots,\gamma_n\in\Gamma$; necessitation is not applied to premises. $\Gamma$ is \emph{consistent} iff there is no formula $\psi$ such that $\Gamma\vdash\psi$ and $\Gamma\vdash\neg\psi$, and \emph{maximal consistent} iff it is consistent and contains $\psi$ or $\neg\psi$ for every formula $\psi$.

\begin{definition}[Designation Structure]\label{def:designation}
A \emph{designation structure} is a triple $D=(W,\iota,w^*)$, where $W$ is a non-empty set, $\iota$ assigns a subset of $W$ to each propositional variable and to $\mathfrak{g}$, with $\emptyset\neq\iota(\mathfrak{g})\neq W$, and $w^*\in W$ is the \emph{designated world}. The \emph{truth set} $\lvert\varphi\rvert_D\subseteq W$ of a formula $\varphi$ is defined by recursion: $\lvert q\rvert_D=\iota(q)$ for $q$ a propositional variable or $\mathfrak{g}$; $\lvert\neg\varphi\rvert_D=W\setminus\lvert\varphi\rvert_D$; $\lvert\varphi\vee\psi\rvert_D=\lvert\varphi\rvert_D\cup\lvert\psi\rvert_D$; $\lvert\Box\varphi\rvert_D=W$ if $\lvert\varphi\rvert_D=W$, and $\emptyset$ otherwise; $\lvert\delta(\varphi)\rvert_D=W$ if $w^*\in\lvert\varphi\rvert_D$, and $\emptyset$ otherwise; $\lvert\varepsilon(\varphi)\rvert_D=W$ if $w^*\notin\lvert\varphi\rvert_D$, and $\emptyset$ otherwise; and $\lvert\eta(\varphi)\rvert_D=\emptyset$.
\end{definition}

\begin{lemma}[Designation Models]\label{lem:designation}
Let $D=(W,\iota,w^*)$ be a designation structure, let $\mathsf{lo}<_V\mathsf{hi}$ be two values, and let $\{p_{W_1} : W_1\subseteq W\}$ be a set of pairwise distinct objects, one for each subset of $W$, none of which is a formula. Let $M_D$ be the structure whose propositions are these objects, with $\mathsf{neg}(p_{W_1})=p_{W\setminus W_1}$ and $\mathsf{or}(p_{W_1},p_{W_2})=p_{W_1\cup W_2}$; $\mathsf{nec}(p_{W_1})=p_W$ if $W_1=W$, and $p_\emptyset$ otherwise; $\mathsf{good}(p_{W_1})=p_W$ if $w^*\in W_1$, and $p_\emptyset$ otherwise; $\mathsf{evil}(p_{W_1})=p_W$ if $w^*\notin W_1$, and $p_\emptyset$ otherwise; $\mathsf{neut}(p_{W_1})=p_\emptyset$; $I_M(q)=p_{\iota(q)}$ for every propositional variable $q$ and for $q=\mathfrak{g}$; $A_M(p_{W_1})=\mathsf{hi}$ if $w^*\in W_1$, and $A_M(p_{W_1})=\mathsf{lo}$ otherwise; and with the worlds $\hat w=\{p_{W_1} : w\in W_1\}$ for $w\in W$. Then:
\begin{enumerate}
\item $M_D$ is a model, in which $p_{W_1}$ belongs exactly to the worlds $\hat w$ with $w\in W_1$;
\item $\llbracket\varphi\rrbracket_{M_D}=p_{\lvert\varphi\rvert_D}$ for every formula $\varphi$; hence $M_D,\hat w\models\varphi$ iff $w\in\lvert\varphi\rvert_D$;
\item $M_D$ is an intended model.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since the objects $p_{W_1}$ are pairwise distinct, $p_{W_1}\in\hat w$ iff $w\in W_1$. The propositions are closed under the operations, and the conditions on models (Definition~\ref{def:model}) hold: $p_{W\setminus W_1}\in\hat w$ iff $p_{W_1}\notin\hat w$; $p_{W_1\cup W_2}\in\hat w$ iff $p_{W_1}\in\hat w$ or $p_{W_2}\in\hat w$; $\mathsf{nec}(p_{W_1})\in\hat w$ iff $W_1=W$ iff $p_{W_1}$ belongs to every world. Exactly one of $W_1$ and $W\setminus W_1$ contains $w^*$, so $A_M(p_{W_1})\neq A_M(\mathsf{neg}(p_{W_1}))$, and $\mathsf{good}(p_{W_1})\in\hat w$ iff $w^*\in W_1$ iff $A_M(p_{W_1})=\mathsf{hi}>_V\mathsf{lo}=A_M(\mathsf{neg}(p_{W_1}))$; the conditions for $\mathsf{evil}$ and $\mathsf{neut}$ hold likewise.

(2) By induction on $\varphi$: each operation of $M_D$ mirrors the corresponding clause of Definition~\ref{def:designation}. For instance, $\llbracket\delta(\varphi)\rrbracket_{M_D}=\mathsf{good}(p_{\lvert\varphi\rvert_D})$, which is $p_W$ if $w^*\in\lvert\varphi\rvert_D$ and $p_\emptyset$ otherwise, that is, $p_{\lvert\delta(\varphi)\rvert_D}$. The second part follows by~(1).

(3) (DN) holds because $\mathsf{neg}(\mathsf{neg}(p_{W_1}))=p_{W_1}$. By~(2), $\Box\varphi$ holds at some world of $M_D$ iff $\lvert\varphi\rvert_D=W$, and $A\llbracket\varphi\rrbracket_{M_D}=\mathsf{hi}$ iff $w^*\in\lvert\varphi\rvert_D$. Non-Degeneracy: since $w^*$ belongs to exactly one of $\lvert\varphi\rvert_D$ and $\lvert\neg\varphi\rvert_D$, exactly one of $\varphi$ and $\neg\varphi$ has the value $\mathsf{hi}$, and so no formula is neutral. Distribution: $w^*\in\lvert\varphi\vee\psi\rvert_D$ iff $w^*\in\lvert\varphi\rvert_D$ or $w^*\in\lvert\psi\rvert_D$. (MV): if $M_D\models\Box(\varphi\to\psi)$, then $\lvert\varphi\rvert_D\subseteq\lvert\psi\rvert_D$, so $A\llbracket\varphi\rrbracket_{M_D}=\mathsf{hi}$ implies $A\llbracket\psi\rrbracket_{M_D}=\mathsf{hi}$; since $\mathsf{lo}$ and $\mathsf{hi}$ are the only values of $M_D$, $A\llbracket\varphi\rrbracket_{M_D}\le_V A\llbracket\psi\rrbracket_{M_D}$. Finally, $I_M(\mathfrak{g})=p_{\iota(\mathfrak{g})}$ belongs to some but not all worlds, since $\emptyset\neq\iota(\mathfrak{g})\neq W$.
\end{proof}

For finite $W$, $M_D$ is the intensional model of Remark~\ref{rem:ideal} with ideal world $w^*$, except that its propositions are objects associated with sets of worlds, not the sets themselves. The Designation Lemma~\ref{lem:designation} does not need $W$ to be finite.

\begin{lemma}[Commutation with the Connectives]\label{lem:completeness-facts}
For all formulas $\varphi$ and $\psi$:
\begin{enumerate}
\item $\vdash\delta(\varphi)\vee\delta(\neg\varphi)$ and $\vdash\neg\delta(\varphi)\leftrightarrow\delta(\neg\varphi)$;
\item $\vdash(\delta(\varphi)\wedge\delta(\psi))\to\delta(\varphi\wedge\psi)$;
\item $\vdash\delta(\varphi\to\psi)\to(\delta(\varphi)\to\delta(\psi))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A1 gives $\delta(\varphi)\vee\varepsilon(\varphi)\vee\eta(\varphi)$, Universal Non-Neutrality from BP (Proposition~\ref{prop:bp-unn}) gives $\neg\eta(\varphi)$, and A4 replaces $\varepsilon(\varphi)$ by $\delta(\neg\varphi)$. Exclusivity in A1, together with A4, gives $\neg(\delta(\varphi)\wedge\delta(\neg\varphi))$.

(2) Assume $\delta(\varphi)$, $\delta(\psi)$ and $\neg\delta(\varphi\wedge\psi)$. By~(1), $\delta(\neg(\varphi\wedge\psi))$. Since $\Box(\neg(\varphi\wedge\psi)\leftrightarrow(\neg\varphi\vee\neg\psi))$ is a theorem, EXT$_\Box$ gives $\delta(\neg\varphi\vee\neg\psi)$, and DISJ-SEM gives $\delta(\neg\varphi)\vee\delta(\neg\psi)$. By~(1), this contradicts $\delta(\varphi)\wedge\delta(\psi)$.

(3) From $\delta(\varphi\to\psi)$ and $\delta(\varphi)$, (2) gives $\delta((\varphi\to\psi)\wedge\varphi)$, and MONO$_\Box$ with the theorem $\Box(((\varphi\to\psi)\wedge\varphi)\to\psi)$ gives $\delta(\psi)$.
\end{proof}

\begin{theorem}[Strong Completeness]\label{thm:completeness}
For every set $\Gamma$ of formulas and every formula $\varphi$, $\Gamma\vdash\varphi$ iff $\varphi$ holds at every world of every intended model at which every member of $\Gamma$ holds. If $\Gamma\nvdash\varphi$, some designation model $M_D$ (Lemma~\ref{lem:designation}) has a world at which every member of $\Gamma$ holds and $\varphi$ fails. In particular, a formula is a theorem of $\mathsf{AL}$ iff it is valid in every intended model.
\end{theorem}

\begin{proof}
If $\Gamma\vdash\varphi$, then $\varphi$ or $(\gamma_1\wedge\dots\wedge\gamma_n)\to\varphi$, for some $\gamma_i\in\Gamma$, is a theorem and therefore valid in every intended model; so $\varphi$ holds wherever $\gamma_1,\dots,\gamma_n$ hold. Conversely, suppose that $\Gamma\nvdash\varphi$. We use the standard properties of maximal consistent sets: such a set contains every formula derivable from finitely many of its members, contains exactly one of $\psi$ and $\neg\psi$, and contains $\psi\vee\chi$ iff it contains $\psi$ or $\chi$.

\emph{Step 1.} $\Gamma\cup\{\neg\varphi\}$ is consistent, since otherwise $\Gamma\vdash\varphi$ by classical propositional logic. Since the language is countable, Lindenbaum's construction extends it to a maximal consistent set $\Delta_0$.

\emph{Step 2.} Let $N_0=\{\psi : \Box\psi\in\Delta_0\}$, and let $W_c$ be the set of maximal consistent sets $\Delta$ with $N_0\subseteq\Delta$. The set $\Delta_0$ of Step~1 is maximal consistent and, by axiom T, includes $N_0$; so $\Delta_0\in W_c$. For every $\Delta\in W_c$ and every formula $\psi$, $\Box\psi\in\Delta$ iff $\Box\psi\in\Delta_0$ iff $\psi\in\Delta'$ for every $\Delta'\in W_c$. The first equivalence follows from axioms 4 and 5. For the second, if $\Box\psi\notin\Delta_0$, then $N_0\cup\{\neg\psi\}$ is consistent, by axiom K and necessitation, and a maximal consistent extension of it belongs to $W_c$ and does not contain $\psi$.

\emph{Step 3.} Let $\Delta^*=\{\psi : \delta(\psi)\in\Delta_0\}$. (a) For every $\psi$, exactly one of $\psi$ and $\neg\psi$ belongs to $\Delta^*$, by the Commutation Lemma~\ref{lem:completeness-facts}(1). (b) If $\vdash\psi$, then $\vdash\Box\psi$, so $\vdash\delta(\psi)$ by Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}), and $\psi\in\Delta^*$. (c) If $\psi\in\Delta^*$ and $\psi\to\chi\in\Delta^*$, then $\chi\in\Delta^*$, by Lemma~\ref{lem:completeness-facts}(3). By (b) and (c), $\Delta^*$ contains every formula derivable from finitely many of its members; by (a), it is therefore consistent and maximal. (d) If $\Box\psi\in\Delta_0$, then $\delta(\psi)\in\Delta_0$ by Theorem~\ref{thm:necessity-goodness-full}, so $\psi\in\Delta^*$. Hence $\Delta^*\in W_c$.

\emph{Step 4.} For every $\Delta\in W_c$ and every $\psi$: $\delta(\psi)\in\Delta$ iff $\delta(\psi)\in\Delta_0$; $\varepsilon(\psi)\in\Delta$ iff $\psi\notin\Delta^*$; and $\eta(\psi)\notin\Delta$. If $\delta(\psi)\in\Delta_0$, IP gives $\Box\delta(\psi)\in\Delta_0$, so $\delta(\psi)\in\Delta$. If $\delta(\psi)\notin\Delta_0$, then $\delta(\neg\psi)\in\Delta_0$ by Lemma~\ref{lem:completeness-facts}(1), so $\delta(\neg\psi)\in\Delta$ in the same way, and $\delta(\psi)\notin\Delta$ by Lemma~\ref{lem:completeness-facts}(1). By A4, $\varepsilon(\psi)\in\Delta$ iff $\delta(\neg\psi)\in\Delta$ iff $\delta(\neg\psi)\in\Delta_0$ iff $\neg\psi\in\Delta^*$ iff $\psi\notin\Delta^*$, by~(a). Finally, $\vdash\neg\eta(\psi)$ by Universal Non-Neutrality from BP (Proposition~\ref{prop:bp-unn}).

\emph{Step 5.} Let $\iota_c(q)=\{\Delta\in W_c : q\in\Delta\}$ for every propositional variable $q$ and for $q=\mathfrak{g}$. By CW, $\Diamond\mathfrak{g}\wedge\Diamond\neg\mathfrak{g}\in\Delta_0$, so Step~2 gives $\emptyset\neq\iota_c(\mathfrak{g})\neq W_c$, and $D_c=(W_c,\iota_c,\Delta^*)$ is a designation structure. For every formula $\psi$ and every $\Delta\in W_c$, $\Delta\in\lvert\psi\rvert_{D_c}$ iff $\psi\in\Delta$. The proof is by induction on $\psi$. For variables and $\mathfrak{g}$ the claim holds by the definition of $\iota_c$; for $\neg$ and $\vee$, by maximality; for $\Box$, by Step~2. For $\delta$: $\Delta\in\lvert\delta(\psi)\rvert_{D_c}$ iff $\Delta^*\in\lvert\psi\rvert_{D_c}$ iff $\psi\in\Delta^*$, by the induction hypothesis, since $\Delta^*\in W_c$; and $\psi\in\Delta^*$ iff $\delta(\psi)\in\Delta_0$ iff $\delta(\psi)\in\Delta$, by Step~4. For $\varepsilon$: $\Delta\in\lvert\varepsilon(\psi)\rvert_{D_c}$ iff $\Delta^*\notin\lvert\psi\rvert_{D_c}$ iff $\psi\notin\Delta^*$ iff $\varepsilon(\psi)\in\Delta$, by Step~4. For $\eta$: $\lvert\eta(\psi)\rvert_{D_c}=\emptyset$, and $\eta(\psi)\notin\Delta$ by Step~4.

\emph{Step 6.} By the Designation Lemma~\ref{lem:designation}, $M_{D_c}$ is an intended model, and $M_{D_c},\hat\Delta\models\psi$ iff $\psi\in\Delta$, for every $\Delta\in W_c$ and every formula $\psi$. Every member of $\Gamma$ holds at $\hat\Delta_0$, and $\varphi$ fails there.
\end{proof}

The countermodels of the Completeness Theorem~\ref{thm:completeness} are designation models. Hence $\mathsf{AL}$ is also complete for the class of designation models. The soundness proofs use the condition (MV) on intended models (Definition~\ref{def:intended}) only through Common Conditions and No Necessary Evil. Together with Non-Degeneracy, these yield Necessity Implies Goodness (Theorem~\ref{thm:necessity-goodness}). So $\mathsf{AL}$ has the same theorems if these two principles take the place of (MV) in the definition. The designation models also satisfy the Local Peak Property (Definition~\ref{def:lpp}): a good proposition has the value $\mathsf{hi}$, which no value in the model exceeds, and a proposition that is not good has the value $\mathsf{lo}$, below the value of its negation, which is logically related to it. So adding the Local Peak Property to Definition~\ref{def:intended} would not change the theorems either. Consequence from premises that hold at every world reduces to the local notion: $\varphi$ holds at every world of every intended model in which every member of $\Gamma$ holds at every world iff $\{\Box\gamma : \gamma\in\Gamma\}\vdash\varphi$. Completeness is compatible with the Gap Theorem~\ref{thm:gap}: for a propositional variable $p$, each of $\delta(p)$ and $\delta(\neg p)$ fails in some intended model (Underdetermination Lemma~\ref{lem:underdetermination}), so neither is valid, and $\mathsf{AL}$ proves neither, although it proves their disjunction.

\begin{remark}[The Operator `Actually']\label{rem:actually}
The clause for $\delta$ in Definition~\ref{def:designation} is the clause for the operator `actually' in S5 with a designated world \citep{crossley1977}: $\delta(\varphi)$ holds at a world iff $\varphi$ holds at the designated world. The theorems of $\mathsf{AL}$ without $\mathfrak{g}$, $\varepsilon$ and $\eta$ are therefore the formulas that hold, with $\delta$ read as `actually', at every world of every such model. The Completeness Theorem~\ref{thm:completeness} gives this for models with at least two worlds, in which $\mathfrak{g}$ can be contingent; a model with one world satisfies the same formulas as the model with two copies of that world, one of them designated. The formal structure is thus a known one. $\mathsf{AL}$ obtains it from an order of values, and reads the designated world as the ideal and not as the actual world.
\end{remark}

\section{Incompleteness and the fact--value gap}\label{sec:incompleteness}

The relationship between descriptive and evaluative propositions has been central to meta-ethics since Moore and Hume. The `naturalistic fallacy' encompasses claims that evaluative properties cannot be identified with natural properties, that evaluative terms cannot be defined in descriptive vocabulary, and that evaluative conclusions cannot be derived from descriptive premises \citep{hume1739,moore1903}. Contemporary debates divide among expressivists (evaluative language expresses attitudes, not facts; \citealt{gibbard1990,blackburn1993,gibbard2003}), non-naturalist realists (normative facts are irreducibly distinct from natural facts; \citealt{enoch2011,parfit2011}), and naturalists pursuing synthetic identity \citep{sturgeon1985,brink1989} or definitional reduction \citep{jackson1998}. Recent work continues exploring these questions \citep{schroeder2007,ridge2014}.

This section proceeds as follows. $\mathsf{AL}$ is negation-incomplete on evaluative formulas: it proves that one of $\varphi$ and $\neg\varphi$ is good and, for some $\varphi$, does not prove which. The gap does not depend on the exclusion of neutral propositions. Descriptive premises do not close it, since from them $\mathsf{AL}$ derives that a descriptive proposition is good only if it derives that the proposition is necessary (Sections~\ref{subsec:two-notions} and~\ref{subsec:gap-axiological-logic}). $\mathsf{AL}$ is nevertheless complete for the class of its intended models. The gap is therefore not a weakness of the proof system: the constraints on valuations leave open which valuation is the genuine one (Sections~\ref{subsec:semantic-incompleteness} and~\ref{subsec:link}). If there is one genuine order of values and it is necessary, some necessary evaluative truths are unprovable. Some goods do not depend on this assumption, because they follow from one good of each valuation that may be the genuine one. For the others we ask whether the genuine valuation can be found by evaluating the choice between valuations (Section~\ref{subsec:necessary-values}), and we show that a consistent theory that contains S5 and a modest amount of arithmetic and is closed under the replacement of provably equivalent formulas cannot define the goodness of all its own sentences (Section~\ref{subsec:self-reference}). Section~\ref{subsec:naturalistic-fallacy} states what these results imply for the naturalistic fallacy, and what they leave open.

\subsection{Two notions of incompleteness}\label{subsec:two-notions}

\emph{Syntactic consequence}, $\Gamma\vdash\varphi$, is relative to axioms and rules of inference. \emph{Semantic consequence}, $\Gamma\models\varphi$, concerns truth in models: $\varphi$ holds wherever all members of $\Gamma$ hold, in every model of a given class. Incompleteness can accordingly mean two things. We call a formula \emph{valid} in a model iff it holds at every world of the model, and valid in a class of models iff it is valid in every member of the class.

\begin{definition}[Two Notions of Incompleteness]\label{def:incompleteness}
Let $T$ be a set of formulas.
\begin{enumerate}
\item Let $F$ be a set of formulas that contains the negation of each of its members. $T$ is \emph{negation-incomplete on $F$} iff, for some $\varphi\in F$, neither $\varphi$ nor $\neg\varphi$ belongs to $T$.
\item $T$ is \emph{semantically incomplete} relative to a class of models iff some formula valid in the class does not belong to $T$.
\end{enumerate}
We apply both terms to $\mathsf{AL}$ when $T$ is the set of its theorems.
\end{definition}

Negation incompleteness is a syntactic notion, since its definition mentions no model. On the set of all formulas it is trivial, because $\mathsf{AL}$ proves neither $p$ nor $\neg p$ if $p$ is a propositional variable. We ask about the set $\mathcal{L}_{\mathrm{ev}}$ of \emph{evaluative formulas}, the smallest set that contains $\delta(\varphi)$, $\varepsilon(\varphi)$ and $\eta(\varphi)$ for every formula $\varphi$ and is closed under $\neg$, $\vee$ and $\Box$. A formula is \emph{descriptive} iff none of $\delta$, $\varepsilon$ and $\eta$ occurs in it. Some formulas, such as $p\vee\delta(q)$, are neither. Semantic incompleteness is relative to a class of models, and a theory can be complete for a class and incomplete relative to a smaller one.

In arithmetic the two notions go together. Let $T$ be a recursively axiomatizable theory whose theorems are true in the standard model. By G\"odel's first incompleteness theorem \citep{godel1931}, some sentence is true in the standard model and is not provable in $T$; since the negation of this sentence is false there, it is not provable either. The two notions go together because arithmetic has one intended model, in which every sentence is true or false. $\mathsf{AL}$ has many intended models, which differ in their valuations. By the Completeness Theorem~\ref{thm:completeness} it is not semantically incomplete relative to the class of all of them. The next two subsections show that it is negation-incomplete on evaluative formulas, and that it is semantically incomplete relative to each intended model taken alone.

\subsection{Syntactic incompleteness: The \emph{Gap}}
\label{subsec:gap-axiological-logic}

Every intended model makes one of $\varphi$ and $\neg\varphi$ good, but the axioms do not in general determine which. $\mathsf{AL}$ therefore lacks the disjunction property for evaluative formulas: it proves \(\delta(\varphi)\vee\delta(\neg\varphi)\) and, for some $\varphi$, neither disjunct.

\subsubsection{The Gap Theorem}

\begin{theorem}[The Gap]\label{thm:gap}
There exists a formula $\varphi$ such that
\[
\mathsf{AL}\not\vdash \delta(\varphi)
\quad\text{and}\quad
\mathsf{AL}\not\vdash \delta(\neg \varphi),
\]
while nevertheless
\[
\forall M\,\forall w \;
\bigl(
M,w \models \delta(\varphi)
\text{ or }
M,w \models \delta(\neg \varphi)
\bigr),
\]
where $M$ ranges over the intended models and $w$ over the worlds of $M$.
\end{theorem}
\begin{proof}
We split the argument into two parts.

\paragraph*{(I) Derivation of the boxed disjunction}
By the Commutation Lemma~\ref{lem:completeness-facts}(1),
\[
\vdash\ \delta(\varphi)\vee\delta(\neg\varphi),
\]
and by necessitation in the normal modal base,
\[
\vdash\ \Box\bigl(\delta(\varphi)\vee\delta(\neg\varphi)\bigr).
\]
Thus the boxed disjunction is a provable consequence of \(\mathsf{AL}\). By soundness we get \[
\models\ \Box\bigl(\delta(\varphi)\vee\delta(\neg\varphi)\bigr).
\]

\paragraph*{(I') From boxed disjunction to boxed disjunct (semantic step)}
By Valuational Independence (VI), admissible models have a
world-independent valuation \(A\). The following semantic fact holds: in any
such model \(M\),
\[
M,w \models\Box\bigl(\delta(\varphi)\vee\delta(\neg\varphi)\bigr)
\quad\Longrightarrow\quad
M,w \models\Box\delta(\varphi)\text{ or }M,w \models\Box\delta(\neg\varphi).
\]
(Proof: the membership clause for \(\mathsf{good}\) in Definition~\ref{def:model}
refers only to the value assignment \(A_M\), which does not depend on the world.
So each of \(\delta(\varphi)\) and \(\delta(\neg\varphi)\) holds at every world of
\(M\) or at none, and a disjunct that holds at one world holds at every world.)
\paragraph*{(II) Existence of a contingent \(\varphi\) independent of \(\mathsf{AL}\)}
By the Underdetermination Lemma~\ref{lem:underdetermination}, there is a contingent formula \(\varphi\), for instance a propositional variable, for which the axioms leave the relative ordering of
\(A \llbracket\varphi\rrbracket_M \) and \(A \llbracket\neg\varphi\rrbracket_M \) underdetermined.

Fix such a contingent \(\varphi\). Consider an S5 frame \(W=\{w_1,w_2\}\) with
universal accessibility and let \(\varphi\) be true at \(w_1\) and false at
\(w_2\). Because the axioms do not determine the ordering between
\(A \llbracket\varphi\rrbracket_M \) and \(A \llbracket\neg\varphi\rrbracket_M \), there exist two admissible,
order-preserving \emph{global} valuations (that is, world-independent value
assignments \(A_{R_1}\) and \(A_{R_2}\)) extending the locally fixed
constraints. We write \(A_{R_i}(\varphi)\) for the value that \(A_{R_i}\) gives to
the proposition that \(\varphi\) expresses. For concreteness we present these two admissible global
valuations by small ordinal representatives.

\medskip
\noindent\textbf{Representation \(R_1\) (global valuation):}
\[
A_{R_1}(\top)=10,\quad
A_{R_1}(\varphi)=10,\quad
A_{R_1}(\neg\varphi)=3,\quad
A_{R_1}(\bot)=\bot_V.
\]

\noindent\textbf{Representation \(R_2\) (global valuation):}
\[
A_{R_2}(\top)=10,\quad
A_{R_2}(\varphi)=5,\quad
A_{R_2}(\neg\varphi)=10,\quad
A_{R_2}(\bot)=\bot_V.
\]

The valuations $A_{R_1}$ and $A_{R_2}$ are the best-realization valuations of Proposition~\ref{prop:best} on the frame $\{w_1,w_2\}$ for $v_1(w_1)=10$, $v_1(w_2)=3$ and $v_2(w_1)=5$, $v_2(w_2)=10$. The values displayed are those of $\top$, $\varphi$, $\neg\varphi$ and $\bot$; every other formula receives the value of its truth set. By Proposition~\ref{prop:best}, each $A_{R_i}$ determines an intended model $M_i$, with $\varphi$ true at $w_1$ only and with $\mathfrak{g}$ interpreted as $\varphi$, say, that satisfies the semantic constraints of Sections~\ref{sec:language} and~\ref{sec:meta-properties} and therefore validates the axioms of $\mathsf{AL}$ (Section~\ref{subsec:soundness}).

Evaluating \(\delta(\varphi)\) in these models gives
\[
M_1\models\delta(\varphi)\qquad\text{(since }A_{R_1}(\varphi)=10>3=A_{R_1}(\neg\varphi)),
\]
\[
M_2\models\delta(\neg\varphi)\qquad\text{(since }A_{R_2}(\neg\varphi)=10>5=A_{R_2}(\varphi)).
\]

By soundness of \(\mathsf{AL}\) with respect to admissible models, every
sentence provable in \(\mathsf{AL}\) is true in all intended models. Since
there exist admissible models validating \(\delta(\varphi)\) and others
validating \(\delta(\neg\varphi)\), neither \(\delta(\varphi)\) nor
\(\delta(\neg\varphi)\) is provable in \(\mathsf{AL}\).
\end{proof}

The disjunction $\delta(\varphi)\vee\delta(\neg\varphi)$ is a theorem for every
formula $\varphi$. It is not a further primitive principle:
the Commutation Lemma~\ref{lem:completeness-facts}(1) derives it from Trichotomy (A1), universal
non-neutrality (Proposition~\ref{prop:bp-unn}) and Negation (A4), and the
derivation does not use DISJ-SEM, the object-language counterpart of Distribution.
Part~(II), by contrast, shows that for the formula $\varphi$ fixed there, a
propositional variable for instance, neither $\delta(\varphi)$ nor
$\delta(\neg\varphi)$ is a theorem. Since
$\vdash\neg\delta(\varphi)\leftrightarrow\delta(\neg\varphi)$, $\mathsf{AL}$ proves
neither $\delta(\varphi)$ nor its negation: it is negation-incomplete on evaluative
formulas. Semantically, every intended model makes exactly one of the two disjuncts
true throughout its worlds, while intended models disagree about which one it is:
$\delta(\varphi)$ holds in $M_1$, and $\delta(\neg\varphi)$ in $M_2$. The theorem
does not exhibit a formula that is valid in every intended model and escapes
theoremhood: $M_2$ falsifies $\delta(\varphi)$, and $M_1$ falsifies
$\delta(\neg\varphi)$.

The gap does not depend on the disjunction $\delta(\varphi)\vee\delta(\neg\varphi)$, and so it does not depend on the exclusion of neutral propositions. We call a model \emph{weakly intended} iff it satisfies the conditions of Definition~\ref{def:intended} except, possibly, Distribution. In a weakly intended model a proposition can be neutral. There are then three verdicts instead of two, and the gap lies between the three.

\begin{proposition}[The Gap with Neutrality]\label{prop:gap-neutrality}
Let $\varphi$ be a formula.
\begin{enumerate}
\item In every weakly intended model exactly one of $\delta(\varphi)$, $\delta(\neg\varphi)$ and $\eta(\varphi)$ holds, and it holds at every world.
\item If $\varphi$ is a propositional variable, each of these three formulas is valid in some weakly intended model. Hence a system whose theorems are valid in all weakly intended models proves none of the three, and the negation of none.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\le_V$ is a total order, exactly one of $A\llbracket\varphi\rrbracket_M>_V A\llbracket\neg\varphi\rrbracket_M$, $A\llbracket\neg\varphi\rrbracket_M>_V A\llbracket\varphi\rrbracket_M$ and $A\llbracket\varphi\rrbracket_M=A\llbracket\neg\varphi\rrbracket_M$ is the case. By (DN), these are the conditions for $\delta(\varphi)$, $\delta(\neg\varphi)$ and $\eta(\varphi)$, and none of them refers to a world. (2) $\delta(\varphi)$ and $\delta(\neg\varphi)$ are valid in the intended models $M_1$ and $M_2$ of the Underdetermination Lemma~\ref{lem:underdetermination}, with $\varphi$ for $p$. For $\eta(\varphi)$, let $W=\{w_1,w_2\}$ and $\mathsf{lo}<_V\mathsf{mid}<_V\mathsf{hi}$, and let $M_3$ be the intensional model $M(W,a)$ (Definition~\ref{def:intensional}) with $a(\emptyset)=\mathsf{lo}$, $a(\{w_1\})=a(\{w_2\})=\mathsf{mid}$ and $a(W)=\mathsf{hi}$, in which $\varphi$ and $\mathfrak{g}$ express $\{w_1\}$. It satisfies (MV), and hence (DN), because $a$ is monotone under inclusion; it satisfies Non-Degeneracy, because $a(W)>_V a(\emptyset)$; and $\varphi$ is neutral in it. By~(1), the formula that is valid in one of the three models holds at no world of the other two.
\end{proof}

The axioms of $\mathsf{AL}$ other than BP, NW and DISJ-SEM are valid in all weakly intended models. The system that they form proves the disjunction of the three verdicts, by A1 and A4, and for a propositional variable it proves none of the three. $\mathsf{AL}$ itself is not sound for these models, because it proves that no proposition is neutral (Universal Non-Neutrality from BP, Proposition~\ref{prop:bp-unn}). This reduces the three verdicts to two. It neither creates the gap nor closes it: what the gap requires is a definite verdict in every model, and models that disagree about it.

\subsubsection{Descriptive premises}

The gap as such is not peculiar to value. For formulas without $\mathfrak{g}$, $\varepsilon$ and $\eta$, the operator `actually' in S5 with a designated world has the same logic as $\delta$ (Remark~\ref{rem:actually}), so `actually $p$ or actually not $p$' is provable there although neither disjunct is. What distinguishes goodness from actuality is that no description of the facts closes the gap.

\begin{theorem}[Descriptive Premises]\label{thm:descriptive-premises}
Let $\Gamma\cup\{\varphi\}$ be a set of descriptive formulas. Then $\Gamma\vdash\delta(\varphi)$ iff $\Gamma\vdash\Box\varphi$.
\end{theorem}

\begin{proof}
If $\Gamma\vdash\Box\varphi$, then $\Gamma\vdash\delta(\varphi)$ by Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}). Conversely, suppose that $\Gamma\nvdash\Box\varphi$. By the Completeness Theorem~\ref{thm:completeness}, there are a designation structure $D=(W,\iota,w^*)$ and a $w\in W$ such that, in $M_D$, every member of $\Gamma$ holds at $\hat w$ and $\Box\varphi$ does not. So $w_1\notin\lvert\varphi\rvert_D$ for some $w_1\in W$. Let $D_1=(W,\iota,w_1)$. The designated world occurs in Definition~\ref{def:designation} only in the clauses for $\delta$ and $\varepsilon$, so every descriptive formula has the same truth set in $D_1$ as in $D$. In the intended model $M_{D_1}$, therefore, every member of $\Gamma$ holds at $\hat w$, whereas $\delta(\varphi)$ fails there, because $w_1\notin\lvert\varphi\rvert_{D_1}$. Hence $\Gamma\nvdash\delta(\varphi)$ by soundness.
\end{proof}

The proof keeps the facts and moves the ideal (Figure~\ref{fig:worlds-valuations}). The theorem is a form of Hume's law. Schurz proves for a wide range of alethic--deontic logics without bridge principles that inferences from descriptive premises to deontic conclusions are irrelevant in a precise sense \citep{schurz1997}. $\mathsf{AL}$ does contain a bridge: by Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}) it derives $\delta(\varphi)$ from $\Box\varphi$. The Descriptive Premises Theorem~\ref{thm:descriptive-premises} says that, for conclusions $\delta(\varphi)$ with descriptive $\varphi$, there is no other. The proof follows a pattern that Russell has generalized to several such barriers: the premises survive a change of the model that the conclusion does not survive \citep{russell2022}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small, >=Stealth]
\foreach \j/\t in {1/p,2/p,3/\neg p,4/\neg p} {
  \node at (1.5*\j,0.95) {$w_{\j}$};
  \node at (1.5*\j,0.4) {$\t$};
}
\foreach \r/\g in {1/\delta(p),2/\delta(p),3/\delta(\neg p),4/\delta(\neg p)} {
  \fill[gray!35] (1.5*\r-0.75,-0.7*\r) rectangle (1.5*\r+0.75,-0.7*\r+0.7);
  \node at (1.5*\r,-0.7*\r+0.35) {ideal};
  \node[anchor=east] at (0.6,-0.7*\r+0.35) {$A_{\r}$};
  \node[anchor=west] at (6.9,-0.7*\r+0.35) {$\g$};
  \foreach \j in {1,...,4} \draw (1.5*\j-0.75,-0.7*\r) rectangle (1.5*\j+0.75,-0.7*\r+0.7);
}
\draw[<->] (0.75,-3.1) -- node[below, font=\footnotesize] {between worlds the facts vary and the values do not} (6.75,-3.1);
\draw[<->] (-0.25,0) -- node[left, align=right, font=\footnotesize] {between\\ valuations\\ the values vary\\ and the facts\\ do not} (-0.25,-2.8);
\end{tikzpicture}
\caption{Four valuations of the same four worlds, with the same descriptive facts. In each row the shaded cell marks the world at which the ideal of that valuation is realized. Whether $p$ holds depends only on the column, and whether $\delta(p)$ holds depends only on the row. The proof of the Descriptive Premises Theorem~\ref{thm:descriptive-premises} changes the row and leaves the columns as they are.}
\label{fig:worlds-valuations}
\end{figure}

\begin{corollary}[Descriptive Silence]\label{cor:descriptive-information}
Let $\Gamma$ be a consistent set of descriptive formulas and $\varphi$ a descriptive formula such that $\Gamma\vdash\Diamond\varphi\wedge\Diamond\neg\varphi$. Then $\Gamma\nvdash\delta(\varphi)$ and $\Gamma\nvdash\neg\delta(\varphi)$.
\end{corollary}

\begin{proof}
If $\Gamma\vdash\delta(\varphi)$, then $\Gamma\vdash\Box\varphi$ by the Descriptive Premises Theorem~\ref{thm:descriptive-premises}. If $\Gamma\vdash\neg\delta(\varphi)$, then $\Gamma\vdash\delta(\neg\varphi)$ by the Commutation Lemma~\ref{lem:completeness-facts}(1), and so $\Gamma\vdash\Box\neg\varphi$. In either case $\Gamma$ is inconsistent.
\end{proof}

\begin{corollary}[No Descriptive Definition]\label{cor:no-definition}
Let $\varphi$ and $\psi$ be descriptive formulas, and let $\Gamma$ be a set of descriptive formulas such that $\Gamma\cup\{\Diamond\varphi\wedge\Diamond\neg\varphi\}$ is consistent. Then $\Gamma\nvdash\delta(\varphi)\leftrightarrow\psi$.
\end{corollary}

\begin{proof}
Let $\Gamma'=\Gamma\cup\{\Diamond\varphi\wedge\Diamond\neg\varphi\}$. Since $\Gamma'$ is consistent, so is $\Gamma'\cup\{\psi\}$ or $\Gamma'\cup\{\neg\psi\}$. If $\Gamma\vdash\delta(\varphi)\leftrightarrow\psi$, the first of these sets proves $\delta(\varphi)$ and the second proves $\neg\delta(\varphi)$. For the consistent one this contradicts Descriptive Silence (Corollary~\ref{cor:descriptive-information}).
\end{proof}

These corollaries hold for complete descriptive information. Let $\Gamma$ be a consistent set of descriptive formulas that contains $\varphi$ or $\neg\varphi$ for every descriptive formula $\varphi$. If $\varphi$ is descriptive, so is $\Box\varphi$; hence $\Gamma$ decides which descriptive propositions are necessary, which are impossible and which are contingent. By Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}), it settles the evaluative status of the first two kinds. By Descriptive Silence (Corollary~\ref{cor:descriptive-information}), it settles the status of none of the third. The operator `actually' behaves differently. A complete description of the actual world settles every formula `actually $\varphi$' with descriptive $\varphi$, but it does not say which world is the ideal one.

Nor does Distribution play a part in this. Suppose that all members of a set $\Gamma$ of descriptive formulas hold at one world of a weakly intended model, and that a descriptive formula $\varphi$ fails at a world $w_1$ of that model. Take the designation structure that has the same worlds, assigns the same truth sets to the propositional variables and to $\mathfrak{g}$, and has $w_1$ as its designated world. Its model agrees with the first one on all descriptive formulas, and $\delta(\varphi)$ fails in it. So over the weakly intended models, too, $\delta(\varphi)$ follows from descriptive premises only if $\Box\varphi$ does, for descriptive $\varphi$; and by Necessity Implies Goodness it follows if $\Box\varphi$ does. Nor does $\eta(\varphi)$ follow from premises that hold together at some world, since no proposition is neutral in a designation model. The gap between three verdicts is no more closed by descriptive information than the gap between two.

Three qualifications are needed. First, $\varphi$ has to be descriptive in the Descriptive Premises Theorem~\ref{thm:descriptive-premises}. The formula $\delta(\delta(p)\to p)$ is a theorem, because $\delta(p)\to p$ holds at the designated world of every designation structure; but $\delta(p)\to p$ is not a theorem, since $\delta$ is not factive, and so neither is $\Box(\delta(p)\to p)$. Secondly, the theorem concerns conclusions of the form $\delta(\varphi)$. Other formulas that contain $\delta$ do follow from descriptive premises. One example is $p\vee\delta(q)$, which follows from $p$; Prior drew attention to such cases \citep{prior1960}. Another is $\delta(p)\to\delta(q)$, which follows from $\Box(p\to q)$ by MONO$_\Box$. Thirdly, the theorem concerns derivability and not truth in a single model: every intended model makes one of $\varphi$ and $\neg\varphi$ good also when $\varphi$ is contingent.

\subsection{Semantic incompleteness}\label{subsec:semantic-incompleteness}

Relative to the class of its intended models $\mathsf{AL}$ is not semantically incomplete: every formula valid in the class is a theorem (Completeness Theorem~\ref{thm:completeness}). Relative to a single intended model it is. We state this for evaluative formulas, and put
\begin{gather*}
\operatorname{Th}_{\mathrm{ev}}(M)
 =\{\varphi\in\mathcal{L}_{\mathrm{ev}}:
       \forall w\in W_M\;(M,w\models\varphi)\},\\
\operatorname{Thm}_{\mathrm{ev}}(\mathsf{AL})
 =\{\varphi\in\mathcal{L}_{\mathrm{ev}}:
       \mathsf{AL}\vdash\varphi\}.
\end{gather*}

\begin{proposition}[Strict Extension]\label{prop:strict-extension}
Let $M$ be an intended model.
\begin{enumerate}
\item Every evaluative formula holds at every world of $M$ or at none. Hence $\operatorname{Th}_{\mathrm{ev}}(M)$ contains exactly one of $\varphi$ and $\neg\varphi$ for every $\varphi\in\mathcal{L}_{\mathrm{ev}}$.
\item $\operatorname{Thm}_{\mathrm{ev}}(\mathsf{AL})\subsetneq\operatorname{Th}_{\mathrm{ev}}(M)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The membership clauses for $\mathsf{good}$, $\mathsf{evil}$ and $\mathsf{neut}$ in Definition~\ref{def:model} refer only to the value assignment $A_M$, which does not depend on the world. So each formula $\delta(\psi)$, $\varepsilon(\psi)$ and $\eta(\psi)$ holds at every world of $M$ or at none, and formulas built from them by $\neg$, $\vee$ and $\Box$ inherit this property. Since $W_M$ is non-empty, exactly one of $\varphi$ and $\neg\varphi$ holds at every world, for every $\varphi\in\mathcal{L}_{\mathrm{ev}}$.

(2) The inclusion holds by soundness. Let $\varphi$ be the formula of the Gap Theorem~\ref{thm:gap}. By~(1), one of $\delta(\varphi)$ and $\neg\delta(\varphi)$ belongs to $\operatorname{Th}_{\mathrm{ev}}(M)$. Neither is a theorem of $\mathsf{AL}$, since $\neg\delta(\varphi)$ is equivalent in $\mathsf{AL}$ to $\delta(\neg\varphi)$.
\end{proof}

The restriction to $\mathcal{L}_{\mathrm{ev}}$ is a matter of focus, not a condition of strictness: by the same argument, the formulas valid in $M$ strictly include the theorems of $\mathsf{AL}$. But on $\mathcal{L}_{\mathrm{ev}}$ the theory of $M$ decides every formula, whereas neither $\mathfrak{g}$ nor $\neg\mathfrak{g}$ is valid in $M$. The pattern as such is not peculiar to value. In every model exactly one of $\Box p$ and $\neg\Box p$ is valid, and S5 proves neither. What separates $\delta(p)$ from $\Box p$ is the Descriptive Premises Theorem~\ref{thm:descriptive-premises}: a complete description of the facts decides $\Box p$, but where $p$ is contingent it does not decide $\delta(p)$.

\subsection{The Gap Theorem as a link}\label{subsec:link}

The two notions of Definition~\ref{def:incompleteness} are connected model by model.

\begin{lemma}[Link]\label{lem:link}
Let $M$ be a model, let $T$ be a set of formulas valid in $M$, and let $F$ be a set of formulas that contains the negation of each of its members and in which every formula holds at every world of $M$ or at none. Then $T$ is negation-incomplete on $F$ iff some member of $F$ is valid in $M$ and does not belong to $T$.
\end{lemma}

\begin{proof}
Suppose that neither $\varphi$ nor $\neg\varphi$ belongs to $T$, for some $\varphi\in F$. One of them is valid in $M$, and both belong to $F$. Conversely, suppose that $\varphi\in F$ is valid in $M$ and does not belong to $T$. Then $\neg\varphi$ is not valid in $M$, so it does not belong to $T$ either.
\end{proof}

Let $T$ be the set of theorems of $\mathsf{AL}$ and let $F=\mathcal{L}_{\mathrm{ev}}$. By Strict Extension (Proposition~\ref{prop:strict-extension}(1)), the hypotheses hold for every intended model, and the Gap Theorem~\ref{thm:gap} supplies the negation incompleteness. So for every intended model there is an evaluative formula that is valid in it and that $\mathsf{AL}$ does not prove.

This link is soft, for two reasons. First, the unprovable formula changes with the model: it is $\delta(\varphi)$ in $M_1$ and $\delta(\neg\varphi)$ in $M_2$. By the Completeness Theorem~\ref{thm:completeness}, no single formula is valid in all intended models and unprovable. Secondly, the incompleteness can be removed effectively. Let every propositional variable and $\mathfrak{g}$ express $\{w_1\}$ in the model $M_1$ of the Underdetermination Lemma~\ref{lem:underdetermination}. This model has two worlds, and the truth set of a formula in it can be computed; so the set of formulas valid in it is decidable. The set contains the theorems of $\mathsf{AL}$, is closed under modus ponens and necessitation, and contains exactly one of $\psi$ and $\neg\psi$ for every evaluative formula $\psi$. In arithmetic the link is hard. There is one intended model, and no recursively axiomatizable theory whose theorems are true in it decides every sentence. The incompleteness of $\mathsf{AL}$ on evaluative formulas is therefore not G\"odelian. Figure~\ref{fig:four-notions} summarizes how the notions are related; its lower right box anticipates Section~\ref{subsec:necessary-values}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[box/.style={draw, rounded corners, align=center, text width=4.5cm, minimum height=1.5cm, font=\small}, >=Stealth]
\node[box] (syn) at (0,0) {\textbf{Negation incompleteness}\\ $\mathsf{AL}$ proves neither $\delta(\varphi)$\\ nor $\neg\delta(\varphi)$};
\node[box] (per) at (7.6,0) {\textbf{Relative to each model}\\ $\operatorname{Thm}_{\mathrm{ev}}(\mathsf{AL})\subsetneq\operatorname{Th}_{\mathrm{ev}}(M)$\\ for every intended $M$};
\node[box] (cls) at (0,-3) {\textbf{Relative to the class}\\ no incompleteness: what is valid in all intended models is provable};
\node[box] (tru) at (7.6,-3) {\textbf{Relative to $M_{\mathrm{true}}$}\\ some necessary evaluative\\ truths are unprovable};
\draw[<->] (syn) -- node[above, font=\footnotesize]{Lemma~\ref{lem:link},} node[below, font=\footnotesize]{model by model} (per);
\draw[->] (per) -- node[right, font=\footnotesize, align=left]{if there is one\\ genuine order\\ of values} (tru);
\draw[dashed] (syn) -- node[right, font=\footnotesize, align=left]{compatible: the unprovable\\ formula changes with the model} (cls);
\end{tikzpicture}
\caption{Notions of incompleteness for $\mathsf{AL}$ and how they are related. The upper boxes and the lower left box are established (the Completeness Theorem~\ref{thm:completeness}, the Gap Theorem~\ref{thm:gap}, and Strict Extension, Proposition~\ref{prop:strict-extension}). The lower right box is conditional on the necessary-values conjecture (Definition~\ref{def:necessary-values}, Proposition~\ref{prop:unprovable-truths}).}
\label{fig:four-notions}
\end{figure}

\subsection{Necessary values and the choice of a valuation}\label{subsec:necessary-values}

In every intended model exactly one of $\delta(\varphi)$ and $\delta(\neg\varphi)$ is true, and in general the axioms leave open which. A realist about value may hold that there is nevertheless a fact of the matter, because one valuation is the genuine one. Some goods do not depend on this claim: they are good whichever valuation is genuine, and Section~\ref{subsubsec:necessitarian-goods} constructs them from possible goods. For the others we ask whether the claim, which is contentious, follows from less contentious ones, in the way in which Section~\ref{subsubsec:world-independence} obtained a global valuation from world-relative ones. The route starts from the claim that every proposition has a value. It applies this claim to propositions about the choice of a valuation, and asks which choice is the good one. The answer is that exactly one choice is good relative to each valuation of the choices, but that no choice is thereby singled out absolutely. Nor does a choice create goodness: whatever it makes good rests on conditionals that are good whichever choice is made (Section~\ref{subsubsec:choice-making}).

\subsubsection{The necessary-values conjecture}

\begin{definition}[Necessary Values]\label{def:necessary-values}
The \emph{necessary-values conjecture} (NV) is the conjunction of three claims.
\begin{enumerate}
\item[(NV1)] There is exactly one genuine order of values on propositions, and it does not vary between worlds.
\item[(NV2)] The \emph{true model} $M_{\mathrm{true}}$, whose value assignment is given by this order, has as its worlds all the possible worlds and as its value scale all the values, and its value assignment is total.
\item[(NV3)] $M_{\mathrm{true}}$, with the intended interpretation of the propositional variables and of $\mathfrak{g}$, is an intended model.
\end{enumerate}
\end{definition}

If the possible worlds, the propositions or the values are too many to form a set, $M_{\mathrm{true}}$ is not a model in the sense of Definition~\ref{def:model}, and NV has to be stated in one of the other foundations mentioned in Section~\ref{sec:language}.

NV is a form of necessitarian axiological realism. It is stronger than Platonism in the modest sense of Section~\ref{subsubsec:necessitarian-goods}, on which axiology has a rigid level but not necessarily one genuine valuation. Value attaches to propositions, which are associated with their truth sets without being identical to them; by (MV), formulas with the same truth set express propositions of the same value. The conjecture gives goodness the reading of Section~\ref{sec:meta-properties}: the genuine goods are the truths of one ideal, and goodness is perfection. This reading is conditional on (NV3), that is, on the claim that the genuine order of values has the structure of an intended model. The models $M_1$ and $M_2$ of the Gap Theorem~\ref{thm:gap} satisfy the constraints of Sections~\ref{sec:language} and~\ref{sec:meta-properties}, but on NV their valuations are not further metaphysically possible orders of value. If values varied between worlds, evaluative truths could vary as well, contrary to VI and to IP, the object-language counterpart of Semantic Independence (Proposition~\ref{prop:semantic-independence}). NV constrains the interpretation of $\mathsf{AL}$. It is not a theorem of $\mathsf{AL}$, and it is not a condition on intended models.

\begin{proposition}[Unprovable Evaluative Truths]\label{prop:unprovable-truths}
Suppose that NV holds, and let $\varphi$ be a descriptive formula that is contingent in $M_{\mathrm{true}}$. Then exactly one of $\delta(\varphi)$ and $\delta(\neg\varphi)$ holds at every world of $M_{\mathrm{true}}$. The one that holds is not a theorem of $\mathsf{AL}$, and it is not derivable from the set of all descriptive formulas that hold at a given world of $M_{\mathrm{true}}$.
\end{proposition}

\begin{proof}
By (NV3), $M_{\mathrm{true}}$ is an intended model. The first claim follows by the Commutation Lemma~\ref{lem:completeness-facts}(1), soundness and Strict Extension (Proposition~\ref{prop:strict-extension}(1)). Let $\Gamma$ be the set of descriptive formulas that hold at a world of $M_{\mathrm{true}}$. It is consistent, by soundness, and it contains $\Diamond\varphi\wedge\Diamond\neg\varphi$. By Descriptive Silence (Corollary~\ref{cor:descriptive-information}), neither $\delta(\varphi)$ nor $\delta(\neg\varphi)$ is derivable from $\Gamma$; so neither is a theorem.
\end{proof}

On NV, therefore, some necessary evaluative truths are unprovable. This does not contradict completeness, because these truths are not valid in every intended model. NV is not needed for the strict extension of Proposition~\ref{prop:strict-extension}, which holds for every intended model. Its role is to select the model whose evaluative truths are the genuine ones.

\subsubsection{Necessitarian goods}\label{subsubsec:necessitarian-goods}

Some propositions are good whichever valuation is the genuine one. They can be constructed from possible goods in the way in which possible-worlds semantics constructs necessity from possibilities (Section~\ref{subsubsec:world-independence}). A proposition is necessary iff it holds at every possible world, whichever of them is actual. Now valuations take the place of worlds, and the genuine valuation takes the place of the actual world. We take a possible good from each valuation, form the intersection of the logical consequences of these goods, and apply $\delta$ to the formulas that express its members. For this we need not settle which valuation the word `good' picks out, nor whether it picks out exactly one. Much of the philosophical semantics of `good' can thus be left aside.

Let $(A_i)_{i\in J}$ be a \emph{range} of valuations, that is, a non-empty family of value assignments for the same propositions with the same worlds; only the operations $\mathsf{good}$, $\mathsf{evil}$ and $\mathsf{neut}$ may then depend on $i$. We assume of each $A_i$ that it satisfies (MV) for all propositions, expressible or not, and we assume nothing else. A proposition $q$ \emph{follows from} a proposition $p$ iff $q$ belongs to every world to which $p$ belongs. We write $p^{\Rightarrow}$ for the set of propositions that follow from $p$, as we wrote $\varphi^{\Rightarrow}$ for formulas in Section~\ref{subsubsec:bpp}.

\begin{definition}[Possible and Necessitarian Goods]\label{def:necessitarian-goods}
A proposition $p$ is \emph{good on} $A_i$ iff $A_i(p)>_V A_i(\mathsf{neg}(p))$. In the range $(A_i)_{i\in J}$, $p$ is a \emph{possible good} iff it is good on some $A_i$, and a \emph{necessitarian good} iff it is good on every $A_i$.
\end{definition}

What varies here is the valuation, and not the world. So $\Diamond\delta(\varphi)$ does not say that $\varphi$ expresses a possible good: within one model the valuation is the same at every world, and $\Diamond\delta(\varphi)$, $\delta(\varphi)$ and $\Box\delta(\varphi)$ are equivalent in $\mathsf{AL}$, by IP and S5. NV is accordingly necessitarian in another sense. It says that the genuine values do not vary between worlds, whereas a necessitarian good is one whose goodness does not vary between the valuations of a range.

\begin{theorem}[Necessitarian Goods]\label{thm:necessitarian-goods}
For each $i\in J$ let $p_i$ be a proposition that is good on $A_i$.
\begin{enumerate}
\item Every member of $\bigcap_{i\in J}p_i^{\Rightarrow}$ is a necessitarian good.
\item If each $p_i$ belongs to exactly one world, then the necessitarian goods are exactly the members of $\bigcap_{i\in J}p_i^{\Rightarrow}$.
\item If, in addition, every world contains some $p_i$, then the necessitarian goods are exactly the propositions that belong to every world, and the possible goods are exactly those that belong to some world.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $q$ follow from $p_i$. Then $\mathsf{neg}(p_i)$ follows from $\mathsf{neg}(q)$, and (MV) gives $A_i(\mathsf{neg}(q))\le_V A_i(\mathsf{neg}(p_i))<_V A_i(p_i)\le_V A_i(q)$. So $q$ is good on $A_i$. A member of the intersection follows from each $p_i$, and is therefore good on every $A_i$.

(2) Let $q$ be a necessitarian good, and suppose that $q$ does not follow from $p_i$. Then $\mathsf{neg}(q)$ belongs to the one world to which $p_i$ belongs. So $\mathsf{neg}(q)$ follows from $p_i$ and is good on $A_i$, as in the proof of~(1). Since $q$ and $\mathsf{neg}(\mathsf{neg}(q))$ belong to the same worlds, $A_i$ gives them the same value, by (MV). Hence $A_i(\mathsf{neg}(q))>_V A_i(q)$, and $q$ is not good on $A_i$, contrary to the assumption.

(3) A proposition that follows from each $p_i$ now belongs to every world, and a proposition that belongs to every world follows from each $p_i$; so the first claim follows from~(2). If $q$ belongs to some world, it follows from a $p_i$ that belongs to this world alone, and it is good on $A_i$, as in the proof of~(1). If $q$ belongs to no world, then $\mathsf{neg}(q)$ follows from $q$, so $A_i(q)\le_V A_i(\mathsf{neg}(q))$ for every $i\in J$, and $q$ is not a possible good.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}
\node at (2.6,3.75) {worlds};
\draw[rounded corners] (0,0) rectangle (5.2,3.4);
\filldraw[fill=gray!20] (2.55,1.65) ellipse (2.2 and 1.35);
\node at (2.55,0.72) {$q$};
\foreach \x/\y/\i in {1.2/1.75/1, 2.55/2.2/2, 3.9/1.75/3} {
  \filldraw[fill=white] (\x,\y) circle (0.5);
  \fill (\x,\y+0.22) circle (1.3pt);
  \node at (\x,\y-0.13) {$p_{\i}$};
}
\end{scope}
\begin{scope}[xshift=8.9cm, yshift=1.55cm]
\node at (0,2.2) {propositions};
\begin{scope}
\clip (90:0.62) circle (1.2);
\clip (210:0.62) circle (1.2);
\fill[gray!20] (330:0.62) circle (1.2);
\end{scope}
\fill[gray!55] (0,-0.12) circle (0.24);
\foreach \a in {90,210,330} \draw (\a:0.62) circle (1.2);
\node at (0,0.32) {$q$};
\node at (90:1.38) {$p_2^{\Rightarrow}$};
\node at (210:1.38) {$p_1^{\Rightarrow}$};
\node at (330:1.38) {$p_3^{\Rightarrow}$};
\end{scope}
\end{tikzpicture}
\caption{The construction for a range of three valuations. Left: propositions as regions of worlds. Each $p_i$ is good on $A_i$, and the dot in it marks the ideal of $A_i$; $q$ belongs to every world to which one of the $p_i$ belongs. Right: the sets of propositions that follow from the $p_i$. The members of their intersection (shaded), such as $q$, are good on all three valuations. The necessary propositions (dark) belong to the intersection whatever the range is.}
\label{fig:necessitarian-goods}
\end{figure}

Part~(1) is the construction (Figure~\ref{fig:necessitarian-goods}). If a formula $\varphi$ expresses a member of the intersection, then $\delta(\varphi)$ holds whichever $A_i$ is taken as the value assignment. We have not used Distribution, nor the claim that there is a genuine valuation. If there is one and it belongs to the range, then the necessitarian goods are good on it, although we may be unable to say which valuation it is. In the object language the construction takes the form
\[
\vdash\bigl(\Box(\varphi_1\to\psi)\wedge\dots\wedge\Box(\varphi_n\to\psi)\bigr)\to\bigl((\delta(\varphi_1)\vee\dots\vee\delta(\varphi_n))\to\delta(\psi)\bigr),
\]
which follows from MONO$_\Box$. Whoever accepts that one of $\varphi_1,\dots,\varphi_n$ is good can apply $\delta$ to any formula that each of them strictly implies, without knowing which one is good.

The simplest case is a proposition and its negation, the possible goods of the Gap Theorem~\ref{thm:gap}. Only necessary propositions follow from both, and the construction shows that these are good. This yields a short proof of Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}). By NW, A1 and A4, one of $\mathfrak{g}$ and $\neg\mathfrak{g}$ is good. If $\Box\varphi$, then each of the two strictly implies $\varphi$, and so $\varphi$ is good by MONO$_\Box$. The proof uses neither A2 nor BP, and we need not know which of $\mathfrak{g}$ and $\neg\mathfrak{g}$ is good.

One good from each valuation is enough. If we used all possible goods at once, only the necessary propositions would remain, since these are possible goods themselves and nothing else follows from them. How many necessitarian goods there are depends on the range. If the range has one member, all goods of that valuation are necessitarian goods. For this case part~(1) entails that every necessary proposition is good if anything is. This is the step from Non-Degeneracy and (MV) to Necessity Implies Goodness (Theorem~\ref{thm:necessity-goodness}), whose first part replaces (MV) by weaker principles, Common Conditions and No Necessary Evil. At the other extreme is the range of part~(3), in which every world is the ideal of some valuation. The possible goods are then the possible propositions, and the necessitarian goods are the necessary ones. This agrees with the Descriptive Premises Theorem~\ref{thm:descriptive-premises}. A contingent proposition is a necessitarian good only if the range is restricted, and for this an evaluative premise is needed. But the premise can be much weaker than NV. Suppose only that at least one of three propositions is good: that someone knows something, that someone enjoys something, that some people are friends. Each of them implies that someone exists. So it is good that someone exists, whichever of the three is good.

The necessitarian goods of a range are the goods of a further valuation. Let $\mathsf{lo}<_V\mathsf{mid}<_V\mathsf{hi}$, and let $B(p)$ be $\mathsf{hi}$ if $p$ is a necessitarian good, $\mathsf{lo}$ if $\mathsf{neg}(p)$ is one, and $\mathsf{mid}$ otherwise. Then $B$ satisfies (MV), and the propositions that are good on $B$ are exactly the necessitarian goods. A proposition that is good on some valuations of the range and not on others is neutral on $B$. From the valuations of $M_1$ and $M_2$ we obtain in this way the valuation of $M_3$ in the gap with neutrality (Proposition~\ref{prop:gap-neutrality}). What is given up is Distribution. If $p$ is good on one valuation of the range and $\mathsf{neg}(p)$ on another, then neither is a necessitarian good, but their disjunction is one, provided that every valuation of the range makes something good. Supervaluationism treats vague sentences in the same way. It counts a sentence as true iff it is true on every admissible way of making its expressions precise, so that a disjunction can be true without a true disjunct \citep{fine1975,listegredietrich2026}. If the ideal of each valuation is realized at a world, the necessitarian goods are the propositions that belong to all of these worlds. In standard deontic logic, likewise, a proposition is obligatory iff it holds at all acceptable worlds \citep[\S2.3]{sep-logic-deontic}.

The construction gives Platonism about value a modest sense. In this sense Platonism does not claim that every evaluative matter is rigid: world-relative values may vary from world to world, domain-relative values from domain to domain, and global valuations within a range. It claims that axiology has a \emph{rigid level}: some propositions are good, and their goodness varies neither between worlds nor between the valuations of the range. Our constructions lead to this level in two steps. A global valuation that is constructed from world-relative or domain-relative ones is the same at every world (Sections~\ref{subsubsec:world-independence} and~\ref{sec:domain}), and the necessitarian goods that are constructed from the global valuations of a range are good on each of them. By the Necessitarian Goods Theorem~\ref{thm:necessitarian-goods}(1), there are such goods if every valuation of the range makes something good. The necessary propositions are among them, and contingent ones only if the range is restricted, as it is where a choice determines what is good (Section~\ref{subsubsec:choice-making}). NV claims more, namely that one valuation is genuine, so that the range can be reduced to one member. The rest of Section~\ref{subsec:necessary-values} asks how far this claim can be supported by less contentious ones.

\subsubsection{Every proposition has a value}\label{subsubsec:value-gaps}

In a model every proposition has a value, because $A_M$ is defined on all of $P_M$. We ask what would follow if some proposition had none. A \emph{partial} value assignment is defined on some, but not necessarily all, propositions of a model, and a proposition without a value has a \emph{value gap}. We let a comparison of values hold only if both values exist, and we read (DN) as follows: $\mathsf{neg}(\mathsf{neg}(p))$ has a value iff $p$ has one, and then the two values are the same.

\begin{proposition}[Value Gaps]\label{prop:value-gaps}
Let a partial value assignment satisfy (DN), and let $p$ have a value gap. Then:
\begin{enumerate}
\item neither $p$ nor $\mathsf{neg}(p)$ is good, evil or neutral;
\item no good proposition is more valuable than $p$;
\item (MV) fails for propositions: some $q$ belongs only to worlds to which $p$ belongs, although its value is not at most that of $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Each status of $p$ requires a comparison between the values of $p$ and $\mathsf{neg}(p)$, and each status of $\mathsf{neg}(p)$ a comparison between the values of $\mathsf{neg}(p)$ and $\mathsf{neg}(\mathsf{neg}(p))$. The first comparison fails because $p$ has no value, and the second because, by (DN), $\mathsf{neg}(\mathsf{neg}(p))$ has none. (2) The comparison requires a value of $p$. (3) Let $q$ be the contradiction $\mathsf{neg}(\mathsf{or}(p,\mathsf{neg}(p)))$. It belongs to no world, hence only to worlds to which $p$ belongs, and its value is not at most that of $p$, since $p$ has none.
\end{proof}

A value gap is therefore more than neutrality. A neutral proposition has a status, because it has the same value as its negation; a proposition with a value gap has no status, and neither has its negation (Figure~\ref{fig:value-gap}). Part~(2) says what is lost. If some proposition is good, good dominance (Proposition~\ref{prop:peak-intended}(1)) fails, and goodness loses its desirable character: a proposition with a value gap lacks goodness, and yet no good proposition is better than it, although goodness is supposed to be preferable to the lack of goodness (Section~\ref{subsubsec:good-dominance}). Part~(3) gives an independent reason. A contradiction strictly implies every proposition, and (MV), read without restriction, therefore requires that every proposition have a value.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, font=\footnotesize, val/.style={circle, fill, inner sep=1.2pt}]
\foreach \x/\name in {0/{$p$ is good}, 2.7/{$p$ is evil}, 5.4/{$p$ is neutral}, 8.1/{$p$ has a value gap}} {
  \draw[->] (\x,0) -- (\x,2.1);
  \node[anchor=base west] at (\x-0.4,2.4) {\name};
}
\node[val, label={[label distance=1pt]right:$p$}] at (0,1.55) {};
\node[val, label={[label distance=1pt]right:$\mathsf{neg}(p)$}] at (0,0.55) {};
\node[val, label={[label distance=1pt]right:$\mathsf{neg}(p)$}] at (2.7,1.55) {};
\node[val, label={[label distance=1pt]right:$p$}] at (2.7,0.55) {};
\node[val, label={[label distance=1pt]right:{$p$, $\mathsf{neg}(p)$}}] at (5.4,1.05) {};
\node[val, label={[label distance=1pt]right:$\mathsf{neg}(p)$}] at (8.1,1.05) {};
\node[anchor=west] at (8.1,0.35) {$p$: no value};
\end{tikzpicture}
\caption{The upward arrows are the scale of values. A status is a comparison between the values of a proposition and of its negation, and sameness of value is one such status. A proposition $p$ with a value gap has no place on the scale; so there is nothing to compare, and neither $p$ nor $\mathsf{neg}(p)$ has a status, whether or not $\mathsf{neg}(p)$ has a value.}
\label{fig:value-gap}
\end{figure}

A weaker principle compares only alternatives that share a good part: if $\varphi$ and $\psi$ are good and $\chi$ is not, then $\varphi\wedge\psi$ is more valuable than $\varphi\wedge\chi$. In an intended model it follows from good dominance, because $\varphi\wedge\psi$ is good and $\varphi\wedge\chi$ is not (Ideal World Theorem~\ref{thm:ideal}(2) and~(3)). It excludes a value gap of $\chi$ only on the further assumption that $\varphi\wedge\chi$ then has a value gap as well.

Value gaps can be admitted in two ways. One is to let comparisons hold vacuously where a value is missing. Then $p$ is good, evil and neutral at once, contrary to Trichotomy. The other is to restrict Trichotomy, good dominance and (MV) to propositions that have values. This is consistent, but it gives up the claims that goods are better than everything that is not good and that every proposition is at least as valuable as a contradiction. The argument for total value assignments is as strong as these two claims. It concerns one value assignment at a time, and it does not show that there is only one.

\subsubsection{Choices described in the object language}\label{subsubsec:object-choices}

If every proposition has a value, then so has a \emph{choice proposition}, which says of one valuation that it is the one chosen, and the values of choice propositions can be compared. We first ask whether formulas of $\mathsf{AL}$ can serve as choice propositions. Two kinds of formula suggest themselves. The first are evaluative formulas: a conjunction of formulas of the forms $\delta(\varphi)$ and $\delta(\neg\varphi)$ states verdicts of a valuation.

\begin{lemma}\label{lem:noncontingent}
$\vdash(\Box\varphi\vee\Box\neg\varphi)\to(\delta(\varphi)\leftrightarrow\varphi)$. Hence $\vdash\delta(\psi)\leftrightarrow\psi$ for every evaluative formula $\psi$.
\end{lemma}

\begin{proof}
We argue in $\mathsf{AL}$. If $\Box\varphi$, then $\varphi$, and $\delta(\varphi)$ by Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}). If $\Box\neg\varphi$, then $\neg\varphi$, and $\delta(\neg\varphi)$ by the same theorem, so $\neg\delta(\varphi)$ by the Commutation Lemma~\ref{lem:completeness-facts}(1). For the second claim, if $\psi$ is an evaluative formula, then $\Box\psi\vee\Box\neg\psi$ is valid in every intended model by Strict Extension (Proposition~\ref{prop:strict-extension}(1)), and hence a theorem by the Completeness Theorem~\ref{thm:completeness}.
\end{proof}

In every intended model, therefore, a statement of verdicts is good iff it is true there. Every model endorses its own valuation, and this decides nothing between valuations.

The second are descriptive formulas. Suppose that $c_1,\dots,c_n$ are descriptive and say which valuation has been adopted, as a matter of convention for instance, and that $\Gamma$ is a set of descriptive formulas with $\Gamma\vdash\Box(c_1\vee\dots\vee c_n)$ and $\Gamma\vdash\Box\neg(c_i\wedge c_j)$ for $i\neq j$. Then $\Gamma$ proves that exactly one of these formulas is good. The disjunction is good by Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}), so one of the $c_i$ is good by DISJ-SEM; and no two of them are good, by the same theorem and the Commutation Lemma~\ref{lem:completeness-facts}(1) and~(2). But by the Descriptive Premises Theorem~\ref{thm:descriptive-premises}, $\Gamma$ proves $\delta(c_i)$ only if it proves $\Box c_i$. Unless the premises already make one convention necessary, the gap returns.

At the level of the object language, then, a choice described in one of these two ways is either endorsed trivially or left open. Choice propositions have to be metatheoretical: they are about valuations, and the valuations that they are about do not evaluate them.

\subsubsection{Choice propositions}\label{subsubsec:choice}

Let $(A_i)_{i\in J}$ be a family of \emph{candidates}: at least two different value assignments for the same propositions, each of which determines an intended model with the same worlds. (These models may differ in the operations $\mathsf{good}$ and $\mathsf{evil}$, as two designation models $M_D$ (Lemma~\ref{lem:designation}) with the same $W$ and different designated worlds do.) As before, their values may be represented by ordinals if the scale is well-ordered. The results below do not depend on which valuations the candidates are.

\begin{definition}[Choice Model]\label{def:choice-model}
A \emph{choice model} for $(A_i)_{i\in J}$ is a model $M'$ (Definition~\ref{def:model}) whose worlds are $w_i$, one for each $i\in J$, and which contains for each $i\in J$ a \emph{choice proposition} $c_i$ that belongs to $w_i$ and to no other world. We require that $M'$ satisfy (DN), Non-Degeneracy, Distribution and (MV) for all its propositions, expressible or not.
\end{definition}

The world $w_i$ represents the case in which $A_i$ is the chosen valuation, and $c_i$ is the proposition that this is the case. The value assignment of $M'$ evaluates the choices; it is not one of the candidates. The Ideal World Theorem~\ref{thm:ideal} and Good Dominance (Proposition~\ref{prop:peak-intended}(1)) hold for the propositions of a choice model, because their proofs use only the conditions required here and Necessity Implies Goodness, which follows from them as in the proof of Theorem~\ref{thm:necessity-goodness}. We also consider an infinitary form of Distribution.

\begin{definition}[Infinitary Distribution]\label{def:infinitary-distribution}
A choice model $M'$ satisfies \emph{Infinitary Distribution} iff the following holds for every proposition $p$ and every set $Q$ of propositions of $M'$: if $p$ belongs to exactly those worlds to which some member of $Q$ belongs, then $p$ is good iff some member of $Q$ is good. That is, if $p\in w_i\iff Q\cap w_i\neq\emptyset$ for every $i\in J$, then
\[
A_{M'}(p)>_V A_{M'}(\mathsf{neg}(p))\iff A_{M'}(q)>_V A_{M'}(\mathsf{neg}(q))\text{ for some }q\in Q .
\]
\end{definition}

If $J$ is finite, Infinitary Distribution follows from the other conditions by Theorem~\ref{thm:ideal}(5). By \emph{the constraints} on a choice model we mean the conditions of Definition~\ref{def:choice-model} together with Infinitary Distribution.

\begin{proposition}[One Good Choice]\label{prop:one-good-choice}
At most one choice proposition is good in a choice model. If the model satisfies Infinitary Distribution, exactly one is good, and it is more valuable than every other choice proposition.
\end{proposition}

\begin{proof}
If $i\neq j$, no world contains both $c_i$ and $c_j$; so they are not both good, by the Ideal World Theorem~\ref{thm:ideal}(3). For the second claim, the proposition $\mathsf{or}(c_i,\mathsf{neg}(c_i))$ belongs to every world, so it is good by Necessity Implies Goodness. Every world contains a choice proposition. Hence, by Infinitary Distribution with $Q=\{c_i : i\in J\}$, some choice proposition is good. No other is good, and so, by good dominance, it is more valuable than every other.
\end{proof}

Without Infinitary Distribution there may be no good choice: the infinite model of Remark~\ref{rem:ideal}, read as a choice model with $J=\mathbb{N}$, makes good only the propositions associated with cofinite sets, and so no choice proposition.

\begin{proposition}[The Gap for Choices]\label{prop:choice-gap}
For every $i\in J$, some choice model for $(A_i)_{i\in J}$ satisfies Infinitary Distribution and makes $c_i$ good.
\end{proposition}

\begin{proof}
Take the designation model $M_D$ of Lemma~\ref{lem:designation} for a designation structure $D=(J,\iota,i)$, whose worlds are the members of $J$ and whose designated world is $i$, and let $c_j$ be the proposition $p_{\{j\}}$. A proposition $p_{J_1}$ has the value $\mathsf{hi}$ if $i\in J_1$, and $\mathsf{lo}$ otherwise. The proof of Lemma~\ref{lem:designation}(3) uses only the sets associated with the propositions, so it establishes (DN), Non-Degeneracy, Distribution and (MV) for all propositions $p_{J_1}$. Infinitary Distribution holds because $i$ belongs to a union of subsets of $J$ iff it belongs to one of them. Finally, $c_i$ is good, since $i\in\{i\}$.
\end{proof}

The constraints thus entail that exactly one choice is good, and they entail of no particular choice that it is the good one. The claim that every proposition has a value, together with the constraints, yields: \emph{for every valuation of the choices there is exactly one good choice}. A genuine valuation would be singled out only if the quantifiers could be exchanged: \emph{there is a choice that is good on every valuation of the choices}. The Gap for Choices (Proposition~\ref{prop:choice-gap}) refutes this (Figure~\ref{fig:levels}, left). In the terms of Section~\ref{subsubsec:necessitarian-goods}, no choice proposition is a necessitarian good in the range of all valuations of the choices that satisfy the constraints.

To select among the valuations of the choices, we would need propositions about the choice between them, and hence a model of the next level (Figure~\ref{fig:levels}, right). One Good Choice (Proposition~\ref{prop:one-good-choice}) and the Gap for Choices (Proposition~\ref{prop:choice-gap}) hold there as well. So every level of discourse needs a valuation of its own, and at no level do the constraints say which choice is good. The regress ends only at a level at which exactly one valuation is admissible, and to assume that there is such a level is to assume the counterpart of NV for it. One such level is enough, provided that the good choice is always the choice of the genuine valuation. Downwards, the one valuation of that level makes exactly one choice good; so it singles out a valuation of the level below, and so on down to the valuation of the propositions with which we began. Upwards, the good choice on the next level is the choice of that one valuation, and this settles which propositions about the choice are good, namely those that belong to the world of the good choice. This assumption is stronger than Platonism in the modest sense of Section~\ref{subsubsec:necessitarian-goods}, because it makes one choice the good one at every level. But it has to be made for one level only.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small, >=Stealth]
\begin{scope}[scale=0.8]
\foreach \j in {1,...,4} \node at (\j,0.4) {$c_{\j}$};
\foreach \r/\c in {1/1,2/3,3/2,4/4} {
  \node[anchor=east] at (0.45,-\r+0.5) {$A'_{\r}$};
  \fill[gray!35] (\c-0.5,-\r) rectangle (\c+0.5,-\r+1);
  \node[font=\footnotesize] at (\c,-\r+0.5) {good};
  \foreach \j in {1,...,4} \draw (\j-0.5,-\r) rectangle (\j+0.5,-\r+1);
}
\node[align=center, font=\footnotesize, anchor=north] at (2.5,-4.2) {every row has one good choice;\\ no column is good in every row};
\end{scope}
\begin{scope}[xshift=4.9cm, lev/.style={draw, rounded corners, align=center, text width=5.9cm, inner sep=4pt, font=\footnotesize}]
\node[lev] (l0) at (3.1,-3.35) {worlds and propositions\\ candidates: the valuations $A_i$};
\node[lev] (l1) at (3.1,-1.75) {choice propositions $c_i$ about the $A_i$\\ candidates: the valuations $A'_j$ of the $c_i$};
\node[lev] (l2) at (3.1,-0.15) {choice propositions about the $A'_j$\\ candidates: the valuations of these};
\node (dots) at (3.1,0.75) {$\vdots$};
\draw[->] (l1) -- node[right, font=\footnotesize]{evaluates the choice} (l0);
\draw[->] (l2) -- node[right, font=\footnotesize]{evaluates the choice} (l1);
\end{scope}
\end{tikzpicture}
\caption{Left: the rows are valuations of the choices, the columns are choice propositions. One Good Choice (Proposition~\ref{prop:one-good-choice}) concerns the rows, and the Gap for Choices (Proposition~\ref{prop:choice-gap}) says that every column is good in some row. Right: each level supplies propositions about the choice that the level below leaves open.}
\label{fig:levels}
\end{figure}

\subsubsection{Could the choice be contingent?}\label{subsubsec:contingent-choice}

Suppose that evaluative truth depends on a choice: nothing is good unless a valuation is chosen. If the choice were contingent, one would expect that it is also contingent what is good. The consequence is stronger.

\begin{theorem}[Dependence on a Choice]\label{thm:dependence}
For all formulas $\varphi$ and $c$:
\begin{enumerate}
\item $\vdash\bigl(\Box(\delta(\varphi)\to c)\wedge\neg\Box c\bigr)\to\neg\delta(\varphi)$;
\item $\vdash\Box(\delta(\top)\to c)\to\Box c$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) IP gives $\delta(\varphi)\to\Box\delta(\varphi)$, and $\Box\delta(\varphi)$ and $\Box(\delta(\varphi)\to c)$ give $\Box c$ by axiom K. (2) By Necessity Implies Goodness in $\mathsf{AL}$ (Theorem~\ref{thm:necessity-goodness-full}), $\vdash\delta(\top)$, and so $\vdash\Box\delta(\top)$; axiom K gives the claim.
\end{proof}

Let $c$ say that a valuation, or one particular valuation, has been chosen, and suppose that $\Box(\delta(\varphi)\to c)$ holds for every $\varphi$. If $c$ is not necessary, then by~(1) nothing is good: a contingent choice does not make goodness contingent; it leaves no goods at all. The proof of~(1) uses only IP and the modal logic, not Necessity Implies Goodness; so~(1) holds in every model, and it holds one level up as well, for the propositions of a choice model. Part~(2) adds that $\mathsf{AL}$ excludes this case, because it has evaluative theorems.

If something is good, therefore, its goodness depends on nothing contingent. This excludes contingentism about goodness, the view that everything good depends in this way on something contingent. It is also the first of the two steps to a rigid level (Section~\ref{subsubsec:necessitarian-goods}): the goodness that $\delta$ expresses does not vary between worlds, although world-relative and domain-relative values may well depend on contingent matters.

The derivation has a deeper reason. Where no valuation is chosen, every proposition has a value gap, and no principle about values applies there, not even Necessity Implies Goodness. The evaluative theorems of $\mathsf{AL}$ are conditions common to all choices of a valuation; they presuppose that one is made. Moreover, a value assignment that does not vary between worlds is available at all worlds or at none. If it were contingent whether a valuation is chosen, there would be worlds without one; so there would be none at any world, and the value of every proposition would be undefined.

The same reasoning applies to choices that endorse themselves. Suppose that at each world $w_i$ of a choice model, where $A_i$ is the chosen valuation, $c_i$ were the good choice. Then it would be contingent which choice is good. But the value assignment of a choice model does not vary between its worlds either, so that a choice proposition is good at all of them or at none. Contingent self-endorsement violates VI at the level of the choice.

Symmetric self-endorsement, on which the candidates tie for the best choice, is excluded as well. By One Good Choice (Proposition~\ref{prop:one-good-choice}), the constraints make the good choice more valuable than every other. A structure in which two candidates tie for the best therefore violates one of the constraints. If there are finitely many candidates and (DN), Non-Degeneracy and (MV) hold, then Distribution fails, and with it absence of conflict or completion (Proposition~\ref{prop:two-conditions}(1)). Section~\ref{subsubsec:every-level} returns to the claim that several choices are equally good. Figure~\ref{fig:choice-options} summarizes the options.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, font=\footnotesize, box/.style={draw, rounded corners, align=center, text width=3.35cm, inner sep=3.5pt, minimum height=1cm}]
\node[box, text width=5cm, minimum height=0.6cm] (root) at (0,0) {Which choice is the best one?};
\node[box] (rel) at (-4.05,-1.55) {at each world $w_i$, the choice made there};
\node[box] (sym) at (0,-1.55) {two or more candidates tie};
\node[box] (one) at (4.05,-1.55) {one choice, the same at every world};
\node[box, minimum height=1.75cm] (relx) at (-4.05,-3.5) {contingent self-endorsement: excluded, because values do not vary between worlds};
\node[box, minimum height=1.75cm] (symx) at (0,-3.5) {symmetric self-endorsement: excluded by One Good Choice (Proposition~\ref{prop:one-good-choice})};
\node[box, minimum height=1.75cm] (onex) at (4.05,-3.5) {admissible, but it remains open which choice it is (the Gap for Choices, Proposition~\ref{prop:choice-gap})};
\draw[->] (root.south) -- (rel.north);
\draw[->] (root.south) -- (sym.north);
\draw[->] (root.south) -- (one.north);
\draw[->] (rel) -- (relx);
\draw[->] (sym) -- (symx);
\draw[->] (one) -- (onex);
\end{tikzpicture}
\caption{Three answers to the question which choice is the best one. The constraints on choice models exclude the first two. They admit the third for every candidate, and so they do not select one.}
\label{fig:choice-options}
\end{figure}

\subsubsection{Choice making}\label{subsubsec:choice-making}

Dependence on a Choice (Theorem~\ref{thm:dependence}) treats a choice as a necessary condition of goodness. A choice can also be thought of as a sufficient condition: it makes something good that would not be good without it. The obvious formula for this is $\Box(c\to\delta(\varphi))$ with a contingent consequent. But in no model is $\delta(\varphi)$ contingent, and $\mathsf{AL}$ proves that such a choice makes no difference.

\begin{proposition}[Idle Choice]\label{prop:idle-choice}
For all formulas $\varphi$ and $c$, $\vdash\bigl(\Diamond c\wedge\Box(c\to\delta(\varphi))\bigr)\to\delta(\varphi)$.
\end{proposition}

\begin{proof}
$\Diamond c$ and $\Box(c\to\delta(\varphi))$ give $\Diamond\delta(\varphi)$ by the modal logic. By IP and necessitation, $\vdash\Box(\delta(\varphi)\to\Box\delta(\varphi))$; so $\Diamond\delta(\varphi)$ gives $\Diamond\Box\delta(\varphi)$, and this implies $\delta(\varphi)$ in S5.
\end{proof}

If a choice is possible and strictly implies that $\varphi$ is good, then $\varphi$ is good whether or not the choice is made. The proof uses only IP and the modal logic, so the proposition holds in every model. The connection that a choice sets between $c$ and evaluative propositions is therefore not a strict implication between formulas. It belongs to the metatheory, and it relates $c$ to a designation structure with its ideal.

Let $W$ and $\iota$ be as in Definition~\ref{def:designation}, so that $(W,\iota,w)$ is a designation structure for every $w\in W$. A descriptive formula has the same truth set in all these structures, and we say that it holds at the members of this set. Let $(c_i)_{i\in J}$ be a family of at least two descriptive formulas such that exactly one of them holds at each world and each of them holds at some world. We call them \emph{choice formulas}. They are of the kind considered in Section~\ref{subsubsec:object-choices}: $c_i$ says which choice is made, and it does not say what is good if this choice is made. They are not the choice propositions of a choice model (Section~\ref{subsubsec:choice}). Those belong to the metatheory, and the valuations that they are about do not evaluate them; $c_i$ is a formula, and every valuation gives a value to the proposition that it expresses.

\begin{definition}[Choice Making]\label{def:choice-making}
A \emph{choice making} for $(c_i)_{i\in J}$ assigns to each $i\in J$ a designation structure $D_i=(W,\iota,w^*_i)$ such that $c_i$ holds at the designated world $w^*_i$. The structure $D_i$ is \emph{chosen} at the worlds at which $c_i$ holds. A descriptive formula $\varphi$ is \emph{good by choice} at a world $w$ iff $\delta(\varphi)$ holds in $M_{D_i}$ (Lemma~\ref{lem:designation}), where $D_i$ is the structure chosen at $w$.
\end{definition}

Each choice thus has an ideal of its own, at which it is made. We write $\delta_{\mathrm{ch}}(\varphi)$ for the statement that $\varphi$ is good by choice. It belongs to the metalanguage, and unlike $\delta(\varphi)$ it can be true at one world and false at another: $c_i$ is good by choice exactly at the worlds at which it holds. This violates IP. The other axioms of $\mathsf{AL}$ hold for goodness by choice and descriptive formulas, because at each world goodness by choice is goodness in an intended model, and because what is necessary is good by choice at every world. If we let $\Box(c_i\to\delta_{\mathrm{ch}}(\varphi))$ abbreviate the statement that $\varphi$ is good by choice at every world at which $c_i$ holds, we can say with a contingent consequent what the choice $c_i$ makes good. The facts do not determine the choice making: whichever worlds $w^*_i$ we select at which the formulas $c_i$ hold, we obtain one. It is an evaluative assumption, which says which ideal belongs to which choice.

The models $M_{D_i}$ have the same propositions and the same worlds, and a descriptive formula expresses the same proposition in all of them. Their value assignments $A_i$ form a range in the sense of Section~\ref{subsubsec:necessitarian-goods}. We call a descriptive formula a necessitarian good, or a possible good, if the proposition that it expresses is one in this range.

\begin{theorem}[Platonic Conditionals]\label{thm:platonic-conditionals}
Let $(D_i)_{i\in J}$ be a choice making for $(c_i)_{i\in J}$, let $i\in J$, and let $\varphi$ be a descriptive formula.
\begin{enumerate}
\item $\varphi$ is good by choice at every world at which $c_i$ holds iff $c_i\to\varphi$ is a necessitarian good.
\item Exactly one of $c_i\to\varphi$ and $c_i\to\neg\varphi$ is a necessitarian good.
\item $\varphi$ is good by choice at every world iff $\varphi$ is a necessitarian good, and at some world iff $\varphi$ is a possible good.
\item Neither $c_i$ nor $\neg c_i$ is a necessitarian good.
\end{enumerate}
\end{theorem}

\begin{proof}
By the Designation Lemma~\ref{lem:designation}(2), a descriptive formula is good on $A_j$ iff it holds at $w^*_j$. At $w^*_j$ the choice formula $c_j$ holds and no other. So the conditional $c_i\to\varphi$ holds at $w^*_j$ for every $j\neq i$, and it holds at $w^*_i$ iff $\varphi$ does. Hence $c_i\to\varphi$ is a necessitarian good iff $\varphi$ holds at $w^*_i$. This is the case iff $\varphi$ is good by choice at the worlds at which $c_i$ holds, because $D_i$ is chosen at all of them; and there is such a world. This proves~(1), and~(2) follows, since exactly one of $\varphi$ and $\neg\varphi$ holds at $w^*_i$. For~(3), at every world one of the structures $D_j$ is chosen, and each of them is chosen at some world. For~(4), $c_i$ is good on $A_i$, and $\neg c_i$ is good on $A_j$ for $j\neq i$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small, >=Stealth]
\fill[gray!22] (0,1.2) rectangle (8.4,2.3);
\node[anchor=west] at (8.45,1.75) {$\varphi$ holds};
\node[anchor=west] at (8.45,0.6) {$\varphi$ fails};
\foreach \i in {1,2,3} {
  \draw (2.8*\i-2.8,0) rectangle (2.8*\i,2.5);
  \node at (2.8*\i-1.4,2.8) {$c_{\i}$ holds};
}
\foreach \x/\y in {0.45/1.55, 2.3/1.5, 0.6/0.75, 1.75/0.4, 3.3/2.0, 5.15/1.95, 3.5/0.5, 4.9/0.8, 6.1/1.6, 7.6/1.95, 6.2/0.45}
  \draw (\x,\y) circle (1.5pt);
\fill (1.15,1.95) circle (2.2pt) node[right=1pt] {$w^*_1$};
\fill (4.0,1.6) circle (2.2pt) node[right=1pt] {$w^*_2$};
\fill (7.1,0.7) circle (2.2pt) node[right=1pt] {$w^*_3$};
\node[anchor=east] at (-0.1,-0.6) {good by choice};
\foreach \i/\t in {1/\varphi, 2/\varphi, 3/\neg\varphi} {
  \draw (2.8*\i-2.8,-0.9) rectangle (2.8*\i,-0.3);
  \node at (2.8*\i-1.4,-0.6) {$\t$};
}
\node[anchor=east] at (-0.1,-1.5) {good on all $A_j$};
\draw (0,-1.8) rectangle (8.4,-1.2);
\foreach \i/\t in {1/c_1\to\varphi, 2/c_2\to\varphi, 3/c_3\to\neg\varphi}
  \node at (2.8*\i-1.4,-1.5) {$\t$};
\end{tikzpicture}
\caption{A choice making with three choices. Each box contains the worlds at which one choice formula holds, and the filled dot in it is the designated world of the structure that is chosen there. Whether $\varphi$ is good by choice varies from box to box. The conditionals in the lowest row are good on all three valuations, and so their goodness does not vary between the worlds.}
\label{fig:choice-making}
\end{figure}

Part~(1) collapses the contingent consequent into a conditional. Let $M_B$ be the model that has the propositions and worlds of the models $M_{D_i}$, the valuation $B$ of the necessitarian goods (Section~\ref{subsubsec:necessitarian-goods}) as its value assignment, and the operations $\mathsf{good}$, $\mathsf{evil}$ and $\mathsf{neut}$ that $B$ determines. Then
\[
\Box\bigl(c_i\to\delta_{\mathrm{ch}}(\varphi)\bigr)\quad\Longleftrightarrow\quad M_B\models\delta(c_i\to\varphi).
\]
On the left a proposition is contingently good, depending on the choice. On the right a conditional is good, and its goodness varies neither between worlds nor between the valuations of the range. We call $c_i\to\varphi$ a \emph{platonic conditional} of the choice making if it is a necessitarian good. So $\varphi$ is good by choice at a world iff, for the choice formula $c_i$ that holds there, $c_i\to\varphi$ is a platonic conditional. That $c_i$ holds is contingent, but it is a descriptive fact; that the conditional is good is an evaluative fact, but it is rigid (Figure~\ref{fig:choice-making}). Scanlon divides mixed normative claims in this way into a claim about natural facts and a conditional, pure normative claim, and he holds that the truth of pure claims about reasons does not depend on what we have chosen or adopted \citep[37--38, 94]{Scanlon2014}. Cohen argues that where a fact supports a principle, a more ultimate principle explains why it does, and that we would remain committed to this principle if we denied the fact \citep[217--218]{cohen2003}.

Part~(3) makes the analogy of Section~\ref{subsubsec:necessitarian-goods} literal. With $\delta_{\mathrm{ch}}$ in place of $\delta$, $\Box\delta_{\mathrm{ch}}(\varphi)$ says that $\varphi$ is a necessitarian good, and $\Diamond\delta_{\mathrm{ch}}(\varphi)$ that it is a possible good.

Platonic conditionals need not be necessary. Suppose that $c_i$ leaves $\varphi$ open, that is, that $c_i\wedge\varphi$ and $c_i\wedge\neg\varphi$ each hold at some world. Then $c_i\to\varphi$ and $c_i\to\neg\varphi$ are contingent, and by~(2) exactly one of them is good whichever choice is made. So the rigid level of such a choice making has contingent members, and relative to a choice it decides of every descriptive formula whether it is good. By~(4) it leaves open which choice is good: in $M_B$ the choice formulas are neutral. Every countable family of at least two designation structures $(W,\iota,w^*_i)$ with $i\in J$ yields a choice making, once the choice between them is counted among the facts. Let the worlds be the pairs $(w,j)$ with $w\in W$ and $j\in J$. Let the $c_i$ be variables that are not used otherwise, and let $c_i$ hold at the pairs $(w,i)$; let all other variables and $\mathfrak{g}$ hold at $(w,j)$ iff they hold at $w$; and let $(w^*_i,i)$ be the designated world of $D_i$. If the first structure makes $\varphi$ good and the second $\neg\varphi$, as $M_1$ and $M_2$ do in the Gap Theorem~\ref{thm:gap}, then neither $\varphi$ nor $\neg\varphi$ is a necessitarian good, but $c_1\to\varphi$ and $c_2\to\neg\varphi$ are.

The theorem shows what remains of contingentism about goodness. For the goodness that $\delta$ expresses it is excluded (Section~\ref{subsubsec:contingent-choice}). For goodness by choice it is coherent, but then it takes the form of conditionals, and that these are good is not contingent. A contingentist may reply that the connection between the choices and their ideals is itself chosen. Then the theorem applies again. If formulas $c'_k$ describe which choice making is adopted, the conjunctions $c'_k\wedge c_i$, as far as they are possible, are choice formulas in their turn; and if each of them holds at the ideal that is assigned to it, the conditionals $(c'_k\wedge c_i)\to\varphi$ and $(c'_k\wedge c_i)\to\neg\varphi$ take the place of the earlier ones. At every stage there is a rigid level. Nor can a choice support itself. That $c_i$ is good by choice exactly where it holds is the contingent self-endorsement that Section~\ref{subsubsec:contingent-choice} excludes for $\delta$; but the platonic conditional that corresponds to it is the tautology $c_i\to c_i$, which speaks for no choice.

Choice making does not presuppose that several valuations are genuine. Let $W$ be finite, let $v\colon W\to V$ take its greatest value at a single world, and for each $i\in J$ let one world $w^*_i$ have a greater value than all others at which $c_i$ holds. This gives a choice making, and in the best-realization model for $v$ (Proposition~\ref{prop:best}) $c_i\to\varphi$ is a platonic conditional iff $A\llbracket c_i\wedge\varphi\rrbracket_M>_V A\llbracket c_i\wedge\neg\varphi\rrbracket_M$. So one order of values determines what each choice makes good, namely what holds at the best world at which it is made. Conditional obligation has been read in this way: $\psi$ is obligatory given $\varphi$ iff $\psi$ holds at all the best worlds at which $\varphi$ holds \citep[\S4.2]{sep-logic-deontic}. One choice is good in this model, the one whose ideal is the ideal of the model. Choice making is therefore compatible with NV. A choice then creates no values; it restricts the alternatives among which the genuine order finds the best.

The theorem has two limits. First, it requires that $c_i$ hold at $w^*_i$. A choice condemns itself if its ideal is a world at which it is not made. If $c_i$ holds at none of the designated worlds, then $c_i\to\varphi$ and $c_i\to\neg\varphi$ are good on every valuation of the range, and (2) fails. Secondly, for $j\neq i$ the conditional $c_i\to\varphi$ is good on $A_j$ whatever $\varphi$ is, because $\neg c_i$ is good there. One may object that the valuations agree on the conditional without agreeing on any connection between $c_i$ and $\varphi$. For a single intended model the objection is right. Since $\vdash\delta(c\to\varphi)\leftrightarrow(\delta(c)\to\delta(\varphi))$, the goodness of the conditional says nothing about $\varphi$ if $c$ is not good. For the whole range it is not right, because $A_i$ excludes one of the two conditionals. The valuations agree on a platonic conditional as worlds agree on a necessary truth, each for its own reason.

\subsubsection{Combining several evaluators}\label{subsubsec:aggregation}

Section~\ref{subsubsec:world-independence} constructs a global valuation by combining world-relative ones. Can we find the genuine valuation in the same way, by combining the assessments of several evaluators, each of whom favours one of the candidates?

Let $E$ be a finite non-empty set of evaluators. For $J_1\subseteq J$, let $p_{J_1}$ be the proposition that the chosen valuation is one of the $A_i$ with $i\in J_1$; so the choice proposition $c_i$ (Section~\ref{subsubsec:choice}) is $p_{\{i\}}$. A \emph{profile} is a function $x\colon E\to J$. The evaluator $e$ favours the candidate $A_{x(e)}$, and so judges $p_{J_1}$ good iff $x(e)\in J_1$. Every assessment that satisfies the constraints has this form: if $c_i$ is the good choice, then $p_{J_1}$ is good iff $i\in J_1$, by the Ideal World Theorem~\ref{thm:ideal}(1) and~(2).

\begin{definition}[Aggregation]\label{def:aggregation}
An \emph{aggregation rule} is given by a set of subsets of $E$, the \emph{decisive} sets. For a profile $x$ and $J_1\subseteq J$, the rule judges $p_{J_1}$ good iff the set $\{e\in E : x(e)\in J_1\}$ of those evaluators who judge $p_{J_1}$ good is decisive. The rule is \emph{admissible} iff, for every profile and all $J_1,J_2\subseteq J$,
\begin{enumerate}
\item it judges $p_J$ good;
\item it judges exactly one of $p_{J_1}$ and $p_{J\setminus J_1}$ good;
\item it judges $p_{J_1\cup J_2}$ good iff it judges $p_{J_1}$ good or $p_{J_2}$ good.
\end{enumerate}
\end{definition}

A rule of this kind treats all propositions and all profiles alike, since its verdict on a proposition depends only on who judges the proposition good. The three conditions apply Necessity Implies Goodness, the Ideal World Theorem~\ref{thm:ideal}(1) and Distribution to its verdicts. Figure~\ref{fig:aggregation} shows the profiles used in the following proofs.

\begin{lemma}[Complements]\label{lem:complements}
Let an aggregation rule be admissible. Then $E$ is decisive, and for every $E_1\subseteq E$ exactly one of $E_1$ and $E\setminus E_1$ is decisive.
\end{lemma}

\begin{proof}
Every evaluator judges $p_J$ good, so $E$ is decisive by condition~(1). Let $i,j\in J$ be distinct, let the members of $E_1$ favour $A_i$, and let all others favour $A_j$. Then $E_1$ is the set of those who judge $p_{\{i\}}$ good, and $E\setminus E_1$ the set of those who judge $p_{J\setminus\{i\}}$ good. By condition~(2), exactly one of the two sets is decisive.
\end{proof}

\begin{lemma}[Unions]\label{lem:unions}
Let an aggregation rule be admissible, and let $J$ have at least three members. If $E_1,E_2\subseteq E$ are disjoint, then $E_1\cup E_2$ is decisive iff $E_1$ is decisive or $E_2$ is decisive.
\end{lemma}

\begin{proof}
Let $i,j,k\in J$ be distinct. Let the members of $E_1$ favour $A_i$, those of $E_2$ favour $A_j$, and all others $A_k$. Then $E_1$, $E_2$ and $E_1\cup E_2$ are the sets of those who judge $p_{\{i\}}$, $p_{\{j\}}$ and $p_{\{i,j\}}$ good, respectively. The claim is condition~(3).
\end{proof}

\begin{theorem}[One Evaluator Decides]\label{thm:one-evaluator}
Let an aggregation rule be admissible, and let $J$ have at least three members. Then there is exactly one $e_0\in E$ such that a set $E_1\subseteq E$ is decisive iff $e_0\in E_1$. So, whatever the profile, the rule judges good exactly those propositions that $e_0$ judges good.
\end{theorem}

\begin{proof}
$E$ is decisive by Lemma~\ref{lem:complements}, and it is the union of the finitely many sets $\{e\}$ with $e\in E$. By repeated use of Lemma~\ref{lem:unions}, one of them, $\{e_0\}$, is decisive. If $e_0\in E_1$, then $E_1=\{e_0\}\cup(E_1\setminus\{e_0\})$ is decisive by Lemma~\ref{lem:unions}. If $e_0\notin E_1$, then $E\setminus E_1$ is decisive by what has just been shown, and $E_1$ is not, by Lemma~\ref{lem:complements}. No other evaluator has the property, since $\{e_0\}$ is decisive.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[blk/.style={draw, rounded corners, minimum width=1.6cm, minimum height=0.55cm, font=\footnotesize}, cand/.style={font=\footnotesize, inner sep=2pt}, dec/.style={draw, rounded corners, fill=gray!30, minimum height=0.5cm, font=\footnotesize}, und/.style={draw, rounded corners, minimum height=0.5cm, font=\footnotesize}, txt/.style={align=left, font=\footnotesize, text width=3.55cm, anchor=north}, >=Stealth]
\begin{scope}
\node[font=\small] at (1,0.75) {Lemma~\ref{lem:complements}};
\node[blk] (a1) at (0,0) {$E_1$};
\node[blk] (a2) at (0,-0.75) {$E\setminus E_1$};
\node[cand] (ca) at (2.1,0) {$A_i$};
\node[cand] (cb) at (2.1,-0.75) {$A_j$};
\draw[->] (a1) -- (ca); \draw[->] (a2) -- (cb);
\node[txt] at (1,-2) {$E_1$ judges $p_{\{i\}}$ good, and $E\setminus E_1$ judges $p_{J\setminus\{i\}}$ good. So exactly one of the two sets is decisive.};
\end{scope}
\begin{scope}[xshift=4.15cm]
\node[font=\small] at (1,0.75) {Lemma~\ref{lem:unions}};
\node[blk] (b1) at (0,0) {$E_1$};
\node[blk] (b2) at (0,-0.75) {$E_2$};
\node[blk] (b3) at (0,-1.5) {the others};
\node[cand] (da) at (2.1,0) {$A_i$};
\node[cand] (db) at (2.1,-0.75) {$A_j$};
\node[cand] (dc) at (2.1,-1.5) {$A_k$};
\draw[->] (b1) -- (da); \draw[->] (b2) -- (db); \draw[->] (b3) -- (dc);
\node[txt] at (1,-2) {$E_1\cup E_2$ judges $p_{\{i,j\}}$ good. So it is decisive iff $E_1$ or $E_2$ is.};
\end{scope}
\begin{scope}[xshift=8.3cm]
\node[font=\small] at (1,0.75) {Theorem~\ref{thm:one-evaluator}};
\node[dec, minimum width=2.8cm] (e) at (1,0) {$E$};
\node[und, minimum width=1.1cm] (f1) at (0.15,-0.75) {};
\node[dec, minimum width=1.4cm] (f2) at (1.7,-0.75) {};
\node[dec, minimum width=0.6cm] (g1) at (1.25,-1.5) {$\{e_0\}$};
\node[und, minimum width=0.6cm] (g2) at (2.15,-1.5) {};
\draw (e) -- (f1); \draw (e) -- (f2); \draw (f2) -- (g1); \draw (f2) -- (g2);
\node[txt] at (1,-2) {If a decisive (shaded) set is divided into two parts, one part is decisive. The division ends with $\{e_0\}$.};
\end{scope}
\end{tikzpicture}
\caption{The proof that one evaluator decides. In the first two diagrams each block of evaluators favours the candidate to which its arrow points, and the conditions on the rule constrain the decisive sets. In the third diagram these constraints are applied to smaller and smaller sets of evaluators.}
\label{fig:aggregation}
\end{figure}

The theorem needs at least three candidates and finitely many evaluators. If three evaluators choose between two candidates, the majority rule is admissible, and no single evaluator decides. For infinite sets of agents the conditions of Arrow's theorem on social choice can be met without a dictator \citep{kirman1972}; the same holds for the conditions used here. Theorem~\ref{thm:one-evaluator} belongs to a family of results on the aggregation of judgments that List and Pettit began \citep{listpettit2002,dietrichlist2007}. If only $E$ is decisive, the rule demands unanimity. It then judges good exactly the necessitarian goods in the range of the evaluators' assessments (Section~\ref{subsubsec:necessitarian-goods}), and it violates conditions~(2) and~(3) as soon as two evaluators favour different candidates. List, Egr\'e and Dietrich compare supervaluationism, which demands unanimity, with the epistemic theory of vagueness, on which one way of making vague expressions precise is the correct one although we do not know which \citep{listegredietrich2026}. Necessitarian goods and NV are related in the same way.

The theorem marks the limit of the analogy with world-relative valuations. In Section~\ref{subsubsec:world-independence} the values of worlds were given, and the global valuation was constructed from them. If the candidates had values on a common scale, and one of these values were the greatest, best realization would determine the good choice in the same way (Proposition~\ref{prop:best}). But a common scale of values for the candidates is a valuation of the choices, which is what was to be constructed. If only the verdicts of the evaluators are given, an admissible rule for three or more candidates follows one evaluator, and we have to ask, as before, whose valuation is the genuine one.

\subsubsection{What the route shows}

The route yields conditions that a genuine valuation has to satisfy if the principles of $\mathsf{AL}$ apply to it and to the choice of it. It has no value gaps (Proposition~\ref{prop:value-gaps}). It does not depend on a contingent choice (Theorem~\ref{thm:dependence}). It does not tie with another candidate for the best choice (One Good Choice, Proposition~\ref{prop:one-good-choice}). The route does not show that there is a genuine valuation. At every level the constraints leave open which choice is good, and neither a further level nor a combination of evaluators closes this gap. NV remains a conjecture, and these results say what it commits its adherents to. The necessitarian goods do not depend on it (Necessitarian Goods Theorem~\ref{thm:necessitarian-goods}). Where a choice makes something good, they include the conditional on which this rests (Platonic Conditionals, Theorem~\ref{thm:platonic-conditionals}).

One may object that the valuation of the choices is not a free parameter: the meaning of `good' fixes it, so only one valuation of the choices is admissible, and the good choice is singled out absolutely. This would close the gap. But then the premise that the meaning of `good' fixes one order of values does the work, and this premise is NV in another form. The results above show how much the claim that every proposition has a value achieves without it.

\subsection{Self-reference and the undefinability of goodness}\label{subsec:self-reference}

$\delta$ is an operator: it applies to formulas and forms formulas (Section~\ref{sec:language}). Can a theory contain instead a \emph{predicate} of goodness, which applies to names of the theory's own sentences? For truth, Tarski's theorem gives a negative answer. We show that the answer is negative for goodness as well, and that the proof needs only two principles of $\mathsf{AL}$.

\subsubsection{No predicate of goodness for all sentences}

Let $T$ be a theory in a language that contains the vocabulary of arithmetic and the operator $\Box$. We assume that $T$ contains Robinson arithmetic and the axioms of S5 for all sentences of its language, and that it is closed under modus ponens, necessitation and the replacement of provably equivalent formulas. Let $G(x)$ be a formula with one free variable, primitive or defined, and consider the following principles, with an instance for every sentence $\varphi$ of the language:
\begin{align*}
\text{(P$_G$)}\quad &\Box\varphi\to G(\ulcorner\varphi\urcorner),\\
\text{(X$_G$)}\quad &\neg\bigl(G(\ulcorner\varphi\urcorner)\wedge G(\ulcorner\neg\varphi\urcorner)\bigr),\\
\text{(IP$_G$)}\quad &G(\ulcorner\varphi\urcorner)\to\Box G(\ulcorner\varphi\urcorner).
\end{align*}
They are the counterparts of Necessity Implies Goodness, of the exclusivity of goodness and of IP.

The counterpart of the liar shows that $T$ is inconsistent if it proves all three. By the diagonal lemma \citep[\S2.4]{sep-goedel} there is a sentence $\lambda$ such that $T\vdash\lambda\leftrightarrow\neg G(\ulcorner\lambda\urcorner)$; it says of itself that it is not good. Suppose, in $T$, that $\lambda$ is good. By (IP$_G$) it is necessarily good. Since its goodness strictly implies $\neg\lambda$, it follows that $\neg\lambda$ is necessary, and hence good by (P$_G$), contrary to (X$_G$). So $T\vdash\neg G(\ulcorner\lambda\urcorner)$, and hence $T\vdash\lambda$. By necessitation $T\vdash\Box\lambda$, and by (P$_G$) $T\vdash G(\ulcorner\lambda\urcorner)$. One might hope to escape by giving up (IP$_G$), so that it would be contingent whether $\lambda$ is good. The following theorem shows that this does not help.

\begin{theorem}[Undefinability of Goodness]\label{thm:undefinability}
If $T$ is consistent, it does not prove all instances of \textup{(P$_G$)} and \textup{(X$_G$)}.
\end{theorem}

\begin{proof}
Suppose that $T$ proves all instances of both principles. We first show the counterpart of Lemma~\ref{lem:noncontingent}, for every sentence $\varphi$:
\[
T\vdash(\Box\varphi\vee\Box\neg\varphi)\to(G(\ulcorner\varphi\urcorner)\leftrightarrow\varphi).
\]
In $T$, if $\Box\varphi$, then $\varphi$, and $G(\ulcorner\varphi\urcorner)$ by (P$_G$). If $\Box\neg\varphi$, then $\neg\varphi$, and $G(\ulcorner\neg\varphi\urcorner)$ by (P$_G$), so $\neg G(\ulcorner\varphi\urcorner)$ by (X$_G$). For every sentence $\psi$, S5 proves $\Box\Box\psi\vee\Box\neg\Box\psi$. With $\Box\psi$ for $\varphi$ we obtain $T\vdash G(\ulcorner\Box\psi\urcorner)\leftrightarrow\Box\psi$.

By the diagonal lemma, applied to the formula that says of (the code of) a sentence that its necessitation is not good, there is a sentence $\kappa$ such that $T\vdash\kappa\leftrightarrow\neg G(\ulcorner\Box\kappa\urcorner)$. Hence $T\vdash\kappa\leftrightarrow\neg\Box\kappa$. Since $T\vdash\Box\kappa\to\kappa$, it follows that $T\vdash\neg\Box\kappa$, and so $T\vdash\kappa$. By necessitation $T\vdash\Box\kappa$, and $T$ is inconsistent.
\end{proof}

The last step is Montague's argument against a predicate of necessity \citep{montague1963}. The theorem is a counterpart of Tarski's theorem on truth \citep[\S4.1]{sep-goedel}, but it does not assume that only truths are good. It does not need this assumption, because by the two principles goodness coincides with truth for sentences that are not contingent, and $\Box\varphi$ is never contingent in S5. Both principles are needed: the formula $x=x$ satisfies (P$_G$), and $x\neq x$ satisfies (X$_G$).

The theorem also concerns what holds in a model, and not only what is provable. The sentences that hold at every world of a model in which Robinson arithmetic and S5 are valid, and in which formulas that hold at the same worlds may replace each other, form a consistent theory of the kind described; so in no such model does a formula satisfy both principles for all sentences. If $\mathsf{AL}$, or a theory about its valuations, is extended by arithmetic in this way, then no formula of the extended language defines goodness for all sentences of that language, as long as goodness satisfies Necessity Implies Goodness and exclusivity. The operator $\delta$ is not affected.

\begin{proposition}[No Necessary Liar for the Operator]\label{prop:operator}
For every formula $\varphi$ of $\mathsf{AL}$, $\vdash\neg\Box(\varphi\leftrightarrow\neg\delta(\varphi))$ and $\vdash\neg\Box(\varphi\leftrightarrow\neg\delta(\Box\varphi))$.
\end{proposition}

\begin{proof}
By the Completeness Theorem~\ref{thm:completeness}, it suffices that both formulas hold at all worlds of the designation models $M_D$ of Lemma~\ref{lem:designation}. In $M_D$, $\delta(\varphi)$ holds iff $\varphi$ holds at the designated world; so $\varphi\leftrightarrow\neg\delta(\varphi)$ fails there. If $\varphi$ holds at every world, then so does $\delta(\Box\varphi)$, and $\varphi\leftrightarrow\neg\delta(\Box\varphi)$ fails everywhere. If $\varphi$ fails at some world, then $\Box\varphi$ fails at every world, so $\neg\delta(\Box\varphi)$ holds at every world, and the biconditional fails where $\varphi$ fails.
\end{proof}

No formula of $\mathsf{AL}$ is thus necessarily equivalent to the statement that it, or its necessity, is not good. This is a formal reason for treating $\delta$ as an operator.

\subsubsection{Goodness at every level}\label{subsubsec:every-level}

The situation is that of truth, and the known treatments of the liar can be transferred. The simplest is stratification. Let $G_1,G_2,\dots$ be predicates such that $G_n$ applies only to sentences in which no $G_m$ with $m\ge n$ occurs. If $G_n(\ulcorner\varphi\urcorner)$ is interpreted as saying that $\varphi$ holds at the ideal world, with the same ideal world for every $n$, then the three principles hold at every level. The sentence that says of itself that it is not $G_n$ contains $G_n$, and so $G_n$ does not apply to it. A treatment that keeps one predicate for all sentences, and also classical logic, S5, necessitation and the replacement of provably equivalent formulas, has to restrict Necessity Implies Goodness or exclusivity, by the Undefinability Theorem~\ref{thm:undefinability}. If the predicate is interpreted partially, as in Kripke's theory of truth \citep{kripke1975}, sentences such as $\lambda$ can be left without a verdict. If this is understood as a value gap, it has the consequences described in Section~\ref{subsubsec:value-gaps}.

Stratification agrees with the results of Section~\ref{subsec:necessary-values}. The operator $\delta$ states the goodness of one sentence at a time. To say which valuation of its sentences is the genuine one, a theory would have to say of its sentences in general which of them are good, and for this it needs a predicate that applies to all of them. By the Undefinability Theorem~\ref{thm:undefinability} it has none that satisfies both principles, so that this choice proposition belongs to a higher level. The two results together support a philosophical argument.

\begin{enumerate}
\item[(P1)] \emph{Open choice.} At every level the constraints on choice models leave open which choice of a valuation is good (the Gap for Choices, Proposition~\ref{prop:choice-gap}).
\item[(P2)] \emph{Non-arbitrariness.} At every level one choice is in fact the good one. If the choice were arbitrary, every evaluative truth that depends on it would be arbitrary.
\item[(C1)] From (P1) and (P2): at every level there is an evaluative truth that the constraints do not entail.
\item[(P3)] \emph{Undefinability.} No consistent theory of the kind described above defines the goodness of all its own sentences (Theorem~\ref{thm:undefinability}).
\item[(P4)] \emph{Unity.} The goodness that is expressed at the different levels is one notion, just as truth is one notion, although different predicates express it at different levels.
\item[(C2)] From (P3) and (P4): for every such theory there are truths about goodness, the notion that the theory itself uses, that can be stated only at a higher level. Which valuation of its sentences is the genuine one is an example.
\item[(C)] From (C1) and (C2): evaluative truth outruns theoremhood. At each level it outruns what the constraints entail, and taken as a whole it outruns what any single theory of this kind can state, and therefore what it can prove.
\end{enumerate}

This argument is not a formal proof. (P1) and (P3) are theorems, but (P2) and (P4) are philosophical premises. (P2) need not be assumed for each level separately, since one level with exactly one genuine valuation is enough, under the proviso stated in Section~\ref{subsubsec:choice}. That the truths of one model outrun the theorems is already clear from Strict Extension (Proposition~\ref{prop:strict-extension}). The argument adds that the excess recurs at every level and that no predicate of goodness removes it. For those who accept both premises, goodness is in the position of truth: we grasp it as one notion, and no single formal system captures it.

One may object to (P2) that several valuations can be equally good choices. But choices are equally good only if they have the same value, and this takes a valuation of the next level. Suppose first that one valuation of that level is genuine and that several choices tie for the best on it. Then one of the constraints fails (Section~\ref{subsubsec:contingent-choice}). By (MV), moreover, none of the tied choices is good, because its negation follows from each of the others and is therefore at least as valuable. Nor does the supposition avoid (C1). That the choices tie is then itself an evaluative truth, and the constraints do not entail it: as they stand they exclude it, and if Distribution is given up they leave it open. Suppose, secondly, that no valuation of that level is genuine. Then, even if Distribution is given up, we can say only that the choices tie on some valuations of the choices and not on others. That they may be equally good or may not be is trivial. This explains what `arbitrary' means in (P2). A choice is \emph{arbitrary} iff no valuation of the choices is the genuine one, and an evaluative claim that depends on an arbitrary choice is true only relative to a valuation. If the choice were arbitrary at every level, then only the necessitarian goods (Section~\ref{subsubsec:necessitarian-goods}) would be good without qualification. An arbitrary choice can still make propositions good by choice; but which ones it makes good is stated by platonic conditionals, and these are necessitarian goods (Section~\ref{subsubsec:choice-making}).

Whoever rejects (P2) or (P4) does not contradict the theorems of this section, but speaks of a different structure. Like most notions of philosophical interest, goodness bundles several things together, and different mathematical structures correspond to them. One is goodness on a single valuation, which the intended models describe. Another is goodness on every valuation of a range. It does without Distribution, and it is what remains for those who hold that the choice is arbitrary and so reject (P2). A third is goodness on the genuine valuation, of which (P2) and NV speak. A fourth is goodness by choice (Section~\ref{subsubsec:choice-making}), which varies between worlds and rests on the second. Whoever holds that the predicates $G_n$ have nothing in common beyond the principles that they satisfy rejects (P4), and speaks of a sequence of notions, one for each level; the same can be held about predicates of truth. Every theorem holds of each structure that satisfies its hypotheses. This does not show that (P2) and (P4) are true. Like the semantic principles (Section~\ref{subsec:necessitation}), these premises point to a structure: they say which of the structures we mean by `good', and not what holds in it.

\subsection{The naturalistic fallacy}\label{subsec:naturalistic-fallacy}

Arguments against naturalism often take the following form:
\begin{quote}
We cannot derive ought from is, therefore ought is not determined by is, therefore moral facts are ontologically autonomous from natural facts.
\end{quote}
\citet{prior1960} and \citet{searle1964} examine the premise. We grant it for goodness, with descriptive formulas in the role of statements of natural fact, and we strengthen it. By the Descriptive Premises Theorem~\ref{thm:descriptive-premises} and Descriptive Silence (Corollary~\ref{cor:descriptive-information}), not even complete descriptive information proves whether a contingent descriptive proposition is good. By completeness, the same holds for semantic consequence over the intended models. The gap is therefore not a weakness of our axioms and rules: a system that closed it would no longer be sound for the intended models.

\subsubsection{Why the inference fails}

The premise does not support the conclusion. It is true because there are intended models that agree on all descriptive facts and differ in their valuations (Figure~\ref{fig:worlds-valuations}). What it shows is that the constraints on value leave open which valuation is the genuine one. That `ought' is not determined by `is' says something else, namely that the evaluative facts themselves could differ while the natural facts remain the same. The inference from the first to the second treats a difference between candidate valuations as if it were a difference between possible worlds.

On the necessary-values conjecture the two differences come apart. There is one genuine order of values, and it is the same at all worlds. So there is no possible world with the same natural facts as ours and other evaluative facts, and in this sense the evaluative facts are determined. The premise of the argument remains true nevertheless (Proposition~\ref{prop:unprovable-truths}): $\mathsf{AL}$ is negation-incomplete, and no description of the natural facts tells us which of the valuations admitted by the constraints is the genuine one. The gap is one of derivability, not of metaphysical determination. In this sense it is epistemic and not metaphysical, and this is the main thesis of the paper.

Those who hold that value is autonomous may reply that they meant no more than this: no description of the natural facts tells us which valuation is genuine. In this sense the results support them. But the argument from underivability was meant to show more, and that it does not do. On the other hand, the sense in which the evaluative facts are determined on NV is a weak one. A necessary proposition is strictly implied by every proposition, and so by every description of the natural facts. Strict implication does not show that natural facts explain evaluative ones. Recent work on grounding describes a distinctive kind of metaphysical explanation, in which the ground determines what it explains constitutively and not causally \citep[37]{fine2012}, and such dependence may obtain even when reductive definitions are unavailable \citep[132--133]{rosen2010}. $\mathsf{AL}$ does not express such dependence, and we leave open what, if anything, grounds the genuine order of values.

\subsubsection{Definition and coextension}

The results agree with Moore on the question of definition \citep{moore1903}. By Corollary~\ref{cor:no-definition}, descriptive premises that are consistent with the contingency of $\varphi$ prove no equivalence between $\delta(\varphi)$ and a descriptive formula. A definitional reduction, such as \posscitet{jackson1998}, therefore has to rely on a premise that is not purely descriptive. Naturalists who defend a synthetic identity \citep{sturgeon1985,brink1989} do not claim, however, that such an equivalence is derivable, and it can be valid in a model.

\begin{proposition}[Descriptive Coextension]\label{prop:coextension}
Let $M$ be an intended model whose ideal is realized at a world $w^*$, so that $M\models\delta(\varphi)$ iff $M,w^*\models\varphi$ for every formula $\varphi$. Let $\psi$ be a descriptive formula that holds at $w^*$ and at no other world of $M$. Then $M\models\delta(\varphi)\leftrightarrow\Box(\psi\to\varphi)$ for every formula $\varphi$.
\end{proposition}

\begin{proof}
$M\models\Box(\psi\to\varphi)$ iff $\varphi$ holds at every world at which $\psi$ holds, that is, at $w^*$; and this is so iff $M\models\delta(\varphi)$. Both formulas hold at every world of $M$ or at none.
\end{proof}

In such a model `it is good that $\varphi$' is coextensive at every world with `$\varphi$ is necessary for $\psi$', and if $\varphi$ is descriptive, the second is a descriptive claim. It has the form of the reduction of obligation that is associated with Anderson and Kanger, on which `it is obligatory that $\varphi$' means that $\varphi$ is necessary for $d$, where $d$ says that all normative demands are met \citep[\S3]{sep-logic-deontic}; but $\psi$, unlike $d$, is descriptive. A synthetic naturalist can therefore grant that $\mathsf{AL}$ proves no such equivalence and still hold that one is true. Its underivability is no argument against this view. Nor does the proposition support the view, because coextension, even at every world, is not identity where propositions are not identified with their truth sets.

\subsubsection{What the results do not show}

The results do not vindicate naturalism in any strong sense. They do not show that evaluative properties are natural properties, that evaluative terms can be defined in descriptive vocabulary, or that natural facts explain evaluative ones. They show that one prominent argument against naturalism, the argument from underivability, proves too little. This diagnosis is conditional on NV. If the order of values could have been different while the natural facts remained the same, the models that separate the premise from the conclusion would represent genuine possibilities, and the argument would regain its force. Whoever rejects NV can accept every theorem of this section and reject the diagnosis. The formal results locate the disagreement: it concerns whether there is one necessary order of values, and not what follows from descriptive premises.

\section{Conclusion}\label{sec:conclusion}

Our knowledge of what is good is slight and fallible, so it is refreshing that a notion of goodness can be analysed in the same way as common mathematical notions. Given the monotonicity of value, the metatheory of $\mathsf{AL}$ brings it down to two simple conditions: goods do not conflict, and whatever conflicts with no good is itself good (Absence of Conflict and Completion, Proposition~\ref{prop:two-conditions}). It follows that necessary truths are good, that nothing is neutral, and that the good propositions are the truths of a single ideal (Ideal World Theorem~\ref{thm:ideal}).

We have said little about the naturalistic fallacy itself, and it is remarkable how much can be shown without it once the forms of consequence are kept apart. Derivability in $\mathsf{AL}$ coincides with consequence over all intended models (Completeness Theorem~\ref{thm:completeness}), and in neither sense does even a complete description of the facts yield that a contingent descriptive proposition is good (Descriptive Silence, Corollary~\ref{cor:descriptive-information}). Our main thesis is that this gap between facts and values is epistemic and not metaphysical: it concerns what can be derived, and not what is the case. The theorems alone do not prove the thesis; it rests on the conjecture that one order of values is genuine and necessary (Definition~\ref{def:necessary-values}).

As with truth, the goodness of all sentences of a sufficiently strong consistent theory can be defined only at a higher level (Undefinability Theorem~\ref{thm:undefinability}). The choice between valuations is more interesting, because it shows an iterated escape of this kind without self-reference. Every admissible valuation of the choices makes exactly one choice good, but the constraints do not say which (the Gap for Choices, Proposition~\ref{prop:choice-gap}); and if we evaluate these valuations in their turn, the question returns. What does not vary is conditional: whatever a choice makes good rests on conditionals that are good whichever choice is made (Platonic Conditionals, Theorem~\ref{thm:platonic-conditionals}).

The results do not tell us which contingent propositions are good. They say what this question asks, and why no description of the facts answers it.

\appendix
\section{Use of artificial intelligence and the origin of the results}\label{app:ai}
\subsection*{Why this report}
Generative artificial intelligence was used throughout the work on the article, and it contributed mathematics of its own. A general statement of this kind does not tell a reader which results are meant. This appendix records, statement by statement, who first formulated or proved what, as far as the records of the work show it. The author decided what to include, states that the proofs and references have been checked, and takes responsibility for the whole article, whatever the origin of a result.

\subsection*{Sources and limits}
The appendix was compiled by an AI system (Claude, by Anthropic) from the version history of the manuscript and from the reports written after each round of revision. The same system wrote those reports, so they are not an independent record. They begin with a complete first version of the article (December 2026) and do not show how that version was written. On that point the appendix relies on the author's statement: in the first version AI only assisted with some of the formalization and formatting, and its axioms, semantics, proofs and arguments are the author's.

Origin here is no claim of novelty or priority. No systematic search of the literature was made for precedents.

\subsection*{How to read the tables}
\begin{description}
\item[First version] The result is already in the first recorded version of the article, and is the author's in the sense just stated. The remark says if it was later changed.
\item[AI] First formulated and proved during the revision by AI (Claude, unless the remark says otherwise).
\item[Joint] It comes from a \emph{Plurilog} report, the product of a discussion between the author and AI; it was then checked or completed by Claude. The record does not separate the two shares.
\item[Author's approach; AI formalization] The author supplied the idea and, in most cases, the way to it, as suggestions, constructions or arguments not yet fully formalized. AI made them precise, wrote the formal statements and proofs, and in places corrected or strengthened them. The remark says where the author's part was narrower, for instance a question or a conjecture.
\end{description}
A dagger (\dg) marks an attribution that is inferred from the records and not stated in them. The author has confirmed each attribution so marked. Tables~\ref{tab:origins-language}--\ref{tab:origins-incompleteness} list the results of Sections~\ref{sec:language} to~\ref{sec:incompleteness}, one table for each section.

\subsection*{Summary}
According to the author, the axioms, semantics, proofs and arguments of the first version are the author's. The basic notions of the logic, its evaluative operators, the Local Peak Property and the arguments about it, the Benatar--Plantinga Principle, the Gap Theorem and most of the object-language theorems are in the first version. The larger part of the formal material added during the revision was formulated and proved by AI: the Ideal World theorems, strong completeness, and most statements and proofs of the rewritten Section~5. Several of these follow approaches that the author suggested without fully formalizing them, among them necessitarian goods, choice making, and the route through valuations of valuations. Some results correct the first version: one axiom made the system inconsistent, and one proof was not valid.

\needspace{10\baselineskip}
\subsection*{Section 2: Language and semantics}
\begin{origins}{Origin of the results of Section~\ref{sec:language}: language and semantics}{tab:origins-language}
Definition \ref{def:model}: model & Joint & The set-sized models come from a Plurilog report; the conditions on worlds are AI's.\\
Lemma \ref{lem:underdetermination}: underdetermination & First version & Restated by AI.\\
Proposition \ref{prop:semantic-independence}: semantic independence & First version &\\
\ifart{def:non-degeneracy}{Definitions \ref{def:non-degeneracy}--\ref{def:no-necessary-evil}: the three principles & Author's approach; AI formalization & No Necessary Evil was asked for by the author; the split into Common Conditions and the formulas are AI's.\\}
Theorem \ref{thm:necessity-goodness}: necessity implies goodness, from the principles & Author's approach; AI formalization & The claim and its informal defence are in the first version. The order (principles first) is the author's.\\
Definition \ref{def:distribution}: disjunction semantics & First version & The clauses are in the first version; AI set them out as a definition.\\
Definition \ref{def:intensional}: intensional models & AI\dg &\\
Example \ref{ex:majority}: the majority model & AI & A counterexample.\\
Theorem \ref{thm:ideal}: Ideal World & AI &\\
Remark \ref{rem:ideal}: the ideal & AI\dg &\\
Theorem \ref{thm:ideal-extension}: ideal-world extension & AI & Prompted by the author's question about infinitely many worlds.\\
Proposition \ref{prop:best}: best-realization models & Joint & The construction is from a Plurilog report.\\
Proposition \ref{prop:revision}: revision & Joint\dg & A Plurilog report proposed looking for such a condition.\\
Remark \ref{rem:best-scope}: scope of best realization & AI\dg &\\
Definition \ref{def:intended}: intended model & Author's approach; AI formalization & Which conditions enter the definition was decided by the author.\\
Remark \ref{rem:monotonicity}: what monotonicity adds & AI & A countermodel answering the author's question.\\
Proposition \ref{prop:two-conditions}: absence of conflict and completion & Author's approach; AI formalization & The two underlying reasons are the author's.\\
\end{origins}

\needspace{10\baselineskip}
\subsection*{Section 3: Meta-properties}
\begin{origins}{Origin of the results of Section~\ref{sec:meta-properties}: meta-properties}{tab:origins-meta}
Proposition \ref{prop:semantic-universal-nonneutral} and Remark \ref{rem:nonneutral-significance}: nothing is neutral & First version & The remark was rewritten around two points of the author.\\
Definition \ref{def:lpp}: Local Peak Property & First version &\\
Theorem \ref{thm:lpp-argument}: exclusivity & First version & A hypothesis (monotonicity) was added by AI.\\
Remark \ref{rem:value-preference} and Proposition \ref{prop:lpp-clause} & First version &\\
Proposition \ref{prop:delta-not-lpp}: counterexample & First version & Its values were repaired by AI.\\
Lemma \ref{lem:necessary-related} & First version &\\
Theorem \ref{thm:necessary-good-maximal}, Theorem \ref{cor:necessary-goods-equal}, Theorem \ref{thm:all-goods-equal}: maximal and equal value; Global Peak Property & First version & The first two were later proved from monotonicity alone, with new proofs by AI.\\
Proposition \ref{prop:peak-intended}: good dominance in intended models & Author's approach; AI formalization\dg & The principle was read by AI off a passage of the author, who then adopted it.\\
Lemma \ref{lem:value-bounds}, Theorem \ref{thm:bpp}: Benatar--Plantinga Principle & First version & One step of a proof was changed by AI.\\
Remark \ref{rem:bpp-mv} & AI\dg &\\
\end{origins}

\needspace{10\baselineskip}
\subsection*{Section 4: Axiomatics}
\begin{origins}{Origin of the results of Section~\ref{sec:axiomatics}: axiomatics}{tab:origins-axiomatics}
The contingent-witness axiom CW & AI & AI found that the earlier form of this axiom made the system inconsistent, and replaced it.\\
The independence property, axiom IP & First version; then AI & First stated as a theorem. Its proof was not valid; it is now an axiom.\\
The disjunction axiom in the list of core axioms & First version\dg & The schema is in the first version; listing it among the core axioms was AI's choice.\\
Theorem \ref{thm:contradiction-non-neutral}, Theorem \ref{cor:tautology-non-neutral}: contradictions and tautologies are not neutral & First version &\\
Proposition \ref{prop:bp-unn}: universal non-neutrality from BP & AI &\\
Theorem \ref{thm:necessity-goodness-full}: necessity implies goodness in the system & First version &\\
Theorems \ref{thm:eval-difference}, \ref{thm:demorgan}, \ref{thm:iteration} & First version &\\
Definition \ref{def:designation}, Lemmas \ref{lem:designation} and \ref{lem:completeness-facts}, Theorem \ref{thm:completeness}: strong completeness & AI &\\
Remark \ref{rem:actually}: the operator `actually' & AI & AI pointed out the precedent in the literature.\\
\end{origins}

\needspace{10\baselineskip}
\subsection*{Section 5: Incompleteness and the fact--value gap}
The Gap Theorem (Theorem~\ref{thm:gap}) is in the first version. It was repaired during the revision, jointly and by AI, and is now presented as a failure of the disjunction property. A construction of a G\"odel sentence in the first version was removed.
\begin{origins}{Origin of the results of Section~\ref{sec:incompleteness}: incompleteness and the fact--value gap}{tab:origins-incompleteness}
Definition \ref{def:incompleteness}: two notions of incompleteness & AI & Makes precise a distinction of the first version.\\
Proposition \ref{prop:gap-neutrality}: the gap with neutrality & Author's approach; AI formalization & The author asked for the Gap Theorem without the disjunction of $\delta(\varphi)$ and $\delta(\neg\varphi)$.\\
Theorem \ref{thm:descriptive-premises}, Corollaries \ref{cor:descriptive-information} and \ref{cor:no-definition}: descriptive premises & AI &\\
Proposition \ref{prop:strict-extension}: strict extension & First version & The present formulation is AI's.\\
Lemma \ref{lem:link} & AI &\\
Definition \ref{def:necessary-values}: necessary-values conjecture & Author's conjecture; AI wording &\\
Proposition \ref{prop:unprovable-truths}: unprovable evaluative truths & Author's approach; AI formalization\dg &\\
Definition \ref{def:necessitarian-goods}, Theorem \ref{thm:necessitarian-goods}: necessitarian goods & Author's approach; AI formalization & The construction is the author's.\\
Proposition \ref{prop:value-gaps}: value gaps & Author's approach; AI formalization & The notion and both arguments are the author's.\\
Lemma \ref{lem:noncontingent} & AI &\\
Definition \ref{def:choice-model}, Propositions \ref{prop:one-good-choice} and \ref{prop:choice-gap}: choice models & Author's approach; AI formalization & The route through valuations of choices is the author's.\\
\ifart{def:infinitary-distribution}{Definition \ref{def:infinitary-distribution}: infinitary distribution & AI &\\}
Theorem \ref{thm:dependence}: dependence on a choice & Author's approach; AI formalization &\\
Proposition \ref{prop:idle-choice}, Definition \ref{def:choice-making}, Theorem \ref{thm:platonic-conditionals}: choice making & Author's approach; AI formalization & The notion and the reduction to conditionals are the author's; the obstacle in Proposition \ref{prop:idle-choice} was found by AI.\\
Definition \ref{def:aggregation}, Lemmas \ref{lem:complements} and \ref{lem:unions}, Theorem \ref{thm:one-evaluator}: several evaluators & Author's approach; AI formalization & The author's part was the analogy from local to global values; the theorem, of the type of Arrow's, and its proofs are AI's.\\
Theorem \ref{thm:undefinability}: undefinability of goodness & Author's approach; AI formalization & The author suggested the parallel with the undefinability of truth and expected the result; the theorem and its reduction to two principles are AI's.\\
Propositions \ref{prop:operator} and \ref{prop:coextension} & AI &\\
\end{origins}
The premises of the philosophical argument for the outrunning of theoremhood express the author's view in a formulation by AI.

\ifart{sec:conclusion}{\subsection*{Section~\ref{sec:conclusion} and the abstract}
The conclusion combines points of the author with points proposed by AI; its wording and that of the abstract are AI's, approved by the author.

}
\subsection*{Formal verification}
After the revision, AI (Claude) formalized the article in the proof assistant Lean~4 with the library Mathlib. \ifPLaccepted
The code is available at
\begin{center}
\url{https://github.com/756cs2ck79-max/axiological-logic-lean}.
\end{center}
\else
The address of the public repository with the code is omitted from this anonymous version.
\fi
All theorems, lemmas, propositions and corollaries of the article are proved there, and no proof uses an axiom beyond the three standard axioms of Lean.

The comparison of the text with the formalization led to corrections, which the author approved. They add a hypothesis to Proposition~\ref{prop:lpp-clause}, Lemma~\ref{lem:value-bounds}, Theorem~\ref{thm:bpp} and Theorem~\ref{thm:undefinability}, and no result was given up. It is the author's decision that the conditions on models concern the propositions that are expressible by formulas and leave the values of the others open.

Lean checks the proofs. It does not check that the definitions capture the notions of the article, or that a formal statement says what the sentence in the text says. This comparison was made by the same AI system; a document in the repository sets the two versions of every numbered statement next to each other, so that a reader can repeat it.

\subsection*{Text and terminology}
Most of the prose added during the revision was drafted by AI and approved by the author. The expressions ``final arbiter'' and ``choice making'' are the author's; most other descriptive names of statements are AI's. AI also checked the references, and it found and corrected statements that the theorems of the article contradicted, in Sections~\ref{subsec:evaluative-operators}, 3.4 and~4.4 among other places.

\section*{Data availability}
All theorems, lemmas, propositions and corollaries of this paper have been proved in the proof assistant Lean~4. The code was written by AI
\ifPLaccepted
and is available at \url{https://github.com/756cs2ck79-max/axiological-logic-lean}.
\else
\unskip. The address of its public repository is omitted from this anonymous version.
\fi

\section*{AI declaration statement}
Generative artificial intelligence was used throughout the work on this paper: in discussing its ideas, in developing and checking its proofs, and in drafting and editing its text. AI has contributed mathematics of its own to the paper. Some of the definitions, theorems, proofs and counterexamples originated with AI systems and not with the author. The author decided what to include and takes responsibility for the whole paper. The use of artificial intelligence in this work, including its contributions to the mathematics, is reported in detail in Appendix~\ref{app:ai}.

\section*{Competing interests}
The author declares that they have no competing interests.

\bibliography{AL-PL}

\end{document}